\documentclass[10pt,reqno]{amsart}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{amsthm}
\usepackage{microtype,stmaryrd}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,fit}
\hypersetup{
	pdftitle={Boundary regularity of the L2 metric on charge-one Yang-Mills moduli
		spaces}, pdfsubject={Canonical boundary coordinates and regularity of the L2 metric}
}
\allowdisplaybreaks[1]
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\tr}{\mathrm{tr}}
\newcommand{\Ric}{\mathrm{Ric}}
\newcommand{\Scal}{\mathrm{Scal}}
\newcommand{\dist}{\mathrm{dist}}
\newcommand{\ad}{\mathrm{ad}}
\newcommand{\Hess}{\mathrm{Hess}}

\newcommand{\Touter}{T_{\mathrm{out}}}
\newcommand{\calC}{\mathsf C}
\newcommand{\calN}{\mathsf N}
\newcommand{\calS}{\mathsf S}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\YM}{\mathrm{YM}}
\newcommand{\inj}{\mathrm{inj}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\Sym}{\mathrm{Sym}}

\newcommand{\diag}[1]{\mathrm{diag}(#1)}
\newcommand{\im}{\mathrm{im}}
\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\gE}{g_{\mathrm{E}}}

\title{Boundary regularity of the $L^2$ metric on\\
	charge-one Yang--Mills moduli spaces}
\author{Jiangcheng You}
\date{}

\address{School of Mathematical Sciences, University of Science and Technology of China, Hefei, China}
\email{yjcmp@mail.ustc.edu.cn}


	
\begin{document}
	\maketitle

	\begin{abstract}
		We study the $L^2$ metric on the moduli space of charge-one self-dual
		$\SU(2)$ connections over a closed, simply connected, oriented
		$4$-manifold with positive definite intersection form. We prove
		Groisser's conjecture by establishing $C^{3,\alpha}$ regularity up to
		the bubbling boundary in canonical coordinates for every $0<\alpha<1$.
		This regularity is sharp. We construct arbitrarily small real analytic
		conformal perturbations of the round metric on $S^4$ for which a
		logarithmic term rules out any $C^{3,1}$ extension of the $L^2$ metric.
	\end{abstract}

	\section{Introduction}\label{sec:introduction}
	
	Let $P\to M$ be a principal $\SU(2)$ bundle over a closed oriented Riemannian
	four-manifold $(M,g)$. A connection $A$ is Yang--Mills if it is a critical point of the Yang--Mills functional
	\begin{align*}
		\YM(A)=\int_M|F_A|_g^2\,dv_g,
	\end{align*}
	or equivalently if
	\begin{align}\label{eq:Yang_Mills_equation}
		d_A^*F_A=0.
	\end{align}
	This gauge invariant field equation \eqref{eq:Yang_Mills_equation} introduced by Yang and Mills \cite{YM54}
	thus become a variational problem for connections. In dimension four, the Hodge star operator $\star$ decomposes
	the curvature of any connection $A$ as
	$F_A=F_A^++F_A^-$.
	By the Bianchi identity, either of the conditions
	$F_A^+=0$ or $F_A^-=0$ implies the Yang--Mills equation
	\eqref{eq:Yang_Mills_equation}.
	Such connections are called (anti-)self-dual instantons
	and, by the Chern--Weil identity, minimize the
	Yang--Mills functional among all connections on
	the same bundle $P$. The explicit
	solution of Belavin, Polyakov, Schwarz, and Tyupkin \cite{BPST} and the algebraic
	construction of Atiyah, Drinfeld, Hitchin, and Manin \cite{ADHM} give the basic
	Euclidean models.
	
	The gauge group $\mathcal G$ acts on the space
	of connections $\mathcal A$ and preserves the
	solution space of the self-dual (SD)
	equation $F_A^-=0$.
	The corresponding moduli space is
	\begin{align*}
		\mathcal M
		=\{A\in\mathcal A:F_A^-=0\}/\mathcal G.
	\end{align*}
	The deformation theory of Atiyah, Hitchin, and
	Singer \cite{AHS} describes its regular part
	by an elliptic complex. At a regular irreducible
	connection, the tangent space is identified with
	\begin{align*}
		\mathcal H_A
		=\{u\in\Omega^1(\ad P):
		d_A^*u=0,\ d_A^-u=0\},
		\qquad d_A^-=P_-d_A.
	\end{align*}
	Here $P_-$ denotes the anti-self-dual projection.
	With the inner product $-\tr(XY)$ on
	$\mathfrak{su}(2)$, this identification
	induces an $L^2$ Riemannian metric on
	the regular part of $\mathcal M$, given by
	\begin{align}\label{eq:L2_metric}
		\widehat g_{[A]}(u,v)
		=\int_M\langle u,v\rangle_g\,dv_g,
		\qquad u,v\in\mathcal H_A.
	\end{align}
	We investigate the regularity of this metric
	near the bubbling boundary of the moduli space,
	where the instanton scale tends to zero.
	
	The compactification of instanton moduli spaces connects elliptic
	analysis with four-manifold topology.
	Uhlenbeck established local gauge fixing estimates under
	small curvature assumptions and proved the removability
	of isolated singularities of finite energy Yang--Mills
	connections \cite{U82g,U82}.
	Together with elliptic regularity, these results underpin
	compactness modulo gauge away from finitely many
	concentration points for bounded energy sequences of
	instantons and provide the analytic foundation for the
	Uhlenbeck compactification by ideal instantons.
	On Riemannian four-manifolds with $b_2^-(M)=0$, Taubes
	\cite{T82} constructed self-dual connections by gluing
	concentrated Euclidean instantons.
	Donaldson used instanton moduli spaces to prove the
	diagonalizability over the integers of definite intersection
	forms of smooth, closed, simply connected four-manifolds
	\cite{D83}, and developed polynomial invariants using
	intersection theory on these moduli spaces \cite{D90}.
	Witten's topological gauge theory \cite{W88} gave a
	field theoretic interpretation of these invariants.
	The regularity of the $L^2$ metric $\widehat g$ near the bubbling boundary
	is a separate geometric question.
	
	This metric $\widehat g$ also plays a role in semiclassical Yang--Mills theory.
	Integration over instanton collective coordinates involves the $L^2$
	inner products of zero modes, which determine the volume form of the
	moduli metric; see 't Hooft \cite{H76} and \cite[Introduction]{GP87}.
	The full semiclassical measure also contains contributions from quantum
	fluctuations. Although the self-duality equation is conformally invariant
	in dimension four, $\widehat g$ generally is not. Another natural metric is the information metric, constructed from
	instanton energy densities. Groisser and Murray \cite{GM97} proved
	that, for charge-one instantons over simply connected four-manifolds
	with positive definite intersection form, this metric is nondegenerate
	and asymptotically hyperbolic near the ideal boundary, which lies at
	infinite distance. By contrast, the ideal boundary lies at finite
	distance in $\widehat g$.
	
	\subsection{The $L^2$ metric and canonical boundary coordinates.}
	The Riemannian geometry of the $L^2$ metric $\widehat g$ was developed by
	Groisser and Parker \cite{GP87,GP89}; Itoh \cite{I88} also studied its
	curvature through deformation theory. The curvature formula involves Green
	operators and harmonic representatives and therefore depends on global
	elliptic problems on $M$. Consequently, even though bubbling is localized
	near a single point, it is not immediate that the limiting curvature of
	$\widehat g$ should be determined by the local geometry of $(M,g)$.
	Groisser and Parker computed the charge-one metric over the round sphere
	\cite{GP87}, and Groisser computed it over Fubini--Study $\mathbb{CP}^2$
	\cite{G90}. In both examples the ideal boundary is totally geodesic and the
	curvature extends continuously to it. For higher charge, Feehan \cite{F95}
	proved finite volume and diameter under genericity and topological
	hypotheses, using estimates in bubble-tree gluing coordinates. Those results
	concern global metric size. Our concern here is instead the differentiability
	of the charge-one metric at its one-bubble boundary.
	
	Throughout the remainder of the paper, $M$ is closed, oriented, simply
	connected, and has positive-definite intersection form; equivalently,
	$b_2^-(M)=0$, with $b_2(M)=0$ allowed so that $S^4$ is included. We assume
	that $P\to M$ is a principal $\SU(2)$ bundle satisfying
	$-c_2(P)[M]=1$, with the Chern--Weil convention fixed in
	Section~\ref{sec:coordinates}. We study self-dual connections,
	$F_A=\star F_A$, and no curvature condition is imposed on the background metric
	$g$. Every such connection has Yang--Mills energy $8\pi^2$.
	
	We first describe the boundary arising from concentration.
	Along a concentrating sequence of charge-one instantons,
	the curvature concentrates at a point $q\in M$ on a scale
	tending to zero. The single bubble carries the full energy
	$8\pi^2$, so the residual limiting connection is flat.
	Since $M$ is simply connected, its gauge class is unique.
	Thus the corresponding Uhlenbeck ideal configuration is
	determined by the concentration point $q$.
	
	Let $\mathcal M_0$ denote the finite distance component of
	$\mathcal M$ containing the concentrating end, and let
	$\overline{\mathcal M}$ be its completion with respect to
	the length distance induced by $\widehat g$. We will show
	in Lemma~\ref{lem:ambient_collar} that concentration at
	each $q\in M$ determines an ideal point
	$b_q\in\overline{\mathcal M}\setminus\mathcal M_0$, and
	that these points are distinct. Consequently,
	\begin{align*}
		\partial_{\mathrm{bub}}\overline{\mathcal M}
		=\{b_q:q\in M\}
	\end{align*}
	is naturally identified with $M$. We call this subset
	the bubbling boundary of $\overline{\mathcal M}$.
	
	For sufficiently small $\lambda_*>0$, Donaldson's center and scale give a
	smooth collar $\mathcal C_D\subset\mathcal M$ and a diffeomorphism
	\begin{align}\label{eq:donaldson_collar_map}
		\begin{split}
			\Phi_D:\mathcal C_D&\longrightarrow(0,\lambda_*)\times M,\\
			[A]&\longmapsto\bigl(\lambda([A]),p([A])\bigr);
		\end{split}
	\end{align}
	see \cite[pp.~532--533]{GP89} and \cite[p.~144]{G93}. Groisser and Parker
	proved that, uniformly as $\lambda\to0$,
	\begin{align}\label{eq:donaldson_C0_product}
		(\Phi_D^{-1})^*\widehat g
		=4\pi^2\bigl(2\,d\lambda^2+g\bigr)+o_{C^0}(1).
	\end{align}
	Here the error is a symmetric two-tensor on
	$(0,\lambda_*)\times M$ whose norm with respect
	to the product metric tends uniformly to zero. 
	Topologically, adjoining the ideal bubbling boundary $\partial_{\mathrm{bub}}\overline{\mathcal M}$
	to $\mathcal C_D$ identifies the resulting collar
	with $[0,\lambda_*)\times M$, where
	$\partial_{\mathrm{bub}}\overline{\mathcal M}$
	corresponds to $\{0\}\times M$.
	As $\lambda\to0$, the metric induced on the
	slices $\{\lambda\}\times M$ converges to
	$4\pi^2g$, which is the metric induced on
	$\partial_{\mathrm{bub}}\overline{\mathcal M}
	\cong M$. Moreover, for a normalized boundary distance $t([A])$, there holds
	\begin{align}\label{eq:uniform_t_lambda}
		t([A])
		:=\frac{d_{\widehat g}
			([A],\partial_{\mathrm{bub}}\overline{\mathcal M})}
		{\sqrt{8}\,\pi};
		\qquad
		\frac{t([A])}{\lambda([A])}
		\longrightarrow 1
	\end{align}
	uniformly as $\lambda([A])\to0$
	\cite[Theorems~II--IV]{GP89}.

	The $C^0$ asymptotics \eqref{eq:donaldson_C0_product}
	describe the limiting metric but do not imply that
	$\widehat g$ extends with $C^2$ regularity to
	$\lambda=0$ in Donaldson's coordinates. 
	Indeed, the regularity
	of $\widehat g$ at the boundary depends on the
	choice of boundary coordinates, as illustrated
	by Groisser's explicit examples on $S^4$ and
	$\mathbb{CP}^2$. In the scale variable $\rho$ used in
	the formulas of \cite[pp.~141--142]{G93}, one has
	\begin{align*}
		\widehat g
		=4\pi^2\bigl(2f(\rho)\,d\rho^2+h(\rho)g\bigr),
	\end{align*}
	where the expansion of $f$ contains $\rho^2\log\rho$ terms, so $f$ does not
	extend as a $C^2$ function at $\rho=0$. This variable is the radius of the
	smallest ball containing half of the Yang--Mills energy and is not
	Donaldson's cutoff-dependent scale. 
	For $M=S^4$ and $\mathbb{CP}^2$, Groisser
	replaced the scale coordinate $\rho$ by the
	normalized $L^2$ distance to the ideal boundary, $\tau(\rho)=\int_0^\rho\sqrt{f(s)}\,ds$. In this coordinate, the metric becomes
	\begin{align*}
		\widehat g
		=4\pi^2\bigl(2\,d\tau^2+h(\rho(\tau))g\bigr).
	\end{align*}
	Groisser proved that this metric extends to
	$\tau=0$ as a $C^5$, but not $C^6$, Riemannian
	metric \cite[Theorem~0.2]{G93}. There is no contradiction with the coordinate
	invariance of tensor regularity: the two scale
	coordinates are smoothly related for positive
	scale, but the coordinate transformation need
	not extend smoothly to $\{0\}\times M$.
	Consequently, they may induce different smooth
	structures on
	$\mathcal C\cup\partial_{\mathrm{bub}}
	\overline{\mathcal M}$.
	
	This observation motivates coordinates defined intrinsically by
	$\widehat g$. For $[A]$ in a sufficiently small collar
	$\mathcal C\subset\mathcal C_D$, Groisser showed that there is a unique
	closest point of $\partial_{\mathrm{bub}}\overline{\mathcal M}$. Write this
	point as $b_{q([A])}$, where $q([A])\in M$, so that $d_{\widehat g}\bigl([A],b_{q([A])}\bigr)
	=\inf_{q\in M}d_{\widehat g}([A],b_q)$. The distance here is the length distance on the full moduli space component:
	the paths used to compute it are not required to remain inside the chosen
	collar. Define the canonical coordinate map using the normalized
	boundary distance $t([A])$ introduced in
	\eqref{eq:uniform_t_lambda},
	\begin{align}\label{eq:canonical_map}
		\begin{split}
			\Psi:\mathcal C&\longrightarrow
			\mathcal U\subset(0,\infty)\times M,
			\\
			[A]&\longmapsto\bigl(t([A]),q([A])\bigr).
		\end{split}
	\end{align}
	The functions $t$ and $q$ play roles analogous to
	Donaldson's scale $\lambda$ and center $p$ in \eqref{eq:donaldson_collar_map},
	respectively, but are not assumed to coincide with them.

	We use $\Psi$ for the map that assigns coordinates to an instanton class.
	Groisser's canonical map in \cite[Definition~0.1]{G93} points in the opposite
	direction: it attaches a product collar to the moduli space. To distinguish
	the two directions, choose $\varepsilon>0$ so that
	$(0,\varepsilon)\times M\subset\mathcal U$, set $\mathcal C_\varepsilon
	=\Psi^{-1}\bigl((0,\varepsilon)\times M\bigr)$. Thus, $\Psi^{-1}$ identifies $(0,\varepsilon)\times M$ with a collar neighborhood of the bubbling boundary $\partial_{\mathrm{bub}}\overline{\mathcal M}$ in the moduli space. It extends continuously by $\overline{\Psi^{-1}}(0,q)=b_q$ to a homeomorphism
	\begin{align*}
		\overline{\Psi^{-1}}:[0,\varepsilon)\times M
		\longrightarrow
		\overline{\mathcal C}_\varepsilon
		:=\mathcal C_\varepsilon
		\cup\partial_{\mathrm{bub}}\overline{\mathcal M}.
	\end{align*}
	Here $\mathcal C_\varepsilon$ is an actual subset of the interior moduli
	space, while $(0,\varepsilon)\times M$ is only its product coordinate model.
	At this stage, we get a topological identification. It does not yet
	assert that the product coordinates are compatible with the usual smooth
	structure on $\mathcal M$, or that the coefficients of $\widehat g$ have
	controlled derivatives as $t\to0$.
	
	Groisser's conjecture concerns precisely these two additional regularity
	properties. In the notation above, it can be stated as follows.
	
	\begin{conjecture}[Groisser {\cite[Conjecture~0.2]{G93}}]
		\label{conj:groisser}
		For some $\varepsilon>0$, the homeomorphism $\overline{\Psi^{-1}}$ induces a smooth manifold-with-boundary structure on
		$\overline{\mathcal C}_\varepsilon$ whose restriction to
		$\mathcal C_\varepsilon$ agrees with the usual smooth
		structure of the instanton moduli space. Equivalently,
		the interior map
		\begin{align*}
			\Psi^{-1}:(0,\varepsilon)\times M
			\longrightarrow\mathcal C_\varepsilon
		\end{align*}
		is a diffeomorphism. Moreover, the pullback metric
		$(\Psi^{-1})^*\widehat g$ extends to a $C^2$ Riemannian metric
		on $[0,\varepsilon)\times M$.
	\end{conjecture}
	
	Earlier work established several aspects of the boundary geometry
	relevant to Conjecture~\ref{conj:groisser}. Groisser proved that the sectional curvature of $\widehat g$ is bounded in a neighborhood of $\partial_{\mathrm{bub}}\overline{\mathcal M}$, under an auxiliary curvature condition on $g$.
	Without this condition, he also proved that the restriction of the Riemann curvature tensor of $(\mathcal M,\widehat g)$ to directions tangent to the constant scale slices extends continuously to $\partial_{\mathrm{bub}}\overline{\mathcal M}$ \cite[Theorem~1.2]{G93}.
	The sharp curvature decay estimates of Groisser and Parker \cite{GP97} subsequently showed that the additional condition on $g$ is unnecessary for the boundedness of the sectional curvature of $\widehat g$. Groisser then established a
	$C^{1,\alpha}$ extension of $\widehat g$, for some $\alpha>0$,
	in any fixed Donaldson scale-and-center collar \eqref{eq:donaldson_collar_map}, and proved that
	the bubbling boundary $\partial_{\mathrm{bub}}\overline{\mathcal M}$ is totally geodesic
	\cite[Theorems~1.2--1.3]{G98}. He also proved that the second fundamental form of $\partial_{\mathrm{bub}}\overline{\mathcal M}$ vanishes, thereby resolving his earlier conjecture that the bubbling boundary is totally geodesic \cite[Conjecture~1.2]{G93}\cite[Theorem~1.3]{G98}.
	
	These results do not, however, establish
	Conjecture~\ref{conj:groisser}.
	The regularity theorem in \cite{G98} uses the smooth structure
	induced by Donaldson's coordinates, whereas the conjecture
	concerns the structure induced by the canonical coordinates
	$(t,q)$, as shown in \eqref{eq:canonical_map}. Although Groisser proved that the normal exponential map from $\partial_{\mathrm{bub}}\overline{\mathcal M}$ is locally Lipschitz \cite[Theorem~7.4]{G98}, that work does not establish that $\Psi$ is a smooth diffeomorphism on the interior or that $(\Psi^{-1})^*\widehat g$ extends as a $C^2$ metric to $t=0$. The conjecture therefore requires both regularity
	of the canonical coordinate map and higher regularity of
	the metric in these coordinates.

	For convenience, set $G=(4\pi^2)^{-1}\widehat g$.
	We write $R=\mathcal O_{\mathrm{con}}(t^\mu)$ if, for all
	nonnegative integers $k,\ell$,
	\begin{align*}
		\left|(t\partial_t)^k\nabla_g^\ell R\right|_g
		\le C_{k,\ell}t^\mu,
	\end{align*}
	uniformly in $q\in M$, where $\nabla_g$ denotes covariant differentiation with respect to the center variable $q\in M$, using the Levi-Civita connection of $g$. The constants $C_{k,\ell}$ may depend on $k$ and $\ell$, but all estimates hold on the same fixed collar, independently of the derivative orders.
	
	\begin{mainthm}\label{thm:boundary_regularity}
		There exists $T>0$ such that the following hold.
		\begin{enumerate}
			\item[(a)]
			The region $\mathcal C_T
			:=\{[A]\in\mathcal M:0<t([A])<T\}$ is a punctured collar neighborhood of
			$\partial_{\mathrm{bub}}\overline{\mathcal M}$.
			Every point of $\mathcal C_T$ has a unique
			closest point in the bubbling boundary, and
			the canonical coordinate map $\Psi:\mathcal C_T\to
			(0,T)\times M$ is a smooth diffeomorphism. Consequently, the smooth structure induced by $\overline{\Psi^{-1}}$ agrees with the smooth structure inherited from $\mathcal M$ on the interior $\mathcal C_T$.
			
			\item[(b)]
			In the canonical coordinates $(t,q)$ of \eqref{eq:canonical_map},
			the normalized $L^2$ metric
			$G=(4\pi^2)^{-1}\widehat g$ satisfies
			\begin{align}\label{eq:canonical_metric_expansion}
				(\Psi^{-1})^*G
				=2\,dt^2
				+g(q)-\frac12t^2\Ric_g(q)
				+\mathcal O_{\mathrm{con}}(t^{4-\delta}),
				\qquad 0<\delta<1.
			\end{align}
			The remainder estimates hold on the same
			collar for every $0<\delta<1$.
			Moreover, $(\Psi^{-1})^*G$ extends to a
			$C^{3,\alpha}$ Riemannian metric on
			$[0,T)\times M$ for every $0<\alpha<1$,
			with boundary value $2\,dt^2+g$.
		\end{enumerate}
	\end{mainthm}
	
	Theorem~\ref{thm:boundary_regularity} proves both assertions of
	Conjecture~\ref{conj:groisser}. Our second main result shows that
	the restriction $\alpha<1$ in part~(b) is sharp.
	
	The remainder in \eqref{eq:canonical_metric_expansion} allows a term
	of order $t^4\log(1/t)$. For the round $S^4$ and the Fubini--Study
	metric on $\mathbb{CP}^2$, Groisser showed that the logarithmic terms
	of this order cancel on passing to the distance coordinate
	\cite[proof of Theorem~0.2]{G93}. We show that an arbitrarily small
	conformal perturbation of the round metric can destroy this cancellation.
	
	Let $g_{\mathbb S}$ be the unit round metric on $S^4\subset\mathbb R^5$
	and let $N=e_5$. For $a>-1/4$, set
	\begin{align*}
		w_a(y)=1+a(1-y_5)^2,\qquad g_a=w_a g_{\mathbb S},
		\qquad y=(y_1,\ldots,y_5)\in S^4.
	\end{align*}
	Let $G_a=(4\pi^2)^{-1}\widehat g_a$ be the normalized $L^2$ metric
	associated with $g_a$. Denote by $\Psi_a$ the map
	\eqref{eq:canonical_map} for $G_a$ and write
	\begin{align*}
		(\Psi_a^{-1})^*G_a=2\,dt^2+h_a(t,q),\qquad
		t=\frac1{\sqrt2}\dist_{G_a}
		\bigl(\cdot,\partial_{\mathrm{bub}}\overline{\mathcal M}\bigr).
	\end{align*}
	Since $w_a-1$ vanishes to fourth order at $N$, the metrics $g_a$
	and $g_{\mathbb S}$ agree through order three there. In particular,
	the quadratic term in \eqref{eq:canonical_metric_expansion} at $N$
	is independent of $a$.
	
	\begin{mainthm}\label{thm:sharpness}
		Fix $a>-1/4$ with $a\ne0$. As $t\downarrow0$, we have
		\begin{align}\label{eq:sharp_canonical}
			h_a(t,N)
			=\left(1-\frac32t^2+3a\,t^4\log\frac1t
			+\mathcal O_a(t^4)\right)(g_{\mathbb S})_N.
		\end{align}
		No neighborhood of $b_N$ in the metric completion can be realized,
		by an isometry of the interiors, as a neighborhood of a boundary
		point of a smooth manifold with a positive definite $C^{3,1}$ metric.
	\end{mainthm}
	
	For a $C^{3,1}$ function, the remainder after the cubic Taylor
	polynomial is $\mathcal O(t^4)$. Thus \eqref{eq:sharp_canonical}
	already rules out $C^{3,1}$ regularity in $(t,q)$. The second assertion
	of Theorem~\ref{thm:sharpness} shows that changing the smooth structure
	at $b_N$ cannot remove this obstruction. The metrics $g_a$ are real
	analytic and converge to $g_{\mathbb S}$ in $C^\infty$ as $a\to0$.
	Thus the examples can be chosen to have positive sectional curvature.
	
	For general $(M,g)$, the coefficient $-\Ric_g/2$ in
	\eqref{eq:canonical_metric_expansion} determines the sectional curvature
	of $G$ in planes containing the unit normal $\nu=2^{-1/2}\partial_t$.
	Indeed, by Corollary~\ref{cor:boundary_curvature},
	\begin{align*}
		R^G(\nu,X,\nu,Y)\big|_{b_q}=\frac14\Ric_g(X,Y),
		\qquad X,Y\in T_qM.
	\end{align*}
	In particular, the normal sectional curvature can be negative
	(Remark~\ref{rem:normal_curvature_sign}). If $G$ is Einstein on a
	collar of the entire bubbling boundary, then $\Ric_g=0$ and $\Ric_G=0$
	(Proposition~\ref{prop:einstein_obstruction}). Moreover, $G$ is locally
	conformally flat on such a collar if and only if $(M,g)$ is isometric
	to the round $S^4$ up to scaling (Proposition~\ref{prop:conformal_rigidity}).
	
	Two further consequences of \eqref{eq:canonical_metric_expansion}
	concern the Laplacian $\Delta_g=d^*d$. In the reflected collar,
	the second variation operator of the bubbling boundary is
	$\Delta_g-\Scal_g/4$ (Proposition~\ref{prop:boundary_stability}).
	On $0\leq\sqrt2\,t\leq\varepsilon$, Theorem~\ref{thm:thin_collar_spectrum}
	gives the order-$\varepsilon^2$ correction to the Neumann eigenvalues
	of $G$, including the splitting of multiple eigenvalues of $\Delta_g$.
	
	\subsection*{Idea of proof.}
	We prove Theorem~\ref{thm:boundary_regularity} by first studying $G$
	in Donaldson's coordinates $(\lambda,p)$. The tangential coefficients
	admit a more precise expansion than the scale and mixed coefficients.
	This suggests passing to normal coordinates, in which the latter
	coefficients are exactly $2$ and $0$. The difficulty is to show
	that the change of coordinates preserves the tangential expansion.
	
	The vector fields $Z_\nu$ in \eqref{eq:Znu_computation} model
	dilations and translations near $p$. Projecting $-\iota_{Z_\nu}F_A$
	onto $\ker d_A^*\cap\ker d_A^-$ gives the fields $I_\nu$ in
	\eqref{eq:basic_definition}. To recover the coordinate
	coefficients of $G$ from their Gram matrix, we differentiate \eqref{eq:weighted_energy_coordinates}
	along $I_\nu$. This determines the change of basis in
	\eqref{eq:full_gram_formula}. We estimate the derivatives of both
	matrices by differentiating the projection and the equations for
	$(\lambda,p)$ along the same curve. The induction closes because
	the $k$-th derivative of the elliptic operator involves derivatives
	of the connection velocity only through order $k-1$.
	
	Although the projection involves an elliptic inverse on all of $M$,
	the quadratic term can be computed locally. After rescaling about $p$,
	we compare the connection with the BPST instanton. In the equation
	for the center, we can apply the inverse of the model operator to
	compactly supported test fields, as in \eqref{eq:compact_pairing_estimate}.
	The leading terms depend only on the curvature at $p$. The cubic
	terms vanish by parity of the model fields. The Gram matrix contributes
	$\Ric_g/6$ to the tangential coefficient of $\lambda^2$, and the
	change of basis contributes $-\Ric_g/3$ in each argument. Their
	sum is $-\Ric_g/2$. We control the mixed coefficient by estimating
	the first moment of the energy density. Interpolation with the
	derivative bounds gives \eqref{eq:donaldson_metric_estimates}.
	
	To pass to $(t,q)$, we use $\lambda$ as the independent variable
	along the normal geodesics from $b_q$. Let $P$ be the tangential
	momentum, $J=\partial_qp|_\lambda$ and $C$ the tangential metric
	in \eqref{eq:definition_GD}. Subtracting the component along the
	geodesic velocity from the variation at fixed $\lambda$ gives the variation
	at fixed $t$. Hence the metric on the level sets of $t$ is given
	by \eqref{eq:normal_metric_formula},
	\begin{align*}
		h=J^T\left(C-\frac12P\otimes P\right)J.
	\end{align*}
	By \eqref{eq:normal_flow_estimates}, $P$ is
	$\mathcal O_{\mathrm{con}}(t^{3-\delta})$, while $p-q$, $J-\Id$ and
	$\lambda^2-t^2$ are $\mathcal O_{\mathrm{con}}(t^{4-\delta})$.
	Thus the tangential expansion is preserved up to
	$\mathcal O_{\mathrm{con}}(t^{4-\delta})$. Comparing the normal
	segments with paths that leave the collar gives
	\eqref{eq:distance_identification}, so $(t,q)$ are indeed the
	canonical coordinates. Taking $\delta=1-\alpha$ in
	\eqref{eq:canonical_metric_expansion}
	then gives the $C^{3,\alpha}$ extension by Lemma~\ref{lem:conormal_holder}.
	
	For Theorem~\ref{thm:sharpness}, conformal invariance of $F_A^-=0$
	allows us to use the same instantons for all $a$. We parametrize
	them by the round center $p$ and the radius $\sigma$ of the round
	ball about $p$ containing half the energy. The $L^2$ pairing of
	one-forms acquires the weight $w_a$. By orthogonality, the change
	of Coulomb representatives makes no contribution to the first
	variation at $a=0$. For fixed $a\ne0$ we estimate this contribution
	by weighted orthogonal projection in \eqref{eq:sharp_quotient}--\eqref{eq:sharp_projection}.
	
	The decay of the instanton density explains the choice of $w_a$.
	At $p=N$, put $r=d_{g_{\mathbb S}}(N,y)$. For $\sigma\ll r\ll1$,
	the radial energy measure is of order $\sigma^4r^{-5}\,dr$, while
	$w_a-1=ar^4/4+O_a(r^6)$. The resulting integral of $dr/r$ accounts
	for the logarithm. The fourth moment
	calculation \eqref{eq:sharp_moment} gives the term
	$3a\sigma^4\log(1/\sigma)$ in the difference of the tangential
	coefficients of $G_a$ and $G_0$ in \eqref{eq:sharp_blocks}.
	
	We must still check that this term survives in $(t,q)$. Symmetry
	fixes the round center of the normal geodesic from $b_N$, but
	$h_a(t,N)$ also depends on the centers of neighboring geodesics.
	Two logarithmic terms cancel in the linearized equation
	\eqref{eq:sharp_center_equation}, giving
	$\partial_qp|_\sigma=\Id+O_a(\sigma^4)$ at $q=N$. For the change
	of scale we compare the normalized distances $t_a$ and $t_0$ at
	the same $\sigma$. Although $t_a^2-\sigma^2$ may contain a quartic
	logarithm, $t_a^2-t_0^2=O_a(\sigma^4)$. Together with the round
	expansion \eqref{eq:sphere_canonical_expansion}, this gives
	\eqref{eq:sharp_canonical}.
	
	Finally, varying $q$ with velocity $0\ne v\in T_NS^4$ gives a Jacobi
	field of squared length $h_a(t,N)(v,v)$. In any $C^{3,1}$ extension
	the curvature in a parallel frame would be $C^{1,1}$. Solving the
	Jacobi equation back to the boundary from a positive time would then
	make the squared length $C^{3,1}$, contradicting \eqref{eq:sharp_canonical}.
	This argument requires no regularity of the boundary identification.
	
	\subsection*{Organization of this paper}
	Section~\ref{sec:coordinates} fixes the notation and introduces the
	fields $I_\nu$. Sections~\ref{sec:parameter_estimates}
	and~\ref{sec:model_comparison} establish the parameter estimates
	and compare the concentrating instantons with the BPST instanton.
	Section~\ref{sec:normal_coordinates} constructs normal coordinates.
	Section~\ref{sec:boundary_geometry} completes the proof of
	Theorem~\ref{thm:boundary_regularity} and derives its geometric and
	spectral consequences. Section~\ref{sec:sharpness} proves
	Theorem~\ref{thm:sharpness}. The two appendices estimate the
	parameter derivatives of the Gram matrix and evaluate the quadratic
	coefficient in the BPST comparison.
	
	\subsection*{Acknowledgments}
	
	I am thankful for discussions with my supervisor Yin Hao.
	
	\section{Coordinates and conventions}\label{sec:coordinates}
	
	We use the hypotheses and notation of
	Section~\ref{sec:introduction} throughout. In particular,
	the connections under consideration are self-dual,
	$F_A=\star F_A$, and our normalization is
	\begin{align*}
		c_2(P)[M]
		=\frac1{8\pi^2}\int_M\tr(F_A\wedge F_A)=-1,
		\qquad
		\int_M|F_A|^2\,dv_g=8\pi^2.
	\end{align*}
	We write $G=(4\pi^2)^{-1}\widehat g$ for the normalized
	moduli metric. We first define the distance induced by the
	$L^2$ metric $\widehat g$ on $\mathcal M$ and its metric completion.
	We then introduce Donaldson's center-and-scale coordinates \eqref{eq:donaldson_collar_map}
	and the projection fields used in the subsequent estimates.
	
	\subsection{The $L^2$ metric completion}
	\label{subsec:length_completion}
	
	We define the distance on the full moduli space $\mathcal M$ and the metric
	completion used below. For background on the $L^2$ quotient metric
	and its completion, see \cite{GP87,GP89,D89} and
	\cite[Sections~2--4]{G97survey}. Our definition allows paths to
	pass through reducible or obstructed connections.
	
	Fix an integer $k_0>3$. Let $\mathcal A^{k_0}$ and
	$\mathcal G^{k_0+1}$ denote the spaces of $H^{k_0}$ connections
	and $H^{k_0+1}$ gauge transformations on $P$. We equip
	\begin{align*}
		\mathcal M
		=\{A\in\mathcal A^{k_0}:F_A^-=0\}/\mathcal G^{k_0+1}
	\end{align*}
	with the quotient topology. Every class contains a smooth
	representative by elliptic regularity modulo gauge; see
	\cite[Section~1]{GP87}.
	
	We now rigorize the definition of the length distance on the moduli space $\mathcal M$. A continuous path $\gamma:[0,1]\to\mathcal M$ is admissible
	if there is a finite partition $0=r_0<\cdots<r_N=1$ and
	$C^1$ lifts $A_j:[r_{j-1},r_j]\to\mathcal A^{k_0}$ with
	$F_{A_j}^-=0$ and $[A_j(r)]=\gamma(r)$. For a lifted segment
	$A$, define 
	\begin{align*}
		v_A(r)
		=\inf_{\varphi\in H^{k_0+1}(\ad P)}
		\|\dot A(r)-d_{A(r)}\varphi\|_{L^2}.
	\end{align*}
	The subtraction of $d_A\varphi$ removes motion along the gauge
	orbit. Time dependent $C^1$ gauge transformations preserve $v_A(r)$. Moreover, $v_A$ is upper semicontinuous, being an infimum
	of continuous functions, and $0\leq v_A\leq\|\dot A\|_{L^2}$.
	We therefore set (dnote $(A_1,\cdots,A_N)$ by $\mathbf A$)
	\begin{align*}
		L_{\widehat g}(\gamma)
		=\inf_{\mathbf A\mapsto\gamma}
		\sum_{j=1}^N\int_{r_{j-1}}^{r_j}v_{A_j}(r)\,dr,
		\qquad
		L_G(\gamma)=(2\pi)^{-1}L_{\widehat g}(\gamma),
	\end{align*}
	where the infimum ranges over all such subdivisions and lifts.
	This definition does not require different lifts through a
	singular point to be related by a differentiable family of gauges.
	On the regular collar, the slice theorem identifies the
	component of $\dot A$ orthogonal to the gauge directions
	with its harmonic representative
	$\dot A_h\in\ker d_A^*\cap\ker d_A^-$, satisfying
	$v_A=\|\dot A_h\|_{L^2}$; see
	\cite[equations~(1.5)--(1.6)]{GP87}.
	Thus $L_G$ agrees with the Riemannian length of $G$
	on the regular collar.
	
	For $[A],[B]\in\mathcal M$, define
	\begin{align*}
		d_G([A],[B])
		=\inf_{\substack{\gamma\text{ admissible}\\
				\gamma(0)=[A],\ \gamma(1)=[B]}}L_G(\gamma),
			\qquad
		d_{\widehat g}=2\pi d_G,
	\end{align*}
	with $\inf\varnothing=\infty$. To check that distinct points
	have positive distance, introduce
	\begin{align*}
		\delta_2([A],[B])
		=\inf_{u\in\mathcal G^{k_0+1}}\|A^u-B\|_{L^2},
		\qquad A^u=u^{-1}Au+u^{-1}du.
	\end{align*}
	The gauge action is isometric, so $\delta_2$ is a pseudometric.
	It separates classes: for smooth representatives $A,B$, a sequence
	$A^{u_n}\to B$ in $L^2$ gives a $W^{1,2}$ bound on $u_n$
	through the local identity $du_n=u_nA^{u_n}-Au_n$.
	Rellich compactness gives a subsequential $L^2$ limit $u$,
	which is $\SU(2)$-valued in local trivializations and satisfies
	$du=uB-Au$ weakly. This equation implies that $u$ is smooth
	and $A^u=B$.
	
	On each lifted subinterval, $\gamma(r)=[A(r)]$ is
	Lipschitz with respect to $\delta_2$. Comparing $A(r+h)$ with $A(r)^{\exp(h\varphi)}$
	and taking the infimum over $\varphi$ gives
	\begin{align*}
		\limsup_{h\to0}
		\frac{\delta_2(\gamma(r+h),\gamma(r))}{|h|}
		\leq v_A(r).
	\end{align*}
	Then the function
	$r\mapsto\delta_2(\gamma(0),\gamma(r))$ has a.e. derivative bounded in absolute
	value by $v_A(r)$ on each lifted subinterval.
	Integrating and taking the infimum over lifts yields
	\begin{align*}
		\delta_2(\gamma(0),\gamma(1))
		\leq L_{\widehat g}(\gamma),
		\qquad
		\delta_2([A],[B])\leq 2\pi d_G([A],[B]).
	\end{align*}
	Together with reversal and concatenation of
	admissible paths, this proves that $d_G$ is a
	metric on each finite distance component.
	
	We denote by $\overline{\mathcal M}$ the completion of
	$(\mathcal M_0,d_G)$, where $\mathcal M_0$ is the finite distance
	component containing the concentrating collar. Since
	$d_{\widehat g}=2\pi d_G$, both distances give the same
	completion. Its ideal boundary is
	$\partial\overline{\mathcal M}
	=\overline{\mathcal M}\setminus\mathcal M_0$.
	Although our metric estimates are obtained on the
	concentrating collar, $d_G$ is defined using paths in
	all of $\mathcal M_0$. Lemma~\ref{lem:ambient_collar} shows that paths starting
	sufficiently close to the bubbling end cannot leave a fixed
	larger collar with arbitrarily small length. Together with
	the metric estimates within the collar, this proves that
	concentration at distinct points of $M$ determines distinct
	ideal points of $\overline{\mathcal M}$.
	
	\subsection{Scale, center, and projection fields}\label{subsec:basic_parameters_fields}
	
	We recall Donaldson's scale $\lambda$ and center $p$, which give the collar coordinates $\Phi_D$ defined in \eqref{eq:donaldson_collar_map} and obey a set of weighted curvature-energy conditions; see \cite[pp.~532--533]{GP89} and \cite[p.~144]{G93}. 
	
	Choose a smooth nonincreasing function $b:[0,\infty)\to[0,1]$, equal to $1$ on
	$[0,1]$, $0$ on $[2,\infty)$, and decreasing somewhere. Define
	\begin{align*}
		R_A(s,p)=\int_M b\bigl(\dist_g(p,x)/s\bigr)|F_A(x)|^2\,dv_g(x),
		\qquad s=K\lambda
	\end{align*}
	for some connection $A$. The constant $K>0$ is determined by the centered unit
	BPST density $E_*(z)=48(1+|z|^2)^{-4}$ through
	\begin{align*}
		\int_{\mathbb R^4}b(|z|/K)E_*(z)\,dz=4\pi^2.
	\end{align*}
	The integral is strictly increasing in $K$, from zero
	to the total BPST energy $8\pi^2$. Thus $K$ exists
	and is unique.
	
	Donaldson's radius $s$ is the smallest positive radius
	such that $\max_{q\in M}R_A(s,q)=4\pi^2$. For sufficiently small $s$, the maximum is attained
	at a unique center $p$. Writing $s=K\lambda$, the scale $\lambda$ and center
	$p$ satisfy
	\begin{align}\label{eq:weighted_energy_coordinates}
		R_A(K\lambda,p)=4\pi^2,
		\qquad d_pR_A(K\lambda,p)=0.
	\end{align}
	For any fixed smooth background metric $g$ on $M$,
	these coordinates define a smooth collar
	$(0,\lambda_*)\times M$
	\cite[pp.~532--533]{GP89}\cite[p.~144]{G93}. We use the same cutoff and coordinates throughout the subsequent estimates.
		
	After decreasing $\lambda_*$, every connection in the
	collar is irreducible. Indeed, a reducible rank-two bundle
	splits as $L\oplus L^{-1}$, and $c_2(P)[M]=-1$ implies
	$c_1(L)^2=1$. Since the intersection form is positive
	definite, there are only finitely many such integral
	cohomology classes. For a reducible self-dual connection,
	the curvature of the induced line connection is harmonic,
	so these finitely many classes give a uniform curvature
	bound. Consequently,
	\begin{align*}
		\sup_{p\in M}\int_M
		b\bigl(\dist_g(p,x)/(K\lambda)\bigr)
		|F_A(x)|^2\,dv_g(x)
		\leq C\lambda^4\to0,
	\end{align*}
	contradicting the half energy condition
	\eqref{eq:weighted_energy_coordinates}.
	Thus the scalar gauge operator $d_A^*d_A$ is invertible
	at every connection in the collar.
	
	We use two further results. In rescaled normal coordinates centered at $p$, the rescaled curvature energy density $E_\lambda(z) :=\lambda^4|F_A(\exp_p(\lambda z))|_g^2$ converges to $E_*(z)$ uniformly on every fixed ball in $\mathbb R^4$
	\cite[p.~525, Fact~A]{GP89}. Moreover,
	\begin{align}\label{eq:sharp_curvature_decay}
		|F_A(x)|\leq
		C\lambda^2\bigl(\lambda+\dist_g(p,x)\bigr)^{-4},
	\end{align}
	by \cite[Proposition~5.1 and Lemma~5.2]{GP97}.
	Here Lemma~5.2 allows the estimate to be expressed
	in terms of Donaldson's center and scale
	$(\lambda,p)$ defined by \eqref{eq:donaldson_collar_map}. We use the
	scalar convergence only to determine $0$-order limits.
	Estimates for parameter derivatives will be obtained
	by differentiating the defining equations \eqref{eq:weighted_energy_coordinates} and the
	associated elliptic equations.
	
	Next we construct globally defined fields associated with
	variations of Donaldson's scale $\lambda$ and center $p$. For this
	purpose, we use a cutoff to extend the normal coordinate
	functions near $p$ to smooth functions on $M$. Fix radii $0<\rho_0<\rho_1<\rho_2<\inj(M,g)$,
	independent of the scale $\lambda$ and center $p$. Choose a smooth radial cutoff
	$\chi$, equal to $1$ on $B_{\rho_1}(p)$ and $0$
	outside $B_{\rho_2}(p)$. This cutoff is distinct
	from $b$, which defines Donaldson's coordinates.
	Decrease $\lambda_*$ so that $2K\lambda_*<\rho_0$.
	Then the cutoff $b(\dist_g(p,\cdot)/(K\lambda))$
	is supported in $B_{\rho_0}(p)$, where $\chi=1$.
	
	For an oriented orthonormal frame at $p$, write $x_i$ for the normal coordinates and
	set $r=\dist_g(p,x)$, $\ell=\lambda+r$, and $L=1+\log(1/\lambda)$. We take
	$\lambda_*<1/2$. We use the curvature convention under which Jacobi fields
	$J$ along a geodesic $\gamma$ satisfy
	$\nabla_s^2J+R(J,\dot\gamma)\dot\gamma=0$,
	so that the round sphere has positive sectional curvature. In particular,
	\begin{align*}
		R_{acbd}&=\langle R(e_a,e_c)e_d,e_b\rangle,\\
		g_{ab}(x)&=\delta_{ab}-\frac13R_{acbd}(p)x^cx^d+\mathcal O(r^3).
	\end{align*}
	When varying the center $p$ along a geodesic in $M$,
	we choose the orthonormal frame by parallel transport
	along that geodesic.
	
	Let $P_-=\frac{1-\star}{2}$, $d_A^-=P_-d_A$ and
	\begin{align*}
		L_A:=d_A^-(d_A^-)^*=\frac{1}{2}\left( \nabla_A^*\nabla_A+\frac{\Scal_g}{3}\operatorname{Id}-2W_g^-\right),
	\end{align*}
	where $L_A$ acts on $\Omega_-^2(\ad P)$, $\nabla_A$ is the covariant derivative induced by $A$ and
	$g$. The action of $W_g^-$ on 2-forms with values in $\ad P$ is understood as $W_g^- \otimes \mathrm{Id}_{\ad P}$. The second equality follows from the Weitzenb\"ock formula, see \cite[p.~153, (2.13)]{G93}.
		
	The uniform spectral gap for $L_A$ follows from a standard compactness
	argument. Otherwise, there would exist connections $A_n$ with
	$\lambda_n\to0$ and forms $u_n\in\Omega_-^2(\ad P)$ satisfying $\|u_n\|_2=1$, $\|(d_{A_n}^-)^*u_n\|_2\to 0$. The Weitzenb\"ock formula, Kato's inequality, and the scalar
	Sobolev inequality give uniform bounds on
	$\|\nabla_{A_n}u_n\|_2+\|u_n\|_4$. The $L^4$ bound prevents
	concentration of $L^2$ mass at the bubbling point $p$.
	Local gauge convergence away from $p$ and Rellich compactness
	then yield a nonzero $L^2$ limit $u_\infty$ satisfying
	$(d_{A_\infty}^-)^*u_\infty=0$, where $A_\infty$ is flat.
	Since $M\setminus\{p\}$ is simply connected, the components
	of $u_\infty$ in a flat trivialization are harmonic
	anti-self-dual two-forms. They extend smoothly across $p$
	by removability of $L^2$ harmonic forms, contradicting
	$b_2^-(M)=0$.
	
	Consequently, after decreasing $\lambda_*$, there exists
	$c>0$, independent of $A$ in the collar, such that
	\begin{align}\label{eq:uniform_spectral_gap}
		\langle L_Au,u\rangle_{L^2}
		=\|(d_A^-)^*u\|_2^2
		\geq c\|u\|_2^2,
		\qquad u\in\Omega_-^2(\ad P).
	\end{align}
	In particular, $L_A$ is invertible throughout the
	smaller collar.
	
	The inverse $L_A^{-1}$ also has a uniform Green kernel
	bound. Semigroup domination
	and the scalar heat kernel estimate give a uniform
	Gaussian bound for the heat kernel of $L_A$ at small
	times. For large times, the spectral gap
	\eqref{eq:uniform_spectral_gap}, together with fixed time
	heat kernel smoothing, gives uniform exponential decay.
	Integrating these heat kernel estimates in time yields
	\begin{align}\label{eq:two_form_green_bound}
		|L_A^{-1}(x,y)|
		\leq C\bigl(\dist_g(x,y)^{-2}+1\bigr),
		\qquad x\ne y.
	\end{align}
	The constant $C$ is independent of $A$.
	
	We now define the fields associated with variations of
	scale $\lambda$ and center $p$. Set
	\begin{align*}
		\phi_i=\chi x_i,\quad
		\phi_0=\frac{\chi r^2}{2\lambda},\quad
		Z_\nu=\nabla_g\phi_\nu,
		\qquad
		i=1,\ldots,4,\quad \nu=0,\ldots,4.
	\end{align*}
	The functions $\phi_\nu$ extend smoothly by zero outside
	$B_{\rho_2}(p)$. On $B_{\rho_1}(p)$, where $\chi=1$,
	\begin{align}\label{eq:Znu_computation}
		Z_i=\nabla_gx_i,\qquad
		Z_0=\frac1\lambda\sum_{j=1}^4
		x_j\frac{\partial}{\partial x_j},
	\end{align}
	where the second identity follows from the Gauss lemma.
	
	For $f\in C^\infty(M)$, define
	\begin{align*}
		q_f=d_A^-\bigl(\iota_{\nabla_gf}F_A\bigr).
	\end{align*}
	Let $\{E_a\}$ be a local orthonormal frame with dual
	coframe $\{\theta^a\}$. The Bianchi identity and the self-duality of $F_A$ give
	\begin{align}\label{eq:gradient_contraction_source}
		q_f=P_-\left[
		(\Hess_gf)_a{}^b
		\theta^a\wedge\iota_{E_b}F_A
		\right].
	\end{align}
	Since $\sum_a\theta^a\wedge\iota_{E_a}F_A=2F_A$, the trace of $\Hess_gf$ has zero anti-self-dual
	projection. Thus $\Hess_gf$ in
	\eqref{eq:gradient_contraction_source} may be replaced by $\Hess_g^0 f$, its trace-less part.
	
	Define
	\begin{align}\label{eq:basic_definition}
		\eta_\nu=L_A^{-1}q_{\phi_\nu},
		\quad
		\xi_\nu=(d_A^-)^*\eta_\nu,
		\quad
		I_\nu=-\iota_{Z_\nu}F_A+\xi_\nu,
		\qquad \nu=0,\ldots,4.
	\end{align}
	The fields $\eta_\nu$ are uniquely determined by the
	invertibility of $L_A$, and all these fields are smooth
	by elliptic regularity. Hessian symmetry and the Yang--Mills
	equation imply that the $1$-form $I_\nu$ is the $L^2$-orthogonal projection
	of $-\iota_{Z_\nu}F_A$ onto tanget space
	$\mathcal H_A=\ker d_A^*\cap\ker d_A^-$. In fact, we have
	\begin{align*}
		d_a^*(\iota_{\nabla f}F_a)
		&=-(\nabla^i\nabla^kf)F_{ki}
		-(\nabla^kf)\nabla_a^iF_{ki}=0.
	\end{align*}
	Moreover, the required orthogonal decomposition is
	\begin{align*}
		-\iota_{Z_\nu}F_A=I_\nu-\xi_\nu
	\end{align*}
	The relation between $I_\nu$ and Donaldson's coordinate tangent vectors will be established in Section~\ref{sec:parameter_estimates}.
	
	It is useful to estimate the covariant derivatives of
	$F_A$, $\eta_\nu$, and $\xi_\nu$. (Recall $r=\dist_g(p,x)$, $\ell=\lambda+r$, and $L=1+\log(1/\lambda)$.)
	
	\begin{lemma}\label{lem:fields_estimates}
		For every integer $j\geq0$, there exists $C_j>0$
		such that, for all $0<\lambda<\lambda_*$,
		\begin{align}
			|\nabla_A^jF_A|
			&\leq C_j\lambda^2\ell^{-4-j},
			\label{eq:curvature_bound}\\
			|\nabla_A^j\eta_i|
			&\leq C_j\lambda^2\ell^{-1-j},
			\qquad
			|\nabla_A^j\eta_0|
			\leq C_j\lambda L\ell^{-j},
			\label{eq:eta_bound}\\
			|\nabla_A^j\xi_i|
			&\leq C_j\lambda^2\ell^{-2-j},
			\qquad
			|\nabla_A^j\xi_0|
			\leq C_j\lambda L\ell^{-1-j},
			\label{eq:xi_bound}
		\end{align}
		The constants $C_j$ depend only on $g$, the fixed
		cutoffs, and $j$, and are independent of $\lambda$,
		$p$, and the chosen oriented orthonormal frame.
	\end{lemma}
	
	\begin{proof}
		Fix $x\in M$ and set $\ell_0(x)=\theta\ell(x)$ for some fined $\theta$.
		Choose $\theta>0$, independently of $x$, $\lambda$,
		and $p$, so that $B_{4\ell_0}(x)$ is contained in a normal
		coordinate neighborhood and
		\begin{align*}
			\frac12\ell(x)\leq\ell(y)\leq2\ell(x),
			\qquad y\in B_{4\ell_0}(x).
		\end{align*}
		By \eqref{eq:sharp_curvature_decay},
		\begin{align*}
			\ell_0^2\|F_A\|_{L^\infty(B_{4\ell_0}(x))}
			\leq C\theta^2\lambda^2\ell(x)^{-2}
			\leq C\theta^2.
		\end{align*}
		Rescale $B_{4\ell_0}(x)$ to a ball of radius $4$, and
		choose radial gauge for the rescaled connection
		$\widetilde A$. Writing $\widetilde g$ for the
		rescaled metric and $\widetilde F=F_{\widetilde A}$,
		the radial gauge formula and the Yang--Mills equation
		give
		\begin{align*}
			\widetilde A_a(y)
			=\int_0^1t y^b\widetilde F_{ba}(ty)\,dt,
			\qquad
			(d+d_{\widetilde g}^*)\widetilde F
			=\widetilde A\#\widetilde F,
		\end{align*}
		where $\#$ denotes tensor contractions and Lie
		brackets. The first identity gives
		$\|\widetilde A\|_\infty
		\leq C\|\widetilde F\|_\infty$.
		Interior $W^{1,q}$ estimates for the second identity,
		with $q>4$, control $\widetilde F$; differentiating
		the first identity then controls the corresponding
		derivatives of $\widetilde A$. Repeating this argument
		on smaller balls gives bounds of every order
		proportional to $\|\widetilde F\|_\infty$.
		Scaling back yields \eqref{eq:curvature_bound}. The choice of $\theta$ is independent of $j$.
		
		In these gauges, the coefficients of the rescaled
		operator $L_A$ and their derivatives are uniformly
		bounded. Hence, if $L_Au=f$ on $B_{2\ell_0}(x)$,
		interior elliptic estimates give
		\begin{align}\label{eq:local_elliptic_estimate}
			|\nabla_A^ju(x)|
			\leq C_j\Bigl(
			\ell_0^{-j}\|u\|_{L^\infty(B_{2\ell_0}(x))}
			+\ell_0^{2-j}\sum_{h=0}^{j+1}\ell_0^h
			\|\nabla_A^hf\|_{L^\infty(B_{2\ell_0}(x))}
			\Bigr).
		\end{align}
		
		On $B_{\rho_1}(p)$, the normal coordinate expansions of $\Hess_g x_i$ and $\Hess_g(r^2/2)$ give
		\begin{align*}
			|\nabla_g^h\Hess_g^0\phi_i|
			\leq C_h\ell^{1-h},
			\qquad
			|\nabla_g^h\Hess_g^0\phi_0|
			\leq C_h\lambda^{-1}\ell^{2-h}
		\end{align*}
		for every $h\geq0$. Combining these inequalities with
		\eqref{eq:gradient_contraction_source} and the
		curvature bounds \eqref{eq:curvature_bound} gives
		\begin{align*}
			|\nabla_A^hq_{\phi_i}|
			\leq C_h\lambda^2\ell^{-3-h},
			\qquad
			|\nabla_A^hq_{\phi_0}|
			\leq C_h\lambda\ell^{-2-h}.
		\end{align*}
		In dimension four, splitting the integrals into
		balls and dyadic annuli yields
		\begin{align}
			\int_M
			\bigl(\dist_g(x,y)^{-2}+1\bigr)
			\ell(y)^{-3}\,dv_g(y)
			&\leq C\ell(x)^{-1},
			\nonumber\\
			\int_M
			\bigl(\dist_g(x,y)^{-2}+1\bigr)
			\ell(y)^{-2}\,dv_g(y)
			&\leq CL.
			\label{eq:green_convolution_bounds}
		\end{align}
		The kernel estimate \eqref{eq:two_form_green_bound}
		and \eqref{eq:green_convolution_bounds} therefore imply
		\begin{align*}
			|\eta_i|\leq C\lambda^2\ell^{-1},
			\qquad
			|\eta_0|\leq C\lambda L.
		\end{align*}
		Applying \eqref{eq:local_elliptic_estimate} to
		$L_A\eta_\nu=q_{\phi_\nu}$ gives \eqref{eq:eta_bound}. 
		
		Finally, $\xi_\nu=(d_A^-)^*\eta_\nu$ together with \eqref{eq:eta_bound} imply \eqref{eq:xi_bound}.
	\end{proof}

	\subsection{Parameter derivatives and conormal notation}
	\label{subsec:conormal_notation}
	
	We distinguish differentiation in the parameters $(\lambda,p)$
	from differentiation in the spatial variable $x\in M$.
	At each point $(\lambda,p)$ of the parameter space
	$(0,\lambda_*)\times M$, an infinitesimal variation is
	determined by a change in the scale $\lambda$ and a tangent
	vector describing the variation of the center $p$.
	Accordingly, let
	\begin{align*}
		\pi_M:(0,\lambda_*)\times M\longrightarrow M
	\end{align*}
	be the projection onto $M$, and define the rank-five
	vector bundle
	\begin{align*}
		\mathcal E=\underline{\mathbb R}\oplus\pi_M^*TM,
		\qquad
		\mathcal E_{(\lambda,p)}=\mathbb R\oplus T_pM,
	\end{align*}
	where $\underline{\mathbb R}$ denotes the trivial real
	line bundle over the parameter space. We identify
	$\mathcal E$ with the tangent bundle of
	$(0,\lambda_*)\times M$ by
	\begin{align*}
		(c,v)\longmapsto c\partial_\lambda+v,
		\qquad
		c\in\mathbb R,\quad v\in T_pM.
	\end{align*}
	
	We equip $(0,\lambda_*)\times M$ with the product metric
	$d\lambda^2+g$ and denote its Levi-Civita connection,
	viewed as a connection on $\mathcal E$, by
	$\nabla^{\mathcal E}$. The same notation is used for
	the induced connections on tensor bundles formed from
	$\mathcal E$ and $\mathcal E^*$. In particular, $\partial_\lambda$ is parallel, and covariant differentiation in the $M$-directions agrees with the Levi-Civita connection of $g$.
	
	For tensor fields on the parameter space $(0,\lambda_*)\times M$, write
	\begin{align*}
		D=\lambda\nabla^{\mathcal E}_{\partial_\lambda},
	\end{align*}
	and let $\nabla_p$ denote the full covariant derivative
	in the $M$-directions, with $\lambda$ held fixed.
	More precisely, for $v\in T_pM$ and a tensor field
	$T=T(\lambda,p)$, we define
	\begin{align*}
		(\nabla_pT)(v)=\nabla^{\mathcal E}_{(0,v)}T.
	\end{align*}
	In local coordinates $(p^1,\ldots,p^4)$ on $M$,
	the components of $\nabla_pT$ are the covariant
	derivatives
	$\nabla^{\mathcal E}_{\partial_{p^i}}T$,
	$i=1,\ldots,4$. We write $\nabla_p^jT$ for the
	full $j$th covariant derivative in these directions.
	In particular, $D$ agrees with
	$\lambda\partial_\lambda$ on scalar functions,
	and $D\partial_\lambda=0$.
	
	For a tensor field $T=T(\lambda,p)$, the notation
	$T=\mathcal O_{\mathrm{con}}(\lambda^\mu)$ means
	that, for every pair of integers $k,j\geq0$,
	\begin{align*}
		|D^k\nabla_p^jT|_{d\lambda^2+g}
		\leq C_{k,j}\lambda^\mu,
		\qquad
		(\lambda,p)\in(0,\lambda_*)\times M.
	\end{align*}
	Here the norm is induced by the product metric on
	the corresponding tensor bundle. Since $D$ commutes
	with $\nabla_p$, these estimates also control all
	ordered compositions of scale $\lambda$ and center $p$ derivatives.
	If an estimate is asserted only through order $m$,
	we require the inequality only for $k+j\leq m$.
	Similarly,
	$T=\mathcal O_{\mathrm{con}}(\lambda^\mu L^N)$
	means that the right-hand side is replaced by
	$C_{k,j}\lambda^\mu L^N$, where
	$L=1+\log(1/\lambda)$ and the same exponent $N$
	is used for all derivatives under consideration.
	
	For $\ad P$-valued tensor fields on $M$, we write $\nabla_A$ for spatial covariant differentiation, using the connection induced by $A$ on $\operatorname{ad}P$ and the Levi-Civita connection of $g$ on tensor indices. These derivatives act in the spatial variable $x\in M$, with the parameters $(\lambda,p)$ held fixed, and are distinct from the parameter derivatives $D$ and $\nabla_p$.

	All estimates are uniform in $(\lambda,p)$ and in the
	choice of oriented orthonormal frame. Their constants
	may depend on $g$, the fixed cutoffs, and the derivative
	orders, but not on $\lambda$ or $p$. The same collar
	$(0,\lambda_*)\times M$ is used for all derivative orders.
	
	When only finitely many derivatives are considered,
	the exponent $N$ in the logarithmic factor $L^N$
	may depend on the maximal derivative order.
	In particular, estimates involving different
	logarithmic powers may be combined by enlarging $N$

	\section{Parameter derivatives and metric estimates}
	\label{sec:parameter_estimates}
	
	We first state the main estimates established in this section.
	Recall that the fields $I_\nu$, $\nu=0,\ldots,4$, defined in \eqref{eq:basic_definition}, belong to the tangent
	space $\mathcal H_A$.
	
	Let $E_1,\ldots,E_4$ be a local oriented orthonormal
	frame of $TM$. At $[A]=\Phi_D^{-1}(\lambda,p)$, define
	the coordinate tangent vectors by
	\begin{align}\label{eq:definition_ei}
		e_0=d(\Phi_D^{-1})_{(\lambda,p)}
		(\partial_\lambda),
		\quad
		e_i=d(\Phi_D^{-1})_{(\lambda,p)}
		(0,E_i(p)),
		\qquad i=1,\ldots,4.
	\end{align}
	We identify these vectors with their horizontal
	representatives in $\mathcal H_A$ via the canonical identification $T_{[A]}\mathcal M\cong\mathcal H_A$. Define a matrix
	$\mathsf C=(\mathsf C_\nu{}^\mu)$ by
	\begin{align*}
		I_\nu=\sum_{\mu=0}^4\mathsf C_\nu{}^\mu e_\mu,
		\qquad \nu=0,\ldots,4.
	\end{align*}
	and write $\calN=\calC^{-1}$ wherever $\calC$ is invertible.
	Thus $\calC$ describes the coordinate components of the
	projected fields $I_\nu$, while $\calN$ expresses the coordinate
	tangent vectors in terms of these fields.

	In Donaldson's coordinates $(\lambda,p)$, write
	\begin{align}
		G_D:=(\Phi_D^{-1})^*G
		&=A\,d\lambda^2
		+2B_i\,d\lambda\,dp^i
		+C_{ij}\,dp^i\,dp^j,
		\label{eq:definition_GD}\\
		G_0&=2\,d\lambda^2
		+g_{ij}(p)\,dp^i\,dp^j
		\nonumber
	\end{align}
	as metrics on $(0,\lambda_*)\times M$, here $A$ is a function, $B$ is a $1$-form on $M$,
	and $C$ is a symmetric $2$-tensor on $M$, all depending
	on $(\lambda,p)$.
	
	Our main result in this section is (the differentiation symbols $D$ and $\nabla_p^j$ adhere to the definitions from Section~\ref{subsec:conormal_notation}),

	\begin{theorem}\label{thm:uniform_parameter_metric}
		After decreasing $\lambda_*$, for every
		$(\lambda,p)\in(0,\lambda_*)\times M$ and
		$[A]=\Phi_D^{-1}(\lambda,p)$, the fields
		$I_0,\ldots,I_4$ form a basis of
		$\mathcal H_A\cong T_{[A]}\mathcal M$.
		
		Moreover, for every pair of integers $k,j\geq0$,
		there exist constants $C_{k,j}>0$ and
		$N_{k,j}\geq0$ such that
		\begin{align}\label{eq:main_response_estimates}
			|D^k\nabla_p^j(\calC-\operatorname{Id})|
			+|D^k\nabla_p^j(\calN-\operatorname{Id})|
			\leq C_{k,j}\lambda^2L^{N_{k,j}}.
		\end{align}
		The metric coefficients of $G_D$ satisfy
		\begin{align}
			|A-2|+|B|+|C-g|
			&\leq C\lambda^2L^N,
			\label{eq:main_metric_values}\\
			|D^k\nabla_p^j(G_D-G_0)|
			&\leq C_{k,j}\lambda L^{N_{k,j}},
			\qquad k+j\geq1
			\label{eq:main_metric_derivatives}\\
			|D(A-2)|+|DB|
			&\leq C\lambda^2L^N.
			\label{eq:main_dilation_estimates}
		\end{align}
		All estimates hold for
		$(\lambda,p)\in(0,\lambda_*)\times M$, with constants
		independent of $\lambda$, $p$, and the chosen
		oriented orthonormal frame.
	\end{theorem}
	
	A direct consequence of Theorem~\ref{thm:uniform_parameter_metric} is the following:
	
	\begin{corollary}\label{cor:coarse_conormal_estimates}
		For every $0<\delta<1$,
		\begin{align}
			\calC-\operatorname{Id},\quad
			\calN-\operatorname{Id}
			&=\mathcal O_{\mathrm{con}}(\lambda^{2-\delta}),
			\nonumber\\
			G_D-G_0
			&=\mathcal O_{\mathrm{con}}(\lambda^{1-\delta}).
			\label{eq:main_coarse_conormal}
		\end{align}
		These estimates hold on the same collar
		$0<\lambda<\lambda_*$ for every $\delta$.
	\end{corollary}
		
	We first use Donaldson's defining
	equations \eqref{eq:weighted_energy_coordinates}
	to establish zeroth-order estimates for
	$\calC-\operatorname{Id}$ and $\calN-\operatorname{Id}$.
	We then prove the higher parameter estimates inductively from the elliptic equations arising from rewriting $L_A\eta_\nu = q_{\phi_\nu}$.
	This induction treats the matrices $\calC,\calN$, the curvature, parameters $\xi_\nu,\eta_\nu$ in the definition of projection fields $I_\nu$, and the connection variation together. Finally, the transformation formula between the Gram matrix of the basis $\{I_\nu\}$ and the matrix of the metric $G_D$ transfers these estimates to those for $G_D$.

	\subsection{$C^0$ Estimates for $\calC$ and $\calN$}
	
	As shown in Subsection~\ref{subsec:basic_parameters_fields},
	the decomposition
	\begin{align}\label{eq:orthogonal_decomposition}
		-\iota_{Z_\nu}F_A=I_\nu-\xi_\nu
	\end{align}
	is orthogonal, with $I_\nu$ the harmonic projection
	of $-\iota_{Z_\nu}F_A$. The spatial estimates for
	$F_A$, $\eta_\nu$, and $\xi_\nu$ in
	Lemma~\ref{lem:fields_estimates} provide control of
	the projected fields $I_\nu$.
	
	To estimate $G_D=(\Phi_D^{-1})^*G$, we compare the projected
	fields $I_\nu$ with the tangent frame $e_0,\ldots,e_4$
	defined in \eqref{eq:definition_ei}. Showing that $\calC$
	is close to the identity will establish that the $I_\nu$
	form a basis of $\mathcal H_A$ and allow us to express
	$G_D$ through their Gram matrix.
	
	The coefficients $\calC_\nu{}^0$ and $\calC_\nu{}^j$
	describe the changes of Donaldson's scale $\lambda$ and center $p$
	in the direction $I_\nu$. The following computations are adapted from Groisser and Parker \cite[Sections 4–5]{GP89}, yielding two identities for the entries of $\calC$ that serve to estimate its parameter derivatives.
	
	Set
	\begin{align*}
		\gamma(y)=b\bigl(\dist_g(p,y)/s\bigr)=b(r/s),
		\qquad s=K\lambda,
	\end{align*}
	and write $\gamma_a=\partial_{x_a}\gamma$ in
	normal coordinates centered at $p$.
	When differentiating $\gamma$ with respect to the
	center $p$, we keep the evaluation point $y\in M$
	and the scale $\lambda$ fixed. The first variation
	of distance gives
	\begin{align*}
		\partial_{p^j}\gamma=-\gamma_j.
	\end{align*}
	Since $\gamma_a=\partial_{x_a}\gamma$ is defined using normal coordinates
	centered at $p$, we must account for the change
	of these coordinates as $p$ varies. Let $Y_j$
	denote the velocity field of the moving normal coordinate
	chart when its center varies in direction $e_j$,
	with the orthonormal frame parallel transported.
	Differentiating $\gamma_a$ with respect to the center,
	while keeping the evaluation point in $M$ and the scale
	$s$ fixed, gives
	\begin{align*}
		\partial_{p^j}\gamma_a=-Y_j(\gamma_a).
	\end{align*}
	The first variation of distance also gives
	$Y_jr=x_j/r$.
	
	Thus Donaldson's defining
	equations \eqref{eq:weighted_energy_coordinates} become
	\begin{align}
		\int_M\gamma|F_A|^2\,dv_g&=4\pi^2,
		\label{eq:refined_Donaldson_definition_he}\\
		\int_M\gamma_a|F_A|^2\,dv_g&=0,
		\qquad a=1,\ldots,4.
		\label{eq:refined_Donaldson_definition_cs}
	\end{align}
	Define
	\begin{align*}
		\mathcal J
		&=\int_M
		\langle\nabla\gamma,\nabla r^2\rangle_g
		|F_A|^2\,dv_g,\\
		\mathbb M_{aj}
		&=s^2\int_M Y_j(\gamma_a)|F_A|^2\,dv_g,\qquad
		m_a=s^{-1}\int_M b''(r/s)x_a|F_A|^2\,dv_g.
	\end{align*}
	In particular, $\mathbb M$ is $s^2$ times the Hessian
	of $R_A(s,\cdot)$ at $p$, with $A$ and $s$ held fixed.
	
	Unsubscripted pairings below are $L^2(M)$ pairings.
	For a weight $f\in C^\infty(M)$ held fixed during the
	variation, the Yang--Mills equation, the
	pointwise self-dual stress identity together with \eqref{eq:orthogonal_decomposition} give
	\begin{align}\label{eq:weighted_energy_variation}
		\delta_{I_\nu}\int_M f|F_A|^2\,dv_g
		=\int_M Z_\nu(f)|F_A|^2\,dv_g
		-2\langle\eta_\nu,q_f\rangle,
	\end{align}
	where
	$\langle\eta_\nu,q_f\rangle
	=\langle\xi_\nu,\iota_{\nabla f}F_A\rangle$.
	Writing the center variation $\partial_{p^j}\gamma_a$ in terms of $Y_j$ and
	retaining these pairings in the computations of
	Groisser--Parker \cite[\text{Sections }4\text{--}5]{GP89}, we obtain
	\begin{align}
		\left( \calC_\nu{}^0-\delta_\nu{}^0\right)
		&=-\frac{4\lambda}{\mathcal J}
		\langle\eta_\nu,q_\gamma\rangle,
		\label{eq:scale_response}\\
		\begin{split}
			\mathbb M_{aj}
			(\calC_\nu{}^j-\delta_\nu{}^j)
			={}&
			\delta_\nu{}^i s^2
			\int_M(Z_i-Y_i)(\gamma_a)|F_A|^2\,dv_g\\
			&-2s^2\langle\eta_\nu,q_{\gamma_a}\rangle
			-Km_a\left( \calC_\nu{}^0-\delta_\nu{}^0\right).
		\end{split}
		\label{eq:center_response}
	\end{align}
	After decreasing $\lambda_*$, Proposition~4.1,
	Lemma~4.4, and the proof of Proposition~5.2 of
	\cite{GP89} give the uniform bounds
	\begin{align}\label{eq:uniform_bounds}
		|\mathcal J|^{-1}+\|\mathbb M^{-1}\|
		+\max_a|m_a|&\le C,\\
		s^2\left|
		\int_M(Z_i-Y_i)(\gamma_a)|F_A|^2\,dv_g
		\right|&\le C\lambda^2.
	\end{align}
	
	For $\calC$ and its inverse $\calN$, we have
	
	\begin{lemma}\label{lem:initial_response_bounds}
		After decreasing $\lambda_*$, $\calC$ is invertible and
		\begin{align}\label{eq:initial_response_bounds}
			\calC-\operatorname{Id}=\mathcal O(\lambda^2L),
			\qquad
			\calN-\operatorname{Id}=\mathcal O(\lambda^2L),
		\end{align}
		uniformly for $(\lambda,p)\in(0,\lambda_*)\times M$.
	\end{lemma}
	
	\begin{proof}
		On $\mathscr A_\lambda=\{s\le r\le2s\}$, we have $\ell=\lambda+r\asymp\lambda$
		and $\operatorname{Vol}(\mathscr A_\lambda)\le C\lambda^4$.
		Lemma~\ref{lem:fields_estimates} therefore gives
		\begin{align*}
			\|\xi_i\|_{L^2(\mathscr A_\lambda)}
			\le C\lambda^2,\qquad
			\|\xi_0\|_{L^2(\mathscr A_\lambda)}
			\le C\lambda^2L.
		\end{align*}
		Since $\nabla\gamma$ and $\nabla\gamma_a$ are supported
		in $\mathscr A_\lambda$, with pointwise norms bounded by
		$C\lambda^{-1}$ and $C\lambda^{-2}$ respectively,
		Cauchy--Schwarz and $\|F_A\|_2^2=8\pi^2$ imply
		\begin{align*}
			\lambda|\langle\eta_\nu,q_\gamma\rangle|
			+s^2|\langle\eta_\nu,q_{\gamma_a}\rangle|
			\le C\|\xi_\nu\|_{L^2(\mathscr A_\lambda)}
			\le C\lambda^2L.
		\end{align*}
		Equation \eqref{eq:scale_response} first
		gives $\calC_\nu{}^0-\delta_\nu{}^0=\mathcal O(\lambda^2L)$.
		Equation \eqref{eq:center_response},
		together with the uniform bounds \eqref{eq:uniform_bounds}, then gives
		$\calC-\Id=\mathcal O(\lambda^2L)$.
		Taking $\lambda_*$ small enough that
		$\|\calC-\Id\|<1/2$, we obtain $\calN-\Id
		=\mathcal O(\lambda^2L)$.
	\end{proof}
	
	\begin{remark}\label{rmk:Inu_basis}
		From Lemma~\ref{lem:initial_response_bounds}, we obtain that, $I_0,\ldots,I_4$ form a basis of
		$\mathcal H_A$, and $e_\mu=\calN_\mu{}^\nu I_\nu$.
	\end{remark}

	\subsection{Higher Covariant Derivative Estimates for $\calC$ and $\calN$
	}
	
	Lemma~\ref{lem:initial_response_bounds} compares $I_\nu$ and
	$e_\nu$ at order zero. We next establish uniform estimates for the scale
	and center derivatives of matrices
	$\calC$ and $\calN$. To this end, we also need
	estimates for the parameter derivatives of
	$F_A$, $\eta_\nu$, and $\xi_\nu$. This requires differentiating
	\eqref{eq:scale_response}, \eqref{eq:center_response},
	and the elliptic equations $L_A\eta_\nu=q_{\phi_\nu}$.
	Since the gauge class $[A]=\Phi_D^{-1}(\lambda,p)$
	varies with $(\lambda,p)$, we must specify how to compare
	the corresponding fields associated with these connections
	at different parameter values. Our construction below identifies the
	varying connections and tensor fields with objects on
	fixed bundles over $M$.
	
	We consider one-parameter variations of both $\lambda$
	and $p$. Fix $\alpha\in\mathbb R$ and $v\in T_pM$, with
	$|\alpha|+|v|_g\leq1$, and set
	\begin{align}\label{eq:parameter_curve}
		\lambda_\tau=\lambda e^{\alpha\tau},\qquad
		p_\tau=\exp_p(\tau v),\qquad
		v_\tau^0=\alpha\lambda_\tau.
	\end{align}
	Let the oriented orthonormal frame $E_i(\tau)$ be parallel along $p_\tau$, and set
	$v_\tau^i=v^i=\langle v,E_i(0)\rangle_g$. Thus the tangent vector to \eqref{eq:parameter_curve}
	at $\tau=0$ is $\alpha\lambda\partial_\lambda+v$.
	Varying $\alpha$ and $v$ will allow us to recover
	mixed derivatives involving $D$
	and $\nabla_p$.
	By the slice theorem and the horizontal
	distribution $\ker d_a^*$ \cite[Sections~1--2]{GP87},
	$\Phi_D^{-1}(\lambda_\tau,p_\tau)$ has a smooth lift
	$A_\tau$ with
	\begin{align}\label{eq:horizontal_velocity_lift}
		\dot A_\tau=v_\tau^\mu\calN_\mu{}^\nu I_\nu
		\in\mathcal H_{A_\tau}.
	\end{align}
	Here $I_\nu$ and $\calN$ are evaluated at
	$(\lambda_\tau,p_\tau)$, using the frame $E_i(\tau)$.
	The horizontal condition removes the infinitesimal
	gauge freedom in the choice of $A_\tau$. Once the initial representative $A_0=A$ is fixed,
	the horizontal condition determines the lift locally
	in $\tau$. Only invertibility of $d_{A_\tau}^*d_{A_\tau}$ for
	$\lambda_\tau>0$ is used here.

	We next construct diffeomorphisms identifying a fixed
	neighborhood of the initial center $p$ with
	neighborhoods of the varying centers $p_\tau$. Choose a smooth isotopy $\Phi_\tau$ of $M$, with
	$\Phi_0=\Id$, whose restriction to
	$B_{\rho_0}(p)$ is given by
	\begin{align*}
		\exp_p\bigl(x^iE_i(0)\bigr)
		\longmapsto
		\exp_{p_\tau}\bigl(e^{\alpha\tau}x^iE_i(\tau)\bigr).
	\end{align*}
	Choose the extension so that all finite spatial and
	$\tau$ derivatives are uniformly bounded, independently
	of the initial center, the chosen orthonormal frame,
	and $(\alpha,v)$ with $|\alpha|+|v|_g\leq1$.
	The choice of $\Phi_\tau$ has a specific purpose:
	it follows both the center $p_\tau$ and the scale
	$\lambda_\tau$. Pulling back by
	$\Phi_\tau$ therefore compares the concentrating
	fields relative to the same center and scale. When $v=0$, we make the more specific choice that
	$\Phi_\tau$ is the global flow of $\alpha Y$, where $Y=\nabla_g(\chi r^2/2)=\lambda Z_0$. 
	To compare the connections on a fixed bundle, lift
	$\Phi_\tau$ to $P$ using a smooth reference parallel
	transport. Let $\widetilde B_\tau$ denote the connection obtained
	by pulling back $A_\tau$ under the chosen lift of
	$\Phi_\tau$. Its derivative contains an infinitesimal
	gauge term $d_{\widetilde B_\tau}\nu_\tau$, where
	$\nu_\tau\in\Omega^0(\ad P)$ depends on the chosen
	lift, in
	addition to the variation of $A_\tau$ and the
	contraction of its curvature with the velocity field $Y_\tau
	=(\partial_\tau\Phi_\tau)\circ\Phi_\tau^{-1}$. A time-dependent gauge, obtained by a pointwise
	$\SU(2)$-valued ODE, removes
	this term. We denote the resulting connection by
	$B_\tau$, with $B_0=A$. In this gauge,
	\begin{align}\label{eq:transported_connection_velocity}
		\mathcal K_\tau:=B_\tau'
		=
		\Phi_\tau^*\left(
		\dot A_\tau+\iota_{Y_\tau}F_{A_\tau}
		\right),
	\end{align}
	All pullbacks below include this gauge action. Thus $\mathcal K_\tau$ records the variation of the
	connection after the motion of the center and scale
	has been taken into account.
	
	To identify the anti-self-dual $2$-form bundles, set
	$g_\tau=e^{-2\alpha\tau}\Phi_\tau^*g$,
	$P_\tau=P_-(g_\tau)$, and
	\begin{align}\label{eq:polar_identification}
		T_\tau&=P_\tau P_0+(1-P_\tau)(1-P_0),\nonumber\\
		J_\tau&=T_\tau(T_\tau^\dagger T_\tau)^{-1/2}.
	\end{align}
	Here $T_\tau^\dagger$ is the adjoint with respect to
	the $g$ form metric on the source and the $g_\tau$
	form metric on the target.
	For $\tau$ near zero, $J_\tau$ is an isometry satisfying
	$P_\tau J_\tau=J_\tau P_0$ and $J_0=\operatorname{Id}$. In particular, $J_\tau^{-1}$ maps
	$\Lambda_-^2(g_\tau)$ isometrically onto
	$\Lambda_-^2(g)$. This allows us to differentiate
	the potentials $\eta_\nu$ within the fixed bundle
	$\Lambda_-^2(g)\otimes\ad P$.
	We can now define the parameter derivatives used
	below. With all pullbacks understood to include the
	gauge transformation above, set
	\begin{align*}
		F_\tau=\Phi_\tau^*F_{A_\tau},
		\qquad
		u_{\nu,\tau}=J_\tau^{-1}\Phi_\tau^*\eta_\nu,
		\qquad
		w_{\nu,\tau}=\Phi_\tau^*\xi_\nu.
	\end{align*}
	These are fields on fixed bundles over $M$. We write $F^{(k)}=\partial_\tau^kF_\tau|_0$,
	$\eta_\nu^{(k)}=\partial_\tau^ku_{\nu,\tau}|_0$,
	$\xi_\nu^{(k)}=\partial_\tau^kw_{\nu,\tau}|_0$, and
	$\mathcal K^{(k)}=\partial_\tau^k\mathcal K_\tau|_0$.
	Spatial covariant derivatives of these fields at
	$\tau=0$ are taken using $A$ and $g$ and are denoted
	by $\nabla_A$.
	For $\calC$ and $\calN$, the superscript $(k)$ denotes
	the $k$th covariant derivative along
	\eqref{eq:parameter_curve}, using the connection
	induced by $\nabla^{\mathcal E}$. We regard $\calC$ and $\calN$ as sections of
	$\operatorname{End}(\mathcal E)$. In particular,
	\begin{align*}
		\calC^{(1)}
		=\alpha D\calC+\nabla_v\calC,
		\qquad
		\calN^{(1)}
		=\alpha D\calN+\nabla_v\calN
	\end{align*}
	at $(\lambda,p)$.

	We shall establish the following bounds, where $i=1,\ldots,4$
	and $k,j\geq0$:
	\begin{align}
		\nabla_A^j\eta_i^{(k)}
		&=\mathcal O(\lambda^2\ell^{-1-j}L^N),
		\qquad
		\nabla_A^j\eta_0^{(k)}
		=\mathcal O(\lambda\ell^{-j}L^N),
		\label{eq:parameter_potential_bounds}\\
		\nabla_A^j\xi_i^{(k)}
		&=\mathcal O(\lambda^2\ell^{-2-j}L^N),
		\qquad
		\nabla_A^j\xi_0^{(k)}
		=\mathcal O(\lambda\ell^{-1-j}L^N),
		\label{eq:parameter_projection_bounds}\\
		\nabla_A^j\mathcal K^{(k)}
		&=\mathcal O(\lambda^2\ell^{-2-j}L^N),
		\label{eq:parameter_connection_bounds}\\
		\nabla_A^jF^{(k)}
		&=\mathcal O(\lambda^2\ell^{-3-j}L^N),
		\qquad \
		k\geq1,
		\label{eq:parameter_curvature_bounds}\\
		(\calC-\Id)^{(k)},
		(\calN-\Id)^{(k)}
		&=\mathcal O(\lambda^2L^N).
		\label{eq:parameter_response_bounds}
	\end{align}
	For $v=0$, the additional bounds are
	\begin{align}
		\nabla_A^j\mathcal K^{(k)}
		&=\mathcal O(\lambda^2\ell^{-1-j}L^N),
		\label{eq:parameter_dilation_connection}\\
		\nabla_A^jF^{(k)}
		&=\mathcal O(\lambda^2\ell^{-2-j}L^N),\qquad k\geq1.
		\label{eq:parameter_dilation_curvature}
	\end{align}
	Here and below, $N$ and the implicit constants may
	depend on the derivative orders, but are independent
	of $\lambda$, $p$, the chosen orthonormal frame, and
	$(\alpha,v)$ satisfying $|\alpha|+|v|_g\leq1$. A bound at a given parameter
	order $k$ is understood to hold for every finite spatial order $j$.
	
	We prove
	\eqref{eq:parameter_potential_bounds}--\eqref{eq:parameter_dilation_curvature}
	by induction on the parameter order $k$, with every finite
	spatial order $j$ included at each stage.
	At $k=0$, Lemma~\ref{lem:fields_estimates} gives the bounds
	for $F_A$, $\eta_\nu$, and $\xi_\nu$ in
	\eqref{eq:curvature_bound}--\eqref{eq:xi_bound}, while
	Lemma~\ref{lem:initial_response_bounds} gives the bounds
	for $\calC-\Id$ and $\calN-\Id$ in
	\eqref{eq:initial_response_bounds}.
	Lemma~\ref{lem:parameter_transport} supplies the bounds
	for $\mathcal K^{(0)}$ in
	\eqref{eq:parameter_connection_bounds} and, when $v=0$,
	\eqref{eq:parameter_dilation_connection}.
	Suppose now that the estimates hold through parameter
	order $k-1$, where $k\geq1$.
	Lemma~\ref{lem:parameter_elliptic_step} first obtain
	the bound for $F^{(k)}$ in
	\eqref{eq:parameter_curvature_bounds}, and then obtain the bounds for
	$\eta_\nu^{(k)}$ and $\xi_\nu^{(k)}$ in
	\eqref{eq:parameter_potential_bounds} and
	\eqref{eq:parameter_projection_bounds}.
	Lemma~\ref{lem:parameter_response_step} next establishs
	\eqref{eq:parameter_response_bounds} for
	$(\calC-\Id)^{(k)}$ and $(\calN-\Id)^{(k)}$,
	and then establishs
	\eqref{eq:parameter_connection_bounds} for
	$\mathcal K^{(k)}$, closing the induction.
	When $v=0$, the sharper bounds
	\eqref{eq:parameter_dilation_connection} and
	\eqref{eq:parameter_dilation_curvature} propagate through
	the same steps.
	Finally, polarization and the Ricci commutation
	identities yield \eqref{eq:main_response_estimates},
	as shown at the end of the subsection.
	
	\begin{lemma}[Transport and initial estimates]
		\label{lem:parameter_transport}
		In the transport above,
		\begin{align}
			F_\tau'
			&=d_{B_\tau}\mathcal K_\tau,
			\label{eq:transported_connection_equation}
			\\
			\mathcal K_\tau
			&=\iota_{Y_\tau-v_\tau^\mu Z_\mu}F_\tau
			+v_\tau^\mu\xi_\mu
			+v_\tau^\mu(\calN-\operatorname{Id})_\mu{}^\nu I_\nu.
			\label{eq:connection_velocity}
		\end{align}
		The vector fields, $I_\nu$, and $\xi_\nu$ in
		\eqref{eq:connection_velocity} are pulled back by
		$\Phi_\tau$. Equations
		\eqref{eq:parameter_connection_bounds} and
		\eqref{eq:parameter_dilation_connection} hold for $k=0$
		with $N=1$.
	\end{lemma}
	
	\begin{proof}
		By the orthogonal decomposition \eqref{eq:orthogonal_decomposition}, \eqref{eq:horizontal_velocity_lift}, and
		\eqref{eq:transported_connection_velocity},
		\begin{align*}
			\mathcal K_\tau
			&=\Phi_\tau^*\left(
			\iota_{Y_\tau}F_{A_\tau}
			+v_\tau^\mu\calN_\mu{}^\nu I_\nu\right)\\
			&=\Phi_\tau^*\left(
			\iota_{Y_\tau-v_\tau^\mu Z_\mu}F_{A_\tau}
			+v_\tau^\mu\xi_\mu
			+v_\tau^\mu(\calN-\Id)_\mu{}^\nu I_\nu\right).
		\end{align*}
		This proves \eqref{eq:connection_velocity} with the stated
		pullback convention. Naturality of curvature, including the
		gauge action, gives $F_\tau=F_{B_\tau}$; hence
		\begin{align*}
			F_\tau'=d_{B_\tau}B_\tau'
			=d_{B_\tau}\mathcal K_\tau,
		\end{align*}
		which is \eqref{eq:transported_connection_equation}.
		
		The normal coordinate variation in
		\cite[Lemma~5.3 and Section~8]{G98} shows that
		$Y_\tau-v_\tau^\mu Z_\mu$ has vanishing value and first
		spatial derivative at $p_\tau$. These identities hold
		for every $\tau$; Taylor's formula therefore gives
		\begin{align}\label{eq:transported_vector_defect}
			\left|\nabla_g^j\partial_\tau^h
			\Phi_\tau^*(Y_\tau-v_\tau^\mu Z_\mu)\big|_0\right|
			\leq C_{h,j}\ell^{2-j}.
		\end{align}
		Outside $B_{\rho_0}(p)$, this follows from uniform
		smoothness and $\ell\geq\rho_0$.
		For each $i=1,\ldots,4$, let $Y_i$ denote the
		velocity field induced by varying the center
		$p_\tau$ in the direction $E_i(\tau)$, while
		parallel transporting the normal frame and keeping
		the normal coordinates fixed.
		Choose smooth extensions of these fields to $M$
		that agree with the local definitions on
		$B_{\rho_0}(p_\tau)$ and have uniformly bounded
		spatial and $\tau$ derivatives. The same estimate \eqref{eq:transported_vector_defect}
		then holds with $Y_\tau-v_\tau^\mu Z_\mu$ replaced by
		$Y_i-Z_i$, $i=1,\ldots,4$, since each difference has the
		same vanishing value and first spatial derivative at $p_\tau$.
		Using \eqref{eq:curvature_bound}, \eqref{eq:xi_bound},
		\eqref{eq:initial_response_bounds}, and
		$|Z_i|\leq C$, $|Z_0|\leq C\ell/\lambda$,
		$\lambda L\leq C$, we obtain
		\eqref{eq:parameter_connection_bounds} for $k=0$.
		For example, the component involving $Z_0$ is bounded by
		$C\lambda^3\ell^{-3}L\leq C\lambda^2\ell^{-2}L$.
		When $v=0$, we have $v_\tau^i=0$ and
		$Y_\tau=v_\tau^0Z_0=\alpha Y$ on all of $M$.
		Equation~\eqref{eq:connection_velocity} then gives
		\eqref{eq:parameter_dilation_connection} for $k=0$.
		The same estimates hold after spatial differentiation.
	\end{proof}

	To carry out the elliptic induction step, we rewrite
	$L_{A_\tau}\eta_\nu=q_{\phi_\nu}$ on the fixed bundle
	$\Lambda_-^2(g)\otimes\ad P$. This gives an equation
	for $\eta_\nu^{(k)}$ with $L_A$ on the left, allowing us
	to apply the Green kernel and local elliptic estimates
	\eqref{eq:two_form_green_bound},
	\eqref{eq:green_convolution_bounds}, and
	\eqref{eq:local_elliptic_estimate}.
	Define the transported operator and source term by
	\begin{align*}
		\widehat L_\tau
		=J_\tau^{-1}\Phi_\tau^*L_{A_\tau}
		(\Phi_\tau^*)^{-1}J_\tau,
		\qquad
		\widehat q_{\nu,\tau}
		=J_\tau^{-1}\Phi_\tau^*q_{\phi_\nu}.
	\end{align*}
	Then $\widehat L_\tau u_{\nu,\tau}
	=\widehat q_{\nu,\tau}$ and $\widehat L_0=L_A$.
	Differentiating $k\geq1$ times at $\tau=0$ gives
	\begin{align}\label{eq:differentiated_potential_equation}
		L_A\eta_\nu^{(k)}
		=\widehat q_\nu^{(k)}
		-\sum_{h=1}^k\binom kh
		\widehat L^{(h)}\eta_\nu^{(k-h)},
	\end{align}
	where $\widehat L^{(h)}
	=\partial_\tau^h\widehat L_\tau|_0$ and
	$\widehat q_\nu^{(k)}
	=\partial_\tau^k\widehat q_{\nu,\tau}|_0$.
	We carry out the inductive step based on equation \eqref{eq:differentiated_potential_equation} in the following lemma.
	
	\begin{lemma}[The elliptic induction step]
		\label{lem:parameter_elliptic_step}
		Let $k\geq1$. Suppose that
		\eqref{eq:parameter_potential_bounds} and
		\eqref{eq:parameter_connection_bounds} hold at all
		parameter orders less than $k$. Then
		\eqref{eq:parameter_potential_bounds},
		\eqref{eq:parameter_projection_bounds}, and
		\eqref{eq:parameter_curvature_bounds} hold at order $k$.
		If, in addition, $v=0$ and
		\eqref{eq:parameter_dilation_connection}
		holds at all parameter orders less than $k$, then
		\eqref{eq:parameter_dilation_curvature}
		holds at order $k$.
	\end{lemma}

	\begin{proof}
		Differentiating \eqref{eq:transported_connection_equation}
		gives
		\begin{align*}
			F^{(k)}
			=d_A\mathcal K^{(k-1)}
			+\sum_{q=0}^{k-2}\binom{k-1}{q+1}
			[\mathcal K^{(q)}\wedge\mathcal K^{(k-2-q)}].
		\end{align*}
		The sum is empty for $k=1$. The hypotheses give
		\eqref{eq:parameter_curvature_bounds}, and give
		\eqref{eq:parameter_dilation_curvature} when $v=0$.
		
		Set $V_{g_\tau}=(\Scal_{g_\tau}/3)\operatorname{Id}
		-2W_{g_\tau}^-$.
		Since $P_\tau F_\tau=0$, the Weitzenb\"ock formula gives
		\begin{align}\label{eq:transported_weitzenbock}
			2\widehat L_\tau
			=e^{-2\alpha\tau}J_\tau^{-1}
			\bigl(\nabla_{B_\tau,g_\tau}^*
			\nabla_{B_\tau,g_\tau}+V_{g_\tau}\bigr)J_\tau.
		\end{align}
		In particular, $\widehat L^{(h)}$ contains parameter derivatives of $B_\tau$ only through $B^{(r)}:=\partial_\tau^rB_\tau|_{\tau=0}
		=\mathcal K^{(r-1)}$, $1\leq r\leq h$.
		The coefficients of $g_\tau$ and $J_\tau$ have bounded
		derivatives of every finite order. By
		\eqref{eq:parameter_connection_bounds}, for any smooth $u\in \Gamma\left(\Lambda_-^2(g)\otimes\ad P \right)$, the coefficients
		of $\nabla_A^2u$, $\nabla_Au$, and $u$ in
		$\widehat L^{(h)}u$ have spatial derivatives of order $r$
		bounded, respectively, by
		$C\ell^{-r}L^N$, $C\ell^{-1-r}L^N$, and
		$C\ell^{-2-r}L^N$. Indeed, the connection terms involve
		$\mathcal K^{(s)}$, $\nabla_A\mathcal K^{(s)}$, and
		$\mathcal K^{(s)}\mathcal K^{(t)}$, with $s,t<h$;
		$\lambda\leq\ell$ gives these bounds. Consequently,
		\begin{align}\label{eq:differentiated_operator_bound}
			|\nabla_A^j(\widehat L^{(h)}u)|
			\leq CL^N\sum_{a=0}^{j+2}
			\ell^{a-j-2}|\nabla_A^a u|,
			\qquad 1\leq h\leq k.
		\end{align}

		Use \eqref{eq:gradient_contraction_source} with
		$\Hess_g^0\phi_\nu$ for the entire family before
		differentiating. Here
		$(\Hess_g^0\phi_\nu)^{(h)}$ denotes the $h$th
		$\tau$ derivative at $\tau=0$ of
		$\Phi_\tau^*(\Hess_g^0\phi_\nu)$, where
		$\phi_\nu$ is evaluated at $(\lambda_\tau,p_\tau)$
		in the frame $E_i(\tau)$.
		On $B_{\rho_0}(p)$,
		$\Phi_\tau^*\phi_\nu=e^{\alpha\tau}\phi_\nu|_{\tau=0}$,
		and $g_\tau|_{x=0}=\delta$,
		$\partial_xg_\tau|_{x=0}=0$.
		Hence the transported trace-free Hessians satisfy
		\begin{align*}
			|\nabla_g^j(\Hess_g^0\phi_i)^{(h)}|
			\leq C_{h,j}\ell^{1-j},
			\qquad
			|\nabla_g^j(\Hess_g^0\phi_0)^{(h)}|
			\leq C_{h,j}\lambda^{-1}\ell^{2-j}.
		\end{align*}
		Outside $B_{\rho_0}(p)$, the same bounds follow from
		$\ell\geq\rho_0$ and smoothness of the transported
		coefficients, with the factor $\lambda^{-1}$ for $\phi_0$. Together with the induction hypothesis for $\eta_\nu$,
		\eqref{eq:curvature_bound},
		\eqref{eq:parameter_curvature_bounds}, and
		\eqref{eq:differentiated_operator_bound},
		these estimates give, for the right-hand sides
		$f_{\nu,k}$ of
		\eqref{eq:differentiated_potential_equation},
		\begin{align*}
			|\nabla_A^jf_{i,k}|
			\leq C\lambda^2\ell^{-3-j}L^N,
			\qquad
			|\nabla_A^jf_{0,k}|
			\leq C\lambda\ell^{-2-j}L^N.
		\end{align*}
		Equations~\eqref{eq:two_form_green_bound},
		\eqref{eq:green_convolution_bounds}, and elliptic estimate
		\eqref{eq:local_elliptic_estimate} now imply
		\eqref{eq:parameter_potential_bounds} at order $k$.
		Finally,
		\begin{align*}
			w_{\nu,\tau}
			=e^{-2\alpha\tau}
			(d_{B_\tau}^{-,g_\tau})^*J_\tau u_{\nu,\tau}
		\end{align*}
		gives \eqref{eq:parameter_projection_bounds}; its
		order-$k$ derivative involves $\mathcal K^{(h)}$ only
		for $h<k$.
	\end{proof}
	
	With the order-\(k\) bounds
	\eqref{eq:parameter_potential_bounds},
	\eqref{eq:parameter_projection_bounds}, and
	\eqref{eq:parameter_curvature_bounds} now
	established, we may apply the following lemma to obtain the
	order-$k$ bounds \eqref{eq:parameter_response_bounds} and
	\eqref{eq:parameter_connection_bounds}, and close the induction.
	
	\begin{lemma}[Response induction step]
		\label{lem:parameter_response_step}
		Let $k\geq1$. Suppose that
		\eqref{eq:parameter_potential_bounds} and
		\eqref{eq:parameter_projection_bounds} hold at
		every parameter order $0\leq h\leq k$, and that
		\eqref{eq:parameter_curvature_bounds} holds at
		every order $1\leq h\leq k$. Then \eqref{eq:parameter_response_bounds} and
		\eqref{eq:parameter_connection_bounds} hold at
		parameter order $k$. If $v=0$, the sharper estimate
		\eqref{eq:parameter_dilation_connection} also
		holds at order $k$.
	\end{lemma}

	\begin{proof}
		We differentiate \eqref{eq:scale_response} and
		\eqref{eq:center_response}, following
		\cite[Section~6]{G98}. By construction,
		$\Phi_\tau^{-1}(\mathscr A_{\lambda_\tau})
		=\mathscr A_\lambda$ for $\tau$ near zero.
		On this annulus, $\ell\asymp\lambda$ and
		$\operatorname{Vol}(\mathscr A_\lambda)
		=\mathcal O(\lambda^4)$.
		The zeroth-order curvature estimate
		\eqref{eq:curvature_bound} and the hypotheses give
		\begin{align*}
			|F|&=\mathcal O(\lambda^{-2}),
			\qquad \ \ \ \,
			|F^{(h)}|=\mathcal O(\lambda^{-1}L^N)
			\quad(1\leq h\leq k),
			\qquad
			|\eta_\nu^{(h)}|=\mathcal O(\lambda L^N),\\
			|\widehat q_\gamma^{(h)}|
			&=\mathcal O(\lambda^{-4}L^N),
			\qquad
			|\widehat q_{\gamma_a}^{(h)}|
			=\mathcal O(\lambda^{-5}L^N).
		\end{align*}
		Here $0\leq h\leq k$ in the remaining estimates
		and below, and the hats denote the same $2$-form
		transport as for $\widehat q_\nu$.
		The last two estimates also use
		\eqref{eq:gradient_contraction_source}.
		After pullback to the fixed annulus $\mathscr A_\lambda$, the scalar weights
		$\langle\nabla\gamma,\nabla r^2\rangle_g$,
		$s^2Y_j(\gamma_a)$, and
		$s^{-1}b''(r/s)x_a$
		have uniformly bounded parameter derivatives through order $k$.
		Differentiating the defining integrals therefore
		gives bounds of the form $CL^N$ for
		$\mathcal J^{(h)}$, $\mathbb M^{(h)}$, and $m_a^{(h)}$.
		By \eqref{eq:uniform_bounds}, differentiating
		$\mathcal J\mathcal J^{-1}=1$ and
		$\mathbb M\mathbb M^{-1}=\operatorname{Id}$
		gives the same type of bounds for the parameter
		derivatives of $\mathcal J^{-1}$ and $\mathbb M^{-1}$.
		
		Taking into account the parameter derivatives of $\lambda$, $s^2$, the pointwise inner product of $2$-forms, and the volume element, we obtain
		\begin{align*}
			|(\lambda\langle\eta_\nu,q_\gamma\rangle)^{(h)}|
			&\leq C\lambda(\lambda L^N)
			(\lambda^{-4}L^N)\lambda^4
			\leq C\lambda^2L^{N'},\\
			|(s^2\langle\eta_\nu,q_{\gamma_a}\rangle)^{(h)}|
			&\leq Cs^2(\lambda L^N)
			(\lambda^{-5}L^N)\lambda^4
			\leq C\lambda^2L^{N'}.
		\end{align*}
		Equation~\eqref{eq:transported_vector_defect} gives the same bound for the parameter derivatives through order $k$ of the first term on the right-hand side of \eqref{eq:center_response}, since each differentiated product is bounded by $s^2\cdot\mathcal O(\lambda^2)
		\cdot\mathcal O(\lambda^{-2})
		\cdot\mathcal O(\lambda^{-4}L^N)
		\cdot\mathcal O(\lambda^4)
		=\mathcal O(\lambda^2L^N)$.
		First \eqref{eq:scale_response} controls
		$(\calC_\nu{}^0-\delta_\nu{}^0)^{(h)}$;
		then \eqref{eq:center_response} controls
		$(\calC_\nu{}^j-\delta_\nu{}^j)^{(h)}$.
		Differentiating $\calC\calN=\operatorname{Id}$,
		using the zeroth-order bound for $\calN$ from
		Lemma~\ref{lem:initial_response_bounds}, proves
		\eqref{eq:parameter_response_bounds} at order $k$.
		Substituting these bounds, together with
		\eqref{eq:curvature_bound},
		\eqref{eq:parameter_curvature_bounds},
		\eqref{eq:parameter_projection_bounds}, and
		\eqref{eq:transported_vector_defect}, into the
		$k$th parameter derivative of
		\eqref{eq:connection_velocity} gives
		\eqref{eq:parameter_connection_bounds} at order $k$.
		For $v=0$, the identities $Y_\tau-v_\tau^0Z_0=0$
		and $v_\tau^i=0$ give
		\eqref{eq:parameter_dilation_connection}
		at order $k$.
	\end{proof}
	
	The induction has now yielded
	\eqref{eq:parameter_potential_bounds}--\eqref{eq:parameter_response_bounds}
	at every finite parameter order, with \eqref{eq:parameter_curvature_bounds}
	starting at $k\geq1$, and also
	\eqref{eq:parameter_dilation_connection}--\eqref{eq:parameter_dilation_curvature}
	when $v=0$. The remaining step is to convert the derivatives along
	\eqref{eq:parameter_curve} into the ordered mixed derivatives of
	\eqref{eq:main_response_estimates} in Theorem~\ref{thm:uniform_parameter_metric}.
	
	\begin{proof}[Proof of \eqref{eq:main_response_estimates}
		in Theorem~\ref{thm:uniform_parameter_metric}]
		Let $T=\calC-\operatorname{Id}$ or
		$T=\calN-\operatorname{Id}$.
		The parameter estimates established above give
		\begin{align*}
			|T^{(m)}|\le C_m\lambda^2L^{N_m}
		\end{align*}
		for every $m\geq0$, uniformly whenever
		$|\alpha|+|v|_g\leq1$.
		
		Since $\lambda_\tau=\lambda e^{\alpha\tau}$,
		$p_\tau$ is a geodesic, and the frame along
		$p_\tau$ is parallel, we have
		\begin{align*}
			T^{(m)}
			=\sum_{a+b=m}\binom ma\alpha^a
			(D^a\nabla_p^bT)(v,\ldots,v).
		\end{align*}
		Extracting the coefficients of $\alpha$
		and polarizing in $v$ therefore gives
		\begin{align*}
			|\Sym_p(D^a\nabla_p^bT)|
			\le C_{a,b}\lambda^2L^{N_{a,b}},
			\qquad a,b\geq0,
		\end{align*}
		where $\Sym_p$ denotes
		symmetrization over the center derivative indices.
		
		By the Ricci commutation identities, the difference
		between ordered and symmetrized center derivatives
		is a sum of contractions of covariant derivatives
		of the curvature with lower-order derivatives of $T$.
		Since $M$ is compact and $[D,\nabla_p]=0$
		for the product connection, induction on $b$
		yields
		\begin{align*}
			|D^a\nabla_p^bT|
			\le C_{a,b}\lambda^2L^{N_{a,b}},
			\qquad a,b\geq0.
		\end{align*}
		This proves \eqref{eq:main_response_estimates}
		on the same collar.
	\end{proof}
	
	\subsection{Metric estimates}
	
	We now complete the proof of
	Theorem~\ref{thm:uniform_parameter_metric} by transferring the
	preceding estimates to the metric $G_D$. The key point here is that we express the matrix associated with $G_D$ in terms of the Gram matrix of the basis $\{I_\nu\}$.
	
	\begin{proof}[Completion of the proof of
		Theorem~\ref{thm:uniform_parameter_metric}]
		The basis assertion follows from Lemma~\ref{lem:initial_response_bounds} and Remark~\ref{rmk:Inu_basis}, and
		\eqref{eq:main_response_estimates} was proved in the preceding
		subsection. It remains to prove the metric estimates \eqref{eq:main_metric_values}--\eqref{eq:main_dilation_estimates}.
		
		We begin by reducing the metric estimates to curvature-energy integrals. 
		We write matrices in the frame
		$(\partial_\lambda,E_1,\ldots,E_4)$ and denote the matrix of
		$G_D$ in this frame by $[G_D]$.
		The orthogonal decomposition
		\eqref{eq:orthogonal_decomposition} and the
		algebraic identity for self-dual curvature,
		\begin{align*}
			\langle\iota_XF_A,\iota_YF_A\rangle
			=\frac12 g(X,Y)|F_A|^2,
		\end{align*}
		give the entries of normalized Gram matrix of $\{I_\nu\}$,
		\begin{align}\label{eq:definition_calS}
			\calS_{\mu\nu}
			:=\frac1{4\pi^2}\langle I_\mu,I_\nu\rangle_{L^2}
			&=\underbrace{\frac1{8\pi^2}\int_M
				\langle d\phi_\mu,d\phi_\nu\rangle_g
				|F_A|^2\,dv_g}_{\text{energy term}}
			-\underbrace{\frac1{4\pi^2}
				\langle\xi_\mu,\xi_\nu\rangle_{L^2}}_{\text{projection term}},
		\end{align}
		Here $\mu,\nu=0,\ldots,4$. \eqref{eq:definition_calS} is a specialization of the projection formula
		\cite[equation~(6.47)]{G98}. Then from $e_\alpha=\calN_\alpha{}^\mu I_\mu$,
		\begin{align}\label{eq:full_gram_formula}
			[G_D]=\calN\calS\calN^T.
		\end{align}
		The expansion \eqref{eq:donaldson_C0_product} and $C^0$ limit
		\eqref{eq:initial_response_bounds} imply that both
		$[G_D]$ and $\calS=\calC[G_D]\calC^T$ are uniformly bounded.

		Fix the parameter curve
		\eqref{eq:parameter_curve}, with
		$|\alpha|+|v|_g\leq1$.
		Recall  $E_1(\tau),\ldots,E_4(\tau)$ be the
		parallel orthonormal frame along $p_\tau$, together with
		$\partial_\lambda$, it gives a parallel
		frame along the parameter curve for
		the product connection $\nabla^{\mathcal E}$. For $\calS$ and $G_D$, a superscript $(m)$
		denotes the $m$th derivative of their
		components in this frame, evaluated at
		$\tau=0$. When differentiating \eqref{eq:definition_calS}, we use the smooth isotopy $\Phi_\tau$ and bundle identifications
		constructed in the preceding subsection
		to compare the varying fields on a
		fixed bundle over $M$. All estimates are uniform for
		$|\alpha|+|v|_g\leq1$. At each fixed
		derivative order, the exponent of $L$
		may be increased when combining estimates.
		
		The projection terms in \eqref{eq:definition_calS} already have sufficient decay.
		Indeed, \eqref{eq:parameter_projection_bounds} implies
		$|\xi_\mu^{(h)}|\leq C_h\lambda\ell^{-1}L^{N_h}$
		for every $\mu$, and $\int_M\ell^{-2}\,dv_g\leq C$.
		Leibniz's rule gives
		\begin{align}\label{eq:projection_term_estimate}
			\left|
			\bigl(\langle\xi_\mu,\xi_\nu\rangle_{L^2}\bigr)^{(m)}
			\right|
			\leq C_m\lambda^2L^{N_m},\qquad m\geq0.
		\end{align}
		Thus the remaining task is to
		estimate the energy term in \eqref{eq:definition_calS}.
		
		Recall that, on $B_{\rho_0}(p)$, the transport constructed above
		satisfies
		\begin{equation*}
			\Phi_\tau^*\phi_{\mu,\tau}=e^{\alpha\tau}\phi_\mu,
			\qquad \Phi_\tau^*g=e^{2\alpha\tau}g_\tau,
		\end{equation*}
		where $\phi_\mu=\phi_{\mu,0}$. The scalar factors cancel in the
		gradient inner products, and the Gauss lemma gives
		\begin{equation}\label{eq:Gauss_lemma}
			\langle d\phi_i,d\phi_j\rangle_{g_\tau}=g_\tau^{ij},
			\qquad
			\langle d\phi_0,d\phi_i\rangle_{g_\tau}=\frac{x_i}{\lambda},
			\qquad
			|d\phi_0|_{g_\tau}^2=\frac{r^2}{\lambda^2}.
		\end{equation}
		These weights are bounded by $C\ell^2/\lambda^2$.
		The curvature energy density is conformally invariant in
		dimension four; we retain the notation
		$F_\tau=\Phi_\tau^*F_{A_\tau}$ from the preceding subsection.
		
		Lemma~\ref{lem:gram_parameter_derivatives} and
		\eqref{eq:main_response_estimates} give
		\begin{align*}
			|\calS^{(h)}|\leq C_h\lambda L^{N_h},
			\qquad
			|\calN^{(h)}|\leq C_h\lambda^2L^{N_h},
			\qquad h\geq1.
		\end{align*}
		For $m\geq1$, differentiating the Gram formula
		$[G_D]=\calN\calS\calN^T$ gives
		\begin{align}\label{eq:differentiation_Gram}
			[G_D]^{(m)}
			=\sum_{\substack{a,b,c\geq0\\a+b+c=m}}
			\frac{m!}{a!\,b!\,c!}\,
			\calN^{(a)}\calS^{(b)}
			\bigl(\calN^{(c)}\bigr)^T.
		\end{align}
		The undifferentiated factors $\calS$ and $\calN$ are
		uniformly bounded. If $b\geq1$, the corresponding summand
		is $\mathcal O(\lambda L^{N_m})$.
		If $b=0$, then $a+c=m\geq1$, so at least one factor
		is a positive derivative of $\calN$, and the summand is
		$\mathcal O(\lambda^2L^{N_m})$.
		Here $N_m$ is enlarged to dominate the sums of logarithmic
		exponents occurring in the finitely many products.
		Since $G_0=\diag{2,1,1,1,1}$, we obtain
		\begin{align}\label{eq:coarse_metric_derivatives}
			|(G_D-G_0)^{(m)}|\leq C_m\lambda L^{N_m},
			\qquad m\geq1.
		\end{align}
		
		We next sharpen the estimate for the scale derivative.
		Take $\alpha=1$ and $v=0$ in \eqref{eq:parameter_curve}, so that the first parameter
		derivative is $D$.
		Repeating the argument in the proof of
		Lemma~\ref{lem:gram_parameter_derivatives}, using
		\eqref{eq:parameter_dilation_curvature} in place of
		\eqref{eq:parameter_curvature_bounds}, yields $|D\calS|\leq C\lambda^2L^N$. Together with $|D\calN|\leq C\lambda^2L^N$ from
		\eqref{eq:main_response_estimates} and the uniform boundedness
		of $\calS,\calN$, the same differentiation of the Gram formula
		\eqref{eq:differentiation_Gram}, we obtain
		\begin{equation}\label{eq:metric_full_dilation_bound}
			|D(G_D-G_0)|\leq C\lambda^2L^N.
		\end{equation}
		In particular, this proves \eqref{eq:main_dilation_estimates}.
		
		Set $T=G_D-G_0$. By \eqref{eq:donaldson_C0_product},
		$T\to0$ uniformly as $\lambda\downarrow0$.
		For fixed $p$, the frame
		$(\partial_\lambda,E_1(p),\ldots,E_4(p))$ is parallel as
		$\lambda$ varies, so $D$ acts on the components of $T$
		as $\lambda\partial_\lambda$. Hence
		\eqref{eq:metric_full_dilation_bound} implies
		\begin{align*}
			|T(\lambda,p)|
			&=\left|\int_0^\lambda DT(s,p)\,\frac{ds}{s}\right|
			\\
			&\leq C\int_0^\lambda
			s\bigl(1+\log(1/s)\bigr)^N\,ds
			\leq C_N\lambda^2L^N.
		\end{align*}
		Hence
		\begin{equation}\label{eq:normal_and_mixed_value_bounds}
			|A-2|+|B|+|C-g|\leq C\lambda^2L^N,
		\end{equation}
		which proves \eqref{eq:main_metric_values}.
		
		Finally, applying the same coefficient extraction, polarization,
		and Ricci commutation argument as in the proof of
		\eqref{eq:main_response_estimates} to $T=G_D-G_0$, using
		\eqref{eq:coarse_metric_derivatives} and the zeroth-order bound
		\eqref{eq:normal_and_mixed_value_bounds}, yields
		\begin{align*}
			|D^k\nabla_p^j(G_D-G_0)|
			\leq C_{k,j}\lambda L^{N_{k,j}},
			\qquad k+j\geq1.
		\end{align*}
		This proves \eqref{eq:main_metric_derivatives} on the same
		collar and completes the proof of the theorem.
	\end{proof}

	\section{Comparison with the standard instanton}\label{sec:model_comparison}
	
	Recall in Donaldson's scale and center coordinates $(\lambda,p)$, we have wrote the normalized moduli metric $G_D=(\Phi_D^{-1})^*G$ as
	\begin{align}\label{eq:GD_expnasion}
		G_D=A\,d\lambda^2+2B_i\,d\lambda\,dp^i+C_{ij}\,dp^i\,dp^j.
	\end{align}
	For each $\lambda$, $A$ is a function, $B$ a $1$-form, and $C$ a
	symmetric $2$-tensor on $M$. The projected fields $I_\nu$ and the coordinate
	tangent vectors $e_\mu$ satisfy
	\begin{align*}
		I_\nu=\calC_\nu{}^\mu e_\mu,\qquad
		\calN=\calC^{-1},\qquad \mu,\nu=0,\ldots,4.
	\end{align*}
	Pointwise norms of the metric coefficients of $G_D$ and matrix $\calC$ are
	induced by $d\lambda^2+g$. Matrices are written in the frame
	$(\partial_\lambda,E_1(p),\ldots,E_4(p))$, with $E_1,\ldots,E_4$
	an oriented orthonormal frame at $p$; the tensor statements are
	independent of this choice.

	We have proved in Theorem~\ref{thm:uniform_parameter_metric} that
	\begin{align*}
		|A-2|+|B|+|C-g|\leq C \lambda^2L^N.
	\end{align*}
	We now determine the quadratic term of $C$ and sharpen the estimates for coefficient $B$ and entries $\calC_i{}^0, \calC_0{}^i, \calN_i{}^0, \calN_0{}^i$. We further prove that
	
	\begin{proposition}[Expansion for $C$]\label{prop:tangential_expansion}
		After decreasing $\lambda_*$, the coefficient $C$ in expansion \eqref{eq:GD_expnasion} satisfies
		\begin{equation}\label{eq:tangential_value_expansion}
			C=g-\frac12\lambda^2\Ric_g+\mathcal O(\lambda^4L^N)
		\end{equation}
		on $(0,\lambda_*)\times M$.
	\end{proposition}
	
	\begin{proposition}[Sharpen estimates]\label{prop:mixed_value_estimates}
		On the same collar,
		\begin{equation}\label{eq:mixed_response_and_metric}
			\begin{gathered}
				\calC_i{}^0,\ \calC_0{}^i,\ \calN_i{}^0,\ \calN_0{}^i
				=\mathcal O(\lambda^3L^N),\qquad i=1,\ldots,4,\\
				B=\mathcal O(\lambda^3L^N).
			\end{gathered}
		\end{equation}
	\end{proposition}

	Groisser established the estimates $C=g+\mathcal O(\lambda^2)$ and
	$B=\mathcal O(\lambda^{1+\alpha})$ for some $\alpha>0$
	in \cite[Theorem~7.1]{G98}. In
	\eqref{eq:tangential_value_expansion}, the coefficient of $\lambda^2$ determined by the Ricci curvature at $p$, although the fields $I_\nu$ involve the global inverse $L_A^{-1}$.
	
	\subsection{BPST comparison and the model inverse}
	
	In the coordinates $x=\exp_p(\lambda z)$, the instanton's concentration
	scale becomes $1$, and the rescaled metric tends to the Euclidean metric
	as $\lambda\to0$. The centered unit BPST instanton $B_*$ is therefore
	the natural model. Its explicit energy density and the known inverse
	for the model projection equation allow us to determine the $\lambda^2$
	term in the expansion of coefficient $C$. We compare the connections on expanding rescaled balls
	to control the remainder, including the contribution from large $|z|$.
	
	Fix $p\in M$ and identify $T_pM$ with $\mathbb R^4$ using the
	oriented orthonormal frame $E_1,\ldots,E_4$ at $p$.
	To compare the connections as $\lambda$ varies, we first choose
	a smooth family of representatives $A^h(\lambda,p)$ on $P$ satisfying
	\begin{align*}
		[A^h(\lambda,p)]=\Phi_D^{-1}(\lambda,p),
		\qquad
		d_{A^h}^*(\partial_\lambda A^h)=0.
	\end{align*}
	The second condition makes $\partial_\lambda A^h$ orthogonal in
	$L^2$ to the infinitesimal gauge directions $\im d_{A^h}$.
	
	On the irreducible collar, $d_A^*d_A$ is invertible. Starting with a
	smooth representative $\widetilde A(\lambda)$ near
	$\lambda_0\in(0,\lambda_*)$, we solve for
	$\psi_\lambda\in\Omega^0(\ad P)$ and $u_\lambda\in\mathcal G$ by
	\begin{align*}
		d_{\widetilde A}^*d_{\widetilde A}\psi_\lambda
		=d_{\widetilde A}^*\partial_\lambda\widetilde A,
		\qquad
		(\partial_\lambda u_\lambda)u_\lambda^{-1}=-\psi_\lambda,
		\qquad
		u_{\lambda_0}=1.
	\end{align*}
	The first equation identifies $d_{\widetilde A}\psi_\lambda$ as the
	orthogonal projection of $\partial_\lambda\widetilde A$ onto
	$\operatorname{im}d_{\widetilde A}$ in $L^2$;
	see \cite[Section~1, equations~(1.4)--(1.5)]{GP87}.
	With the convention $u^*A=u^{-1}Au+u^{-1}du$, for $A^h=u_\lambda^*\widetilde A$, the equation for $u_\lambda$ gives
	\begin{align*}
		\partial_\lambda A^h
		=
		\Ad(u_\lambda^{-1})
		\bigl(\partial_\lambda\widetilde A-d_{\widetilde A}\psi_\lambda\bigr)
		\in \ker d_{A^h}^*.
	\end{align*}
	
	Starting from $A^h(\lambda_0,p)$, we solve the gauge equation on
	compact subintervals to obtain a unique horizontal lift on
	$(0,\lambda_*)$. If we start instead from $v^*A^h(\lambda_0,p)$
	for some $v\in\mathcal G$, the resulting lift is
	$v^*A^h(\lambda,p)$ with the same $v$ for every $\lambda$. For this lift at fixed $p$, \eqref{eq:horizontal_velocity_lift} gives $\partial_\lambda A^h=\calN_0{}^\nu I_\nu$.
	
	We now rescale this same family. Fix a trivialization of $P$ over
	$B_{\rho_1}(p)$, independent of $\lambda$, and set
	\begin{align*}
		\delta_\lambda(z)=\exp_p(\lambda z),\qquad
		g_\lambda=\lambda^{-2}\delta_\lambda^*g.
	\end{align*}
	For each $\lambda$, use $A^h(\lambda,p)$ to parallel transport the
	fixed fiber frame at $p$ along $t\mapsto\delta_\lambda(tz)$,
	$0\leq t\leq1$. Let $h_\lambda:B_{\rho_1/\lambda}(0)\to\SU(2)$ be the change of frame:
	at each $z$, right multiplication by $h_\lambda(z)$ takes the frame
	given by the fixed trivialization at $\delta_\lambda(z)$ to the
	parallel transported frame. The two frames agree at $z=0$, so
	$h_\lambda(0)=1$.
	In the frame obtained by parallel transport from $p$ along radial
	geodesics, the pullback connection $\delta_\lambda^*A^h$ is represented
	by the $1$-form $B_\lambda$, which has zero radial component:
	\begin{align*}
		B_\lambda=h_\lambda^*(\delta_\lambda^*A^h),\qquad
		\iota_{z^i\partial_{z^i}} B_\lambda=0.
	\end{align*}
	We write $\partial=\partial_z$ and $D=\lambda\partial_\lambda$,
	with $D$ taken at fixed $z$.
	
	With the fiber frame at $p$ fixed, another horizontal lift has the form
	$v^*A^h$, where $v$ is independent of $\lambda$. The gauge transformation
	relating the two rescaled forms equals $v(p)$ at the origin, since both
	changes to radial gauge are the identity there. Both forms have zero
	radial component, so this transformation is constant along each ray
	and, by continuity, equals $v(p)$ throughout the ball. Thus changing
	the lift replaces $B_\lambda$ by $v(p)^{-1}B_\lambda v(p)$ at every
	scale. We use this freedom below to align the limiting connection
	with the chosen BPST form $B_*$.
	
	Now we state the comparsion result with respect to the BPST instanton.
	
	\begin{lemma}[Uniform BPST comparison]\label{lem:bpst_comparison}
		After decreasing $\lambda_*$, for each $p$ and choice of frames
		we can choose a matrix $c\in\SU(2)$, independent of $z$ and
		$\lambda$, with the following property. Replace $B_\lambda$ by
		$c^{-1}B_\lambda c$ and retain the notation $B_\lambda$ for this
		family. Then, for every integer $j\geq0$,
		\begin{align}\label{eq:bpst_comparison}
			\begin{split}
				|\partial^j(B_\lambda-B_*)|
				&\leq C_j\lambda^2L^N\left(1+|z| \right) ^{-1-j},\\
				|\partial^j(F_{B_\lambda}-F_{B_*})|
				&\leq C_j\lambda^2L^N\left(1+|z| \right)^{-2-j}
			\end{split}
		\end{align}
		for $0<\lambda<\lambda_*$ and $|z|<\rho_1/\lambda$, where $B_*$
		is the centered unit BPST instanton in regular radial gauge.
		The constants are uniform in $\lambda$, $p$, and the choices
		of frame.
	\end{lemma}
	
	\begin{proof}
		To estimate $DB_\lambda$, we begin with the equation governing its
		variation. Using the cutoff $\chi$ defining $Z_0$, set $Y=\nabla_g(\chi r^2/2)=\lambda Z_0$. Differentiating $B_\lambda=h_\lambda^*(\delta_\lambda^*A^h)$
		at fixed $z$, and using $\iota_{z^i\partial_{z^i}}B_\lambda=0$, gives
		\begin{align}\label{eq:radial_gauge_scale_equation}
			DB_\lambda
			=h_\lambda^{-1}(\delta_\lambda^*H_\lambda^{\rm conn})h_\lambda+d_{B_\lambda}\zeta_\lambda,
		\end{align}
		where
		\begin{align*}
			H_\lambda^{\rm conn}
			:=\lambda\partial_\lambda A^h+\iota_YF_{A^h},
			\qquad
			\zeta_\lambda(z)
			=-\int_0^1z^i(V_\lambda)_i(tz)\,dt.
		\end{align*}
		Thus $H_\lambda^{\rm conn}$ supplies the first term in $DB_\lambda$,
		and the ray integral determines the gauge term. The advantage of combining the two parts in $H_\lambda^{\rm conn}$ is
		that their leading terms cancel. Indeed, by
		\eqref{eq:basic_definition} and
		$\partial_\lambda A^h=\calN_0{}^\nu I_\nu$,
		\begin{align*}
			H_\lambda^{\rm conn}
			=\lambda\xi_0+\lambda(\calN-\Id)_0{}^\nu I_\nu.
		\end{align*}
		The identity holds throughout $M$. The correction terms on the right are controlled by
		Lemma~\ref{lem:fields_estimates} and
		\eqref{eq:initial_response_bounds}, yielding
		\begin{equation}\label{eq:horizontal_scale_defect}
			|\nabla_{A^h}^jH_\lambda^{\rm conn}|
			\leq C_j\lambda^2L^N\ell^{-1-j}.
		\end{equation}
		
		In radial gauge,
		\begin{align*}
			(B_\lambda)_i(z)
			=\int_0^1t z^k(F_{B_\lambda})_{ki}(tz)\,dt;
		\end{align*}
		see \cite[proof of Lemma~2.1, p.~14]{U82}.
		Together with the estimates for derivatives of the curvature \eqref{eq:curvature_bound}, this gives
		\begin{align}\label{eq:radial_spatial_bounds}
			|\partial^jB_\lambda|\leq C_j\left(1+|z| \right)^{-1-j},\qquad
			|\partial^jF_{B_\lambda}|\leq C_j\left(1+|z| \right)^{-4-j}.
		\end{align}
		Since $\ell(\delta_\lambda z)=\lambda w$, the pullback of
		\eqref{eq:horizontal_scale_defect} yields
		\begin{align*}
			|\partial^j\left( h_\lambda^{-1}(\delta_\lambda^*H_\lambda^{\rm conn})h_\lambda\right) |
			&\leq C_j\lambda^2L^N\left(1+|z| \right)^{-1-j},\\
			|\partial^j\zeta_\lambda|
			&\leq C_j\lambda^2L^N\left(1+|z| \right)^{-j}\log(2+|z|),\\
			|\partial^jDB_\lambda|
			&\leq C_j\lambda^2L^N\left(1+|z| \right)^{-1-j}\log(2+|z|).
		\end{align*}
		The third estimate follows from the first two, and the bound for $B_\lambda$ in \eqref{eq:radial_spatial_bounds}.
		
		For fixed $z$ with $|z|<\rho_1/\lambda$, the same point belongs to
		every rescaled domain with $0<\mu\leq\lambda$.
		Writing $L_\mu=1+\log(1/\mu)$, we have
		\begin{align*}
			\int_0^\lambda\mu^2L_\mu^N\,\frac{d\mu}{\mu}
			\leq C\lambda^2L^N.
		\end{align*}
		Integration in $d\mu/\mu$ therefore gives
		$B_\lambda\to B_0$ in $C^\infty_{\rm loc}(\mathbb R^4)$ and
		\begin{align}\label{eq:estiamte_B_lambda}
			|\partial^j(B_\lambda-B_0)(z)|
			\leq C_j\lambda^2L^N\left(1+|z| \right) ^{-1-j}\log(2+|z|).
		\end{align}
		Likewise, $DF_{B_\lambda}=d_{B_\lambda}DB_\lambda$ gives
		\begin{align}\label{eq:estiamte_F_B_lambda}
			|\partial^j(F_{B_\lambda}-F_{B_0})(z)|
			\leq C_j\lambda^2L^N\left(1+|z| \right) ^{-2-j}\log(2+|z|).
		\end{align}
		
		Since $g_\lambda\to\gE$ in
		$C^\infty_{\rm loc}(\mathbb R^4)$ and
		$P_-(g_\lambda)F_{B_\lambda}=0$, we have $P_-(\gE)F_{B_0}=0$.
		The convergence of rescaled curvature energy density $E_\lambda(z)
		=\lambda^4|F_{A^h}(\delta_\lambda(z))|_g^2$ (cf. 
		\cite[p.~525, Fact~A]{GP89}) gives
		\begin{align*}
			|F_{B_0}(z)|_{\gE}^2=E_*(z)=48(1+|z|^2)^{-4},
			\qquad
			\int_{\mathbb R^4}|F_{B_0}|_{\gE}^2\,dz=8\pi^2.
		\end{align*}
		By \cite[Theorem~4.1 and Corollary~4.3]{U82}, $B_0$ extends,
		in a suitable gauge, to a charge-one self-dual connection on $S^4$.
		The classification \cite[Theorem~9.1]{AHS}, together with
		$|F_{B_0}|_{\gE}^2=E_*$, identifies $B_0$ with $B_*$ up to gauge,
		with center $0$ and scale $1$.
		Let $c:\mathbb R^4\to\SU(2)$ be smooth with $c^*B_0=B_*$.
		Since both connections are in radial gauge,
		$(z^i\partial_{z^i})c=0$. Thus $c$ is constant along each ray,
		and continuity at the origin gives $c(z)=c(0)$. For every $\lambda$, replace $B_\lambda$ by
		$c(0)^{-1}B_\lambda c(0)$ and retain the notation $B_\lambda$.
		The resulting family converges to $B_*$. Moreover,
		\eqref{eq:estiamte_B_lambda} and
		\eqref{eq:estiamte_F_B_lambda} hold for the new family with
		$B_0$ replaced by $B_*$.
		Finally, $\log(2+|z|)\leq CL$ on $|z|<\rho_1/\lambda$,
		so enlarging $N$ gives \eqref{eq:bpst_comparison}.
	\end{proof}
	
	\emph{The model inverse.}
	To use this comparison in the projection equations, consider
	\begin{align*}
		L_*=(1/2)\nabla_{B_*}^*\nabla_{B_*}
	\end{align*}
	on Euclidean adjoint
	anti-self-dual $2$-forms. In a constant frame of $\Lambda_-^2$,
	$2L_*$ is the scalar covariant Laplacian in the adjoint representation.
	Its Green kernel is classical; see
	\cite[Section~IV]{C77}, \cite[Section~V]{BCCL78}, and
	\cite[Section~3.3]{GK03}.
	We use the inverse whose solutions are smooth on $\mathbb R^4$ and
	tend to zero at infinity.
	With the normalization
	$(\nabla_{B_*}^*\nabla_{B_*})_zK_*(z,y)=\delta_y\Id$, it is given by
	\[
	L_*^{-1}S(z)=2\int_{\mathbb R^4}K_*(z,y)S(y)\,dy.
	\]
	The one-instanton kernel satisfies
	\[
	\|K_*(z,y)\|_{\mathrm{op}}\leq\frac1{4\pi^2|z-y|^2},\qquad
	K_*(z,y)^*=K_*(y,z).
	\]
	Newton potential estimates, interior elliptic estimates, and kernel
	symmetry give
	\begin{align}
		\partial^jS=O(w^{-3-j})
		&\ \Longrightarrow\
		U=L_*^{-1}S,\quad \partial^jU=O(w^{-1-j}),\nonumber\\
		W\in C_c^\infty
		&\ \Longrightarrow\
		V=L_*^{-1}W,\quad \partial^jV=O(w^{-2-j}),\nonumber\\
		\langle U,W\rangle_{\mathbb R^4}
		&=\langle S,V\rangle_{\mathbb R^4}.
		\label{eq:classical_model_inverse}
	\end{align}
	Both pairings converge absolutely. Kato's inequality and the maximum
	principle give uniqueness among smooth decaying solutions; no $L^2$
	condition is imposed on $U$.
	
	The compact test sources in the tangential response are odd and
	supported in $\{K\leq|z|\leq2K\}$. Their inverses have one additional
	order of decay, which controls the cutoff errors on the expanding
	domain. Parity here means parity of coefficient functions in the
	regular radial BPST gauge and a constant frame of $\Lambda_-^2$.
	\begin{lemma}\label{lem:odd_model_inverse}
		If $W\in C_c^\infty((\mathbb R^4\setminus\{0\});
		\Lambda_-^2\otimes\mathfrak{su}(2))$ is odd, then $V=L_*^{-1}W$
		is odd and $|\partial^jV(z)|\leq C_jw^{-3-j}$.
	\end{lemma}
	\begin{proof}
		Since $L_*$ preserves parity, uniqueness makes $V$ odd.
		Let $\sigma_1,\sigma_2,\sigma_3$ be the Pauli matrices. In the exterior
		gauge
		\begin{align*}
			u(z)=|z|^{-1}(z^4\Id-\mathrm i z^j\sigma_j),
			\qquad
			j=1,2,3,
		\end{align*}
		write $W^{\rm ext}=uWu^{-1}$ and
		$V^{\rm ext}=uVu^{-1}$. The one-instanton formulas in
		\cite[pp.~1592--1595]{BCCL78}
		give, uniformly for $y\in\operatorname{supp}W$,
		\[
		K_*^{\rm ext}(z,y)
		=\frac{\Pi_*(y)^{-1}}{4\pi^2|z|^2}\Id+O(|z|^{-3}),\qquad
		\Pi_*(y)=1+|y|^{-2}.
		\]
		Since $\Pi_*^{-1}$ and $\operatorname{Ad}u$ are even,
		$\int\Pi_*^{-1}W^{\rm ext}\,dy=0$. Hence
		$V^{\rm ext}=2\int K_*^{\rm ext}(\cdot,y)W^{\rm ext}(y)\,dy
		=O(|z|^{-3})$.
		Interior estimates on exterior annuli, followed by conjugation by
		$u^{-1}$, give the stated derivative bounds.
	\end{proof}

	\subsection{The tangential coefficient}
	
	\begin{proof}[Proof of Proposition~\ref{prop:tangential_expansion}]
		Let $\bar J$ be the polar isometry from Euclidean anti-self-dual forms to
		$a_\lambda$-anti-self-dual forms, as in \eqref{eq:polar_identification}.
		Define
		\begin{align*}
			\Gamma(z)=b(|z|/K),\quad \Gamma_a=\partial_a\Gamma,\quad
			W_a=q_{\Gamma_a,*},\quad
			u_i=\lambda^{-3}\bar J^{-1}\delta_\lambda^*\eta_i,
			\quad
			L_\lambda=\lambda^2\bar J^{-1}\delta_\lambda^*L_a
			(\delta_\lambda^*)^{-1}\bar J.
		\end{align*}
		The star on $q_{f,*}$ means that \eqref{eq:gradient_contraction_source}
		is evaluated with the Euclidean metric and $B_*$. All pairings in
		$\mathbb R^4$ below use its Euclidean volume and form metric.
		
		\emph{The rescaled equation.}
		Write $H\mathbin{\natural}_hF$ for the right-hand side of
		\eqref{eq:gradient_contraction_source}, with the index on $H$ raised
		using $h$ and with projection $P_-(h)$. Since
		$\delta_\lambda^*\phi_i=\lambda z_i$ where $\chi=1$,
		\[
		L_\lambda u_i=S_i,
		\qquad S_i=\lambda^{-2}\bar J^{-1}
		[\Hess_{a_\lambda}(z_i)\mathbin{\natural}_{a_\lambda}F_\lambda],
		\qquad |\partial^ju_i|\leq C_jw^{-1-j}.
		\]
		The last estimate follows from \eqref{eq:eta_bound} and
		\eqref{eq:radial_spatial_bounds}, independently of the model comparison.
		
		Use the normal coordinate expansion
		\begin{align*}
			g_\lambda=\gE+\lambda^2g_2+\lambda^3g_3+O(\lambda^4(1+|z|)^4),
			\qquad (g_2)_{ab}=-\frac13R_{acbd}(p)z^cz^d,
		\end{align*}
		where $g_3$ is homogeneous cubic. For $l=2,3$, set
		\begin{align*}
			(\Gamma^{[l]})^i_{ab}
			=\frac12\bigl(\partial_a(g_l)_{bi}+\partial_b(g_l)_{ai}
			-\partial_i(g_l)_{ab}\bigr).
		\end{align*}
		Thus
		$\Gamma(g_\lambda)=\lambda^2\Gamma^{[2]}+\lambda^3\Gamma^{[3]}
		+O(\lambda^4(1+|z|)^3)$. The leading Hessian source is the one appearing in
		\cite[equation~(6.2)]{G93}. Retaining the next Taylor term and using
		\eqref{eq:bpst_comparison}, we obtain
		\begin{align}
			S_{i,l}&=-P_-[(\Gamma^{[l]})^i_{ab}\,dz^a\wedge
			\iota_{\partial_b}F_*],\qquad l=2,3,\nonumber\\
			S_i&=S_{i,2}[R_p]+\lambda S_{i,3}+e_{i,4},
			\qquad |\partial^je_{i,4}|\leq C_j\lambda^2L^N(1+|z|)^{-1-j}.
			\label{eq:rescaled_source_expansion}
		\end{align}
		Here $S_{i,2}$ is odd and $O((1+|z|)^{-3})$, whereas $S_{i,3}$ is even and
		$O((1+|z|)^{-2})$. For example, the Christoffel remainder and the curvature
		difference contribute $\lambda^{-2}(\lambda^4w^3)w^{-4}$ and
		$\lambda^{-2}(\lambda^2w)(\lambda^2L^Nw^{-2})$, respectively;
		both are $O(\lambda^2L^Nw^{-1})$. Raising an index and changing the
		projection or $\bar J$ have the same order. These bounds hold with the
		displayed spatial derivatives because $\lambda w$ is bounded.
		
		The Weitzenb\"ock formula and \eqref{eq:bpst_comparison} also give
		\begin{align}
			L_\lambda-L_*={}&O(\lambda^2w^2)\partial^2
			+O(\lambda^2w)\partial+O(\lambda^2)\nonumber\\
			&+O(\lambda^2L^Nw^{-1})\partial
			+O(\lambda^2L^Nw^{-2}).
			\label{eq:model_operator_comparison}
		\end{align}
		Indeed, the metric and form-connection differences have sizes
		$O(\lambda^2w^2)$ and $O(\lambda^2w)$, while
		$\Scal_{a_\lambda}\Id/3-2W^-_{a_\lambda}=O(\lambda^2)$.
		The zero-order connection terms are bounded by
		$|B_\lambda-B_*|(|B_\lambda|+|B_*|)=O(\lambda^2L^Nw^{-2})$,
		using the individual bounds $B_\lambda,B_*=O(w^{-1})$.
		Consequently, $(L_*-L_\lambda)u_i=O(\lambda^2L^Nw^{-1})$ throughout
		the expanding domain.
		
		\emph{The compact pairing.}
		Put $U_i[R]=L_*^{-1}S_{i,2}[R]$ and $V_a=L_*^{-1}W_a$.
		Since $W_a$ is odd, Lemma~\ref{lem:odd_model_inverse} gives
		$\partial^jV_a=O(w^{-3-j})$. Choose an even radial cutoff $\theta$,
		equal to $1$ on $B_{R_\lambda}$ and $0$ outside $B_{2R_\lambda}$, where
		$R_\lambda=\rho_0/(2\lambda)$, with
		$|\partial^j\theta|\leq C_jR_\lambda^{-j}$.
		Its support lies in $\{\chi=1\}$, and $\theta=1$ on
		$\operatorname{supp}W_a$ after decreasing $\lambda_*$.
		The exact identity
		\begin{equation}\label{eq:cutoff_comparison}
			L_*(\theta u_i)=\theta S_i+\theta(L_*-L_\lambda)u_i
			+[L_*,\theta]u_i
		\end{equation}
		can therefore be paired with $V_a$. The term
		$\langle\theta S_{i,3},V_a\rangle$ vanishes by parity. With
		$R=R_\lambda$, the other errors satisfy
		\begin{align*}
			|\langle\theta e_{i,4},V_a\rangle|
			+|\langle\theta(L_*-L_\lambda)u_i,V_a\rangle|
			&\leq C\lambda^2L^N\int_0^{2R}r^3(1+r)^{-4}\,dr,\\
			|\langle[L_*,\theta]u_i,V_a\rangle|
			&\leq CR^{-3}R^{-3}R^4=CR^{-2},\\
			|\langle(1-\theta)S_{i,2},V_a\rangle|&\leq CR^{-2}.
		\end{align*}
		Since $R\asymp\lambda^{-1}$, \eqref{eq:classical_model_inverse} gives
		$\langle u_i,W_a\rangle=\langle U_i[R_p],W_a\rangle
		+O(\lambda^2L^N)$. This estimate uses parity only for model fields;
		it makes no parity assumption on $u_i$ or $F_\lambda$.
		
		The physical rescalings are
		\[
		\delta_\lambda^*\eta_i=\lambda^3\bar J u_i,
		\qquad
		\delta_\lambda^*q_{\gamma_a}=\lambda^{-3}\bar J W_{a,\lambda}.
		\]
		The form-norm factor $\lambda^{-4}$ cancels the volume factor
		$\lambda^4$. On the fixed support of $W_a$,
		$\sqrt{\det a_\lambda}W_{a,\lambda}-W_a=O(\lambda^2L^N)$.
		Thus
		\begin{equation}\label{eq:compact_pairing_estimate}
			\langle\eta_i,q_{\gamma_a}\rangle_M
			=\langle U_i[R_p],W_a\rangle_{\mathbb R^4}+O(\lambda^2L^N).
		\end{equation}
		
		\emph{The coordinate response.}
		The moving-center expansion is already computed in
		\cite[Proposition~8.6, equation~(8.20)]{G98}. With our curvature convention,
		its Taylor expansion gives
		\[
		(Z_i-Y_i)(\lambda z)=\tfrac23\lambda^2R(E_i,z)z
		+\lambda^3X_{i,3}(z)+O(\lambda^4w^4),
		\]
		where $X_{i,3}$ is homogeneous cubic and the equality denotes
		normal-coordinate components. Since $\partial_k\Gamma_a$ and $E_*$ are
		even, the $X_{i,3}$ integral vanishes. Consequently,
		\begin{align}
			s^2\int_M(Z_i-Y_i)(\gamma_a)|F_a|^2\,dv_g
			&=\lambda^2\mathcal T_{ai}[R_p]+O(\lambda^4L^N),\nonumber\\
			\mathcal T_{ai}[R]
			&=\frac{2K^2}{3}\int_{\mathbb R^4}
			[R(E_i,z)z]^k\partial_k\Gamma_a E_*\,dz.
			\label{eq:geometric_response_coefficient}
		\end{align}
		The fixed-support comparison also gives
		\[
		\mathbb M-\mathbb M_*=O(\lambda^2L^N),\quad
		\mathcal J-\mathcal J_*=O(\lambda^2L^N),\quad
		m_a=O(\lambda^2L^N),
		\]
		where
		\[
		(\mathbb M_*)_{aj}=K^2\int\partial_j\Gamma_a E_*\,dz,
		\qquad
		\mathcal J_*=2\int z\cdot\nabla\Gamma E_*\,dz<0.
		\]
		The model value of $m_a$ is zero by oddness. In
		\eqref{eq:center_response}, $Km_a\calC_i{}^0=O(\lambda^4L^N)$ by
		\eqref{eq:initial_response_bounds}. Substitution of
		\eqref{eq:compact_pairing_estimate} and
		\eqref{eq:geometric_response_coefficient} therefore yields
		\begin{align}
			\calC_i{}^j&=\delta_i{}^j+\lambda^2\mathcal B_i{}^j[R_p]
			+O(\lambda^4L^N),\nonumber\\
			\mathcal B_i{}^j[R]
			&=(\mathbb M_*^{-1})^{ja}
			\bigl(\mathcal T_{ai}[R]-2K^2\langle U_i[R],W_a\rangle\bigr).
			\label{eq:tangential_response_coefficient}
		\end{align}
		The right-hand side is linear in $R$ and invariant under constant gauge
		conjugation. Moreover,
		$\mathcal B[R_p]=\lim_{\lambda\downarrow0}\lambda^{-2}(\calC_{TT}-\Id)$,
		so it transforms tensorially under changes of the frame at $p$.
		Thus $\mathcal B[R_p]$ is smooth without choosing a gauge alignment
		differentiable in $p$.
		
		\emph{The Gram matrix.}
		The second moment of the explicit BPST density \cite{BPST} and the
		projection bounds \cite[equation~(7.12)]{G98} give, in our normalization,
		\begin{equation}\label{eq:known_moments_projection}
			\int z_az_bE_*\,dz=4\pi^2\delta_{ab},\qquad
			\langle\xi_i,\xi_j\rangle=O(\lambda^4L),\qquad
			\langle\xi_0,\xi_i\rangle=O(\lambda^3).
		\end{equation}
		The projection bounds apply to our fixed $\chi$:
		on $B_{\rho_2}(p)$, $|q_{\phi_i}|\leq Cr|F_a|$ and
		$|q_{\phi_0}|\leq C\lambda^{-1}r^2|F_a|$, and the sources vanish outside
		this ball. Hence the weighted estimates
		\cite[Corollary~4.5]{G98} give the two projection estimates in
		\eqref{eq:known_moments_projection}, with constants depending on $\chi$.
		To obtain the required remainder, write
		$d\mu_\lambda=|F_\lambda|_{a_\lambda}^2\,dv_{a_\lambda}$.
		Self-duality and \eqref{eq:bpst_comparison} give
		\begin{align}
			d\mu_\lambda&=-\tr(F_\lambda\wedge F_\lambda),\nonumber\\
			|d\mu_\lambda-E_*\,dz|
			&\leq C\lambda^2L^Nw^{-6}\,dz.
			\label{eq:model_density_error}
		\end{align}
		Here the difference of the wedge squares is factored as
		$\tr((F_\lambda-F_*)\wedge(F_\lambda+F_*))$; the individual
		$O(w^{-4})$ curvature bounds are essential at the outer edge.
		The error in the second moment, including the omitted model tail, is at most
		\[
		C\lambda^2L^N\int_0^{\rho_1/\lambda}r^5(1+r)^{-6}\,dr
		+C\lambda^2=O(\lambda^2L^{N+1}).
		\]
		On $B_{\rho_1}(p)$,
		\[
		g^{ij}(\lambda z)=\delta_{ij}
		+\tfrac13\lambda^2R_{iajb}z^az^b
		+\lambda^3Q_{ij,3}(z)+O(\lambda^4w^4),
		\]
		with $Q_{ij,3}$ odd. Its integral against $E_*$ vanishes. The contribution
		of \eqref{eq:model_density_error} to this cubic term and the quartic
		metric remainder are bounded, respectively, by
		\[
		C\lambda^5L^N\int_0^{\rho_1/\lambda}r^6(1+r)^{-6}\,dr
		=O(\lambda^4L^N),\qquad
		C\lambda^4\int_0^{\rho_1/\lambda}r^7(1+r)^{-8}\,dr
		=O(\lambda^4L).
		\]
		Subtract the constant term using $\int_M|F_a|^2\,dv_g=8\pi^2$.
		The fixed physical shell and exterior contribute $O(\lambda^4)$.
		Equations \eqref{eq:full_gram_formula} and
		\eqref{eq:known_moments_projection} now give
		\begin{equation}\label{eq:tangential_gram_expansion}
			\calS_{TT}=g+\frac16\lambda^2\Ric_g+O(\lambda^4L^N).
		\end{equation}
		
		Finally, \eqref{eq:initial_response_bounds},
		\eqref{eq:main_metric_values}, and \eqref{eq:full_gram_formula} give
		$\calS_{00}=O(1)$, $\calS_{0T}=O(\lambda^2L^N)$, and
		$\calC_{0T},\calC_{T0}=O(\lambda^2L^N)$. The full $5\times5$
		block inverse therefore gives
		\[
		\calN_{TT}=\Id-\lambda^2\mathcal B+O(\lambda^4L^N),
		\qquad \calN_{T0}=O(\lambda^2L^N).
		\]
		Every term in $(\calN\calS\calN^T)_{TT}$ involving a normal index is
		$O(\lambda^4L^N)$. Combining
		\eqref{eq:tangential_response_coefficient} and
		\eqref{eq:tangential_gram_expansion}, we obtain
		\[
		C=g+\lambda^2H+O(\lambda^4L^N),\qquad
		H=\tfrac16\Ric_g-g(\mathcal B\,\cdot,\cdot)
		-g(\cdot,\mathcal B\,\cdot).
		\]
		Appendix~\ref{app:model_coefficient} computes
		$\mathcal B=\Ric_g^\sharp/3$, so $H=-\Ric_g/2$.
	\end{proof}
	
	\subsection{The mixed coefficient}
	
	\begin{proof}[Proof of Proposition~\ref{prop:mixed_value_estimates}]
		We first estimate $\calC_i{}^0$ and $\calC_0{}^i$ separately.
		For $W_0=q_{\Gamma,*}$, $W_0$ is even, and
		$V_0=L_*^{-1}W_0=O(w^{-2})$ by \eqref{eq:classical_model_inverse}.
		Since $U_i[R_p]$ is odd, $\langle U_i[R_p],W_0\rangle=0$.
		Pair \eqref{eq:cutoff_comparison} with $V_0$. With
		$R=\rho_0/(2\lambda)$, \eqref{eq:rescaled_source_expansion} and
		\eqref{eq:model_operator_comparison} give
		\begin{align*}
			|\langle u_i,W_0\rangle|
			&\leq C\lambda\int_0^{2R}r^3(1+r)^{-4}\,dr
			+C\lambda^2L^N\int_0^{2R}r^3(1+r)^{-3}\,dr+CR^{-1}\\
			&=O(\lambda L^N).
		\end{align*}
		The last term includes the cutoff commutator and the leading-source tail.
		Now $\delta_\lambda^*q_\gamma=\lambda^{-2}\bar J W_{0,\lambda}$,
		whereas $\delta_\lambda^*\eta_i=\lambda^3\bar J u_i$.
		The fixed-support source and volume errors are $O(\lambda^2L^N)$.
		Hence
		\[
		\langle\eta_i,q_\gamma\rangle
		=\lambda\langle u_i,W_0\rangle+O(\lambda^3L^N)
		=O(\lambda^2L^N),\qquad
		\calC_i{}^0=O(\lambda^3L^N)
		\]
		by \eqref{eq:scale_response}.
		
		For $\calC_0{}^i$, set
		$u_0=\lambda^{-3}\bar J^{-1}\delta_\lambda^*\eta_0$.
		Equation \eqref{eq:eta_bound} gives
		$|\partial^ju_0|\leq C_jL^Nw^{-j}$. On $\{\chi=1\}$,
		\[
		L_\lambda u_0=S_0
		=\lambda^{-2}\bar J^{-1}
		[(\Hess_{a_\lambda}(|z|^2/2)-a_\lambda)
		\mathbin{\natural}_{a_\lambda}F_\lambda].
		\]
		Subtracting $a_\lambda$ is legitimate because its contribution is a
		multiple of the self-dual form $F_\lambda$. The leading term is
		\[
		S_{0,2}[R_p]=-P_-[(a_2+(\Gamma^{[2]})^kz_k)_{ab}\,
		dz^a\wedge\iota_{\partial_b}F_*],
		\]
		which is even and $O(w^{-2})$, and
		\[
		|\partial^j(S_0-S_{0,2})|
		\leq C_j(\lambda w^{-1-j}+\lambda^2L^Nw^{-j}).
		\]
		The two error orders come from the cubic Hessian term and the curvature
		difference in \eqref{eq:bpst_comparison}, respectively.
		
		Apply \eqref{eq:cutoff_comparison} with $u_i$ replaced by $u_0$ and pair with
		$V_a=L_*^{-1}W_a=O(w^{-3})$. Since $\theta S_{0,2}$ is even and
		$V_a$ is odd, $\langle\theta S_{0,2},V_a\rangle=0$.
		The source error, operator error, and commutator are bounded by
		\begin{align*}
			C\lambda\int_0^{2R}r^3(1+r)^{-4}\,dr
			+C\lambda^2L^N\int_0^{2R}r^3(1+r)^{-3}\,dr
			+CR^{-1}L^N=\mathcal O(\lambda L^N).
		\end{align*}
		Here \eqref{eq:model_operator_comparison} acting on $u_0$ is
		$\mathcal O(\lambda^2L^N)$, and the commutator on the cutoff annulus is
		$O(R^{-2}L^N)$. Thus
		$\langle u_0,W_a\rangle=O(\lambda L^N)$. The physical rescalings give
		\[
		\langle\eta_0,q_{\gamma_a}\rangle_M
		=\langle u_0,W_a\rangle_{\mathbb R^4}+O(\lambda^2L^N)
		=O(\lambda L^N).
		\]
		In \eqref{eq:center_response} with $\nu=0$, the geometric term vanishes,
		and $Km_a(\calC_0{}^0-1)=O(\lambda^4L^N)$. We conclude that
		\begin{equation}\label{eq:off_diagonal_response_bounds}
			\calC_0{}^i,\ \calC_i{}^0,\ \calN_0{}^i,\ \calN_i{}^0
			=O(\lambda^3L^N).
		\end{equation}
		The bounds for $\calN$ follow from the full block inverse and the uniform
		invertibility of its diagonal blocks.
		
		It remains to control the first energy moment. For fixed $p$ and its
		frame, define
		\[
		\mathfrak m_i(\lambda)=\int_M\phi_i|F_a|^2\,dv_g,
		\qquad T_i=\lambda^{-1}\mathfrak m_i.
		\]
		The weight $\phi_i=\chi x_i$ is independent of $\lambda$. Apply
		\eqref{eq:weighted_energy_variation}, the identity proved in
		\cite[Lemma~6.3, equations~(6.29)--(6.32)]{G98}, to the coordinate
		velocity $\partial_\lambda a=\calN_0{}^\nu I_\nu$ modulo gauge.
		Since $q_{\phi_i}=L_a\eta_i$,
		$\langle\eta_\nu,q_{\phi_i}\rangle=\langle\xi_\nu,\xi_i\rangle$,
		and consequently
		\[
		D\mathfrak m_i=\lambda\calN_0{}^\nu
		\left(\int_MZ_\nu(\phi_i)|F_a|^2\,dv_g
		-2\langle\xi_\nu,\xi_i\rangle\right).
		\]
		The Gauss lemma gives $Y\phi_i=\phi_i$ on $\{\chi=1\}$.
		The difference is supported in a fixed physical shell, with energy
		$O(\lambda^4)$. After division by $\lambda$,
		\begin{equation}\label{eq:first_moment_equation}
			DT_i=(\calN_0{}^0-1)T_i+f_i,
			\qquad |f_i|\leq C\lambda^3L^N.
		\end{equation}
		Indeed, \eqref{eq:off_diagonal_response_bounds} controls the translated
		weights, \eqref{eq:known_moments_projection} controls the projection
		pairings, and the shell contributes $O(\lambda^3)$.
		
		To integrate \eqref{eq:first_moment_equation} from $\lambda=0$, we need
		$T_i\to0$ uniformly. On $B_{\rho_1}(p)$, $\phi_i=\lambda z_i$, and
		the model first moment vanishes on the centered ball. Hence
		\eqref{eq:model_density_error} and the $O(\lambda^4)$ exterior energy give
		\[
		|T_i|\leq C\lambda^2L^N
		\int_0^{\rho_1/\lambda}r^4(1+r)^{-6}\,dr+C\lambda^3
		=O(\lambda^2L^N).
		\]
		Also $\calN_0{}^0-1=O(\lambda^2L^N)$ is integrable in
		$d\lambda/\lambda$. The integrating factor for
		\eqref{eq:first_moment_equation} is therefore bounded, and
		\[
		|T_i(\lambda)|\leq
		C\int_0^\lambda s^3(1+\log(1/s))^N\,\frac{ds}{s}
		\leq C\lambda^3L^N.
		\]
		Finally, \eqref{eq:Znu_computation} and the Gauss lemma give
		$\langle d\phi_0,d\phi_i\rangle_g=x_i/\lambda$ on $\{\chi=1\}$.
		The shell error is $O(\lambda^3)$, so
		\eqref{eq:full_gram_formula} and \eqref{eq:known_moments_projection} yield
		\[
		\calS_{0i}=\frac{T_i}{8\pi^2}
		-\frac{\langle\xi_0,\xi_i\rangle}{4\pi^2}
		+O(\lambda^3)=O(\lambda^3L^N).
		\]
		All blocks of $\calS$ are bounded. Using
		\eqref{eq:off_diagonal_response_bounds} in
		$G=\calN\calS\calN^T$ now proves
		\begin{equation}\label{eq:mixed_metric_value_bound}
			B=O(\lambda^3L^N).
		\end{equation}
	\end{proof}

	\section{Mixed derivatives and normal coordinates}\label{sec:normal_coordinates}
	
	We first prove the conormal estimates in
	Proposition~\ref{prop:mixed_metric_estimates}, and then use them to construct the
	normal parametrization in Proposition~\ref{lem:normal_coordinates}. Recall that
	\begin{align*}
		G_D:=(\Phi_D^{-1})^*G
		&=A\,d\lambda^2+2B_i\,d\lambda\,dp^i+C_{ij}\,dp^i\,dp^j,
		&G&=(4\pi^2)^{-1}\widehat g,
		&H&=-\tfrac12\Ric_g.
	\end{align*}
	We use $D$, $\nabla_p$, and $\mathcal O_{\mathrm{con}}$ as defined in
	Section~\ref{subsec:conormal_notation}.
	In particular, $R=\mathcal O_{\mathrm{con}}(\lambda^\mu)$ means
	\begin{align*}
		|D^k\nabla_p^jR|_{d\lambda^2+g}\leq C_{k,j}\lambda^\mu,
		\qquad k,j\geq0,
	\end{align*}
	on one collar, with constants allowed to depend on $k$ and $j$.
	
	\begin{proposition}[Conormal metric estimates]\label{prop:mixed_metric_estimates}
		After decreasing $\lambda_*$ once, for every $0<\delta<1$,
		\begin{align}
			A-2&=\mathcal O_{\mathrm{con}}(\lambda^{2-\delta}),\nonumber\\
			B&=\mathcal O_{\mathrm{con}}(\lambda^{3-\delta}),\nonumber\\
			C&=g+\lambda^2H+\mathcal O_{\mathrm{con}}(\lambda^{4-\delta}).
			\label{eq:donaldson_metric_estimates}
		\end{align}
		The collar is independent of $\delta$ and the derivative orders.
	\end{proposition}
	
	To track the effect of the block estimates on the normal flow, let $G_D$
	more generally be a Riemannian
	metric smooth on $(0,\lambda_*)\times M$ whose blocks satisfy
	\begin{align}
		A-2&=\mathcal O_{\mathrm{con}}(\lambda^a),&
		B&=\mathcal O_{\mathrm{con}}(\lambda^b),&
		C-g-\lambda^2H&=\mathcal O_{\mathrm{con}}(\lambda^{2+\epsilon}),
		\label{eq:normal_coordinate_hypotheses}
	\end{align}
	where $a>0$, $b>1$, and $\epsilon>0$, and set
	\begin{align*}
		d=\min(a,2b),\qquad m=\min(b,1+d)>1.
	\end{align*}
	Here $g$ is a smooth Riemannian metric and $H$ may be any fixed smooth
	symmetric covariant $2$-tensor on $M$. For the metric in
	\eqref{eq:donaldson_metric_estimates}, we take
	$a=2-\delta$, $b=3-\delta$, and $\epsilon=2-\delta$, so that
	$d=2-\delta$ and $m=3-\delta$.
	
	After decreasing $\lambda_*$, $C$ and $k=A-B^TC^{-1}B$ are uniformly
	positive. Choose $r>0$ so that $P^TC^{-1}P\leq1$ for every
	$P\in T_p^*M$ with $|P|_g\leq r$, and define
	\begin{align}
		u&=\sqrt{\frac{2-P^TC^{-1}P}{k}},&
		V&=C^{-1}(P/u-B),\nonumber\\
		\Pi_0&=\sqrt{k(2-P^TC^{-1}P)}+B^TC^{-1}P,&
		\mathscr H&=-\Pi_0,\nonumber\\
		F_i&=-\partial_{p^i}\mathscr H
		=\frac u2\bigl(A_i+2B_{j,i}V^j+C_{jk,i}V^jV^k\bigr).
		\label{eq:reduced_hamiltonian}
	\end{align}
	Here $A_i=\partial_{p^i}A$, and commas denote center derivatives at fixed
	$\lambda$ and $P$. The scale momentum $\Pi_0$ satisfies
	\begin{align*}
		\tfrac12G_D^{-1}(\Pi_0\,d\lambda+P,\Pi_0\,d\lambda+P)=1
	\end{align*}
	on the branch with positive scale velocity. The fixed-energy
	Hamiltonian reduction in \cite[Section~45B]{A89} gives
	$\partial_P\mathscr H=V$.
	
	For $q\in M$, we solve the reduced equations with unknowns
	$p(\lambda,q)\in M$, $P(\lambda,q)\in T^*_{p(\lambda,q)}M$, and
	$t(\lambda,q)\in\mathbb R$:
	\begin{align}
		p_\lambda&=V,&P_\lambda&=F,&t_\lambda&=1/u,\nonumber\\
		p(0,q)&=q,&P(0,q)&=0,&t(0,q)&=0.
		\label{eq:normal_flow}
	\end{align}
	Since $\mathscr H$ is a scalar on the cotangent ball, these equations
	agree on center-coordinate overlaps.
	Once $t_\lambda>0$, let $\lambda(t,q)$ be its inverse at fixed $q$, and set
	\begin{align*}
		J(\lambda,q)&=\partial_qp(\lambda,q)\big|_\lambda,\\
		E(t,q)&=\bigl(\lambda(t,q),p(\lambda(t,q),q)\bigr).
	\end{align*}
	For the instanton metric, the map into $\mathcal C_D$ is $\Phi_D^{-1}\circ E$;
	we use this identification in Section~\ref{sec:boundary_geometry}.
	For flow components, $\mathcal O_{\mathrm{con}}$ denotes estimates under
	$(\lambda\partial_\lambda)^k\partial_q^\beta$ in fixed center charts;
	$p-q$ and $J-I$ below are understood in those charts.
	
	\begin{proposition}[Normal parametrization]\label{lem:normal_coordinates}
		Under \eqref{eq:normal_coordinate_hypotheses}, the system
		\eqref{eq:normal_flow}, with coefficients \eqref{eq:reduced_hamiltonian},
		has a unique solution on $[0,\lambda_1]\times M$ for some
		$0<\lambda_1<\lambda_*$. It is continuous at $\lambda=0$, smooth for
		$\lambda>0$, and satisfies $t_\lambda>0$. Moreover,
		\begin{align}
			P&=\mathcal O_{\mathrm{con}}(\lambda^{1+d}),&
			t-\lambda&=\mathcal O_{\mathrm{con}}(\lambda^{1+d}),\nonumber\\
			p-q&=\mathcal O_{\mathrm{con}}(\lambda^{1+m}),&
			J-I&=\mathcal O_{\mathrm{con}}(\lambda^{1+m}).
			\label{eq:normal_flow_estimates}
		\end{align}
		For some $T>0$, $E:(0,T)\times M\to(0,\lambda_1)\times M$ is a smooth
		local diffeomorphism and
		\begin{align}
			E^*G_D=2\,dt^2+h,\qquad
			h=J^T\left(C-\tfrac12P\otimes P\right)J.
			\label{eq:normal_metric_formula}
		\end{align}
		Here $h(t)$ is a Riemannian metric on $M$; $J$ and $P$ are evaluated at
		$(\lambda(t,q),q)$, and $C$ at
		$(\lambda(t,q),p(\lambda(t,q),q))$. Each $t\mapsto E(t,q)$ is an affinely
		parametrized $G_D$-geodesic of speed $\sqrt2$.
	\end{proposition}
	
	For the instanton metric, existence and uniqueness of the boundary-normal
	geodesics are already established in \cite[Theorem~7.4]{G98}. We need the
	estimates \eqref{eq:normal_flow_estimates} and the formula
	\eqref{eq:normal_metric_formula} to control derivatives of $h$.
	For a general metric satisfying \eqref{eq:normal_coordinate_hypotheses},
	the qualitative construction is also covered by
	\cite[Appendix~B, (B.7)--(B.8)]{CMS95}, with $x=\lambda$ and
	$0<\beta<\min(a,1)$.
	Section~\ref{sec:boundary_geometry} identifies $\sqrt2t$ with distance by
	\eqref{eq:distance_identification} and proves
	Theorem~\ref{thm:boundary_regularity}.
	
	\subsection{Mixed derivative estimates}
	
	\begin{proof}[Proof of Proposition~\ref{prop:mixed_metric_estimates}]
		Fix finitely many nested center charts. Decrease $\lambda_*$ once so that
		the slabs $|\log(\lambda/\lambda_c)|\leq2$ used below lie in the region
		controlled by \eqref{eq:main_metric_derivatives}. On each slab put
		$y^0=\log(\lambda/\lambda_c)$ and keep the original coframe
		$(d\lambda,dp^1,\ldots,dp^4)$ for tensor components. Thus
		$D=\partial_{y^0}$ on component functions, and $\lambda\asymp\lambda_c$.
		The fixed background connection converts ordinary center derivatives to
		covariant derivatives through every finite order.
		
		Let $f$ be a component of $A-2$, $B$, or $C-g-\lambda^2H$, and put
		$a_0=2$, $3$, or $4$, respectively. The value estimates
		\eqref{eq:normal_and_mixed_value_bounds}, \eqref{eq:mixed_metric_value_bound},
		and \eqref{eq:tangential_value_expansion}, together with
		\eqref{eq:main_metric_derivatives}, give
		\begin{align*}
			\|f\|_\infty&\leq C\lambda_c^{a_0}L_c^N,&
			\|f\|_{C^K}&\leq C_K\lambda_c L_c^{N_K},&
			L_c&=1+\log(1/\lambda_c).
		\end{align*}
		The derivatives of $\lambda^2H$ satisfy the second bound because $H$ is
		smooth.
		These norms are taken on the larger center chart and $|y^0|\leq2$.
		Choose a fixed smooth cutoff $\chi$, compactly supported in that chart and $|y^0|<2$,
		with $\chi=1$ on the smaller chart and $|y^0|\leq1$.
		The zero extension of $\chi f$ to $\mathbb R^5$ has the same bounds.
		The $L^\infty$ interpolation inequality
		\cite[Lecture~II, inequality~(2.2)]{N59} gives on
		the smaller chart and slab, for $|\alpha|=r<K$,
		\begin{align}
			\|\partial^\alpha f\|_\infty
			&\leq C_{K,r}\|\chi f\|_\infty^{1-r/K}
			\|\chi f\|_{C^K}^{r/K}\nonumber\\
			&\leq C_{K,r}\lambda_c^{a_0-(a_0-1)r/K}L_c^{N'}.
			\label{eq:interpolation_estimate}
		\end{align}
		For a prescribed $r$ and $0<\delta<1$, choose an integer
		$K>\max(r,6r/\delta)$ and absorb $L_c^{N'}$ into
		$C_{r,\delta}\lambda_c^{-\delta/2}$. This proves
		\eqref{eq:donaldson_metric_estimates}. The charts and slabs are fixed;
		only the constants and the input derivative order depend on $r$ and
		$\delta$.
	\end{proof}
	
	We will use the following consequence of the Hardy--Littlewood gradient
	criterion; see \cite[Theorem~5.1 and Remark~5.2]{K13}. It converts the
	conormal estimates into the boundary regularity needed in
	Section~\ref{sec:boundary_geometry}.
	
	\begin{lemma}\label{lem:conormal_holder}
		Let $U$ be a coordinate box with compact closure in a center chart,
		$k\geq0$, and $0<\alpha<1$. Suppose $f$ is smooth on
		$(0,T)\times U$ and, with $D_t=t\partial_t$,
		\begin{align*}
			|D_t^l\partial_q^\beta f(t,q)|\leq C_{l,\beta}t^{k+\alpha},
			\qquad l+|\beta|\leq k+1.
		\end{align*}
		Then its zero extension across $t=0$ is $C^{k,\alpha}$, with all
		derivatives through order $k$ zero at $t=0$. Its even reflection is
		also $C^{k,\alpha}$.
	\end{lemma}
	
	\begin{proof}
		The identity
		\begin{align*}
			\partial_t^j=t^{-j}\prod_{r=0}^{j-1}(D_t-r)
		\end{align*}
		gives $|\partial_t^j\partial_q^\beta f|\leq
		C_{j,\beta}t^{k+\alpha-j}$ for $j+|\beta|\leq k+1$.
		The derivatives through order $k$ tend uniformly to zero; the fundamental
		theorem of calculus identifies these limits with the derivatives of the
		zero extension. For every derivative $F$ of total order $k$,
		\begin{align*}
			|F|\leq Ct^\alpha,\qquad |\nabla_{t,q}F|\leq Ct^{\alpha-1}.
		\end{align*}
		On the half-box $\Omega=(0,T)\times U$,
		$\operatorname{dist}(\cdot,\partial\Omega)\leq t$.
		The cited criterion applied to $s\mapsto s^\alpha$ therefore makes $F$ jointly
		$\alpha$-H\"older. Its zero values at $t=0$ give the same
		estimate for its zero extension and, with the appropriate signs for
		normal derivatives, for its even reflection.
	\end{proof}
	
	\subsection{Normal coordinates}
	
	We use the fixed-energy Hamiltonian reduction in
	\cite[Section~45B]{A89} and the ODE dependence theorem in
	\cite[Chapter~I, Section~7]{CL55}. The latter requires only continuity
	in $\lambda$ at $0$, which allows $a<1$ in
	\eqref{eq:normal_coordinate_hypotheses}.
	
	\begin{proof}[Proof of Proposition~\ref{lem:normal_coordinates}]
		By \eqref{eq:normal_coordinate_hypotheses} and
		\eqref{eq:reduced_hamiltonian}, the coefficients of
		\eqref{eq:normal_flow} and all their center and momentum derivatives
		extend continuously to $\lambda=0$. The existence, uniqueness, and
		parameter-dependence theorems in
		\cite[Chapter~I, Section~7, especially Theorem~7.5 and pp.~31--32]{CL55}
		apply on a common interval: the state derivatives are uniformly bounded,
		and the initial set is the compact zero section. They give a solution
		continuous at $0$ and smooth for $\lambda>0$. We decrease the interval
		once so that it remains in the cotangent ball; there $u$ is bounded away
		from $0$.
		
		For the quantitative estimates, \eqref{eq:reduced_hamiltonian} gives
		\begin{align*}
			|V|&\leq C\bigl(|P|+\lambda^b\bigr),\\
			|F|&\leq C\bigl(\lambda^a+\lambda^{2b}
			+\lambda^b|P|+|P|^2\bigr),\\
			|u^{-1}-1|&\leq C\bigl(\lambda^d+|P|^2\bigr).
		\end{align*}
		These bounds follow by Taylor expansion at $P=0$, with remainder
		coefficients uniformly bounded under $D$, center derivatives, and
		momentum derivatives. In local center coordinates,
		$F|_{P=0}=\mathcal O_{\mathrm{con}}(\lambda^d)$ and
		$\partial_PF|_{P=0}=\mathcal O_{\mathrm{con}}(\lambda^b)$.
		Gronwall's inequality in
		the momentum equation first gives $P=O(\lambda^{1+d})$. Substitution
		and integration then give the value bounds in
		\eqref{eq:normal_flow_estimates}, as well as
		$V=O(\lambda^m)$ and $u-1=O(\lambda^d)$.
		
		To obtain all parameter derivatives, we apply the conormal flow argument
		of \cite[proof of Lemma~6.3]{CDLS05} after rescaling to keep the distinct
		powers in \eqref{eq:normal_flow_estimates}. Fix a small $\ell>0$, put
		$\eta=\log\ell$, and write, for $0\leq s\leq1$,
		\begin{align*}
			p(\ell s,q)&=q+\ell^{1+m}R(s,\eta,q),\\
			P(\ell s,q)&=\ell^{1+d}Z(s,\eta,q),\\
			t(\ell s,q)&=\ell s+\ell^{1+d}W(s,\eta,q).
		\end{align*}
		The value bounds place $(R,Z,W)$ in a fixed bounded set. Their equations
		have right-hand sides
		\begin{align*}
			R_s&=\ell^{-m}V(\ell s,q+\ell^{1+m}R,\ell^{1+d}Z),\\
			Z_s&=\ell^{-d}F(\ell s,q+\ell^{1+m}R,\ell^{1+d}Z),\\
			W_s&=\ell^{-d}(u^{-1}-1)
			(\ell s,q+\ell^{1+m}R,\ell^{1+d}Z),
		\end{align*}
		with zero initial values. The inequalities
		$d\leq a$, $d\leq2b$, $m\leq b$, and $m\leq1+d$ imply uniform bounds
		for these right-hand sides and all their $(\eta,q,R,Z,W)$ derivatives
		on a slightly larger bounded set. They are continuous in $s$ down to
		$s=0$. The variational equations in the cited ODE parameter-dependence
		theorem therefore bound every $(\eta,q)$ derivative of $(R,Z,W)$ on
		$[0,1]$, independently of $\ell$. Evaluating at $s=1$ proves the conormal bounds
		for $p-q$, $P$, and $t-\lambda$; one further $q$ derivative gives the
		bound for $J-I$. It also gives
		$V=\mathcal O_{\mathrm{con}}(\lambda^m)$ and
		$u-1=\mathcal O_{\mathrm{con}}(\lambda^d)$ along the solution.
		Smoothness for $\lambda>0$ extends each estimate to the existing interval,
		with a larger constant. In the application of
		\eqref{eq:donaldson_metric_estimates},
		we construct the solution with one fixed $\delta$, for example
		$\delta=1/2$; uniqueness then gives the estimates for every $\delta$ on
		that same interval.
		
		Hamiltonian reduction identifies $v=\partial_tE=u(1,V)$ as the affine
		geodesic velocity, with $G_D(v,v)=2$ and tangential momentum $P$.
		To determine $E^*G_D$, use the reduced action. Its integrand satisfies
		$P\cdot V-\mathscr H=2/u$, so its value is $2t(\lambda,q)$.
		The endpoint variation formula \cite[Section~46C]{A89} gives
		\begin{align}
			2t_q=P^TJ.
			\label{eq:normal_action_identity}
		\end{align}
		The initial endpoint contributes nothing because $P(0,q)=0$.
		One may apply the formula on $[\varepsilon,\lambda]$ and let
		$\varepsilon\downarrow0$; \eqref{eq:normal_flow_estimates} justifies
		the limit and its $q$ derivatives.
		
		At fixed $t$, \eqref{eq:normal_action_identity} implies
		$\lambda_q=-uP^TJ/2$. For $\xi\in T_qM$, put
		$w=(0,J\xi)$ and $\sigma=P^TJ\xi$. Then
		\begin{align*}
			E_*\xi=w-\tfrac12\sigma v,\qquad
			G_D(v,w)=\sigma,\qquad G_D(v,v)=2.
		\end{align*}
		Substitution gives \eqref{eq:normal_metric_formula}. Since
		$u>0$ and $J=I+O(\lambda^{1+m})$, the identity
		$\det dE=u\det J$ makes $E$ a local diffeomorphism after one decrease
		of $\lambda_1$. Choose $0<T<\min_qt(\lambda_1,q)$.
		Positivity of $G_D$ then gives positivity of $h$, completing the proof.
	\end{proof}

	\section{The canonical collar and boundary geometry}\label{sec:boundary_geometry}
	
	The estimates in Proposition~\ref{prop:mixed_metric_estimates} and the normal
	parametrization in Proposition~\ref{lem:normal_coordinates} now give
	Theorem~\ref{thm:boundary_regularity}. We first identify the parameter $t$ with
	distance in the full completion. We then determine the boundary derivatives of
	$h$ and their geometric consequences. Throughout this section,
	$G=(4\pi^2)^{-1}\widehat g$.
	
	\subsection{Distance and boundary regularity}
	
	Groisser--Parker identify the bubbling boundary with $(M,4\pi^2g)$ and prove
	the leading distance asymptotic in \cite[Theorems~II--IV]{GP89}. The following
	local argument records what is needed for the length distance of
	Section~\ref{subsec:length_completion}, which permits paths through other
	parts of $\mathcal M_0$.
	
	\begin{lemma}\label{lem:ambient_collar}
		For sufficiently small $r_0>0$, $\Phi_D^{-1}$ extends to an embedding of
		$[0,r_0]\times M$ in $\overline{\mathcal M}$, with bottom
		$\{b_p:p\in M\}\subset\overline{\mathcal M}\setminus\mathcal M_0$.
		Every admissible path in $\mathcal M_0$ that starts in
		$\Phi_D^{-1}((0,r_0)\times M)$ and leaves it crosses
		$\Phi_D^{-1}(\{r_0\}\times M)$.
	\end{lemma}
	
	\begin{proof}
		Choose $r_1$ below the upper scale of the smooth Donaldson collar and
		$0<r_0<r_1/2$. By \eqref{eq:donaldson_C0_product}, there are $c_0,C_0>0$ such that
		\begin{align*}
			c_0(d\lambda^2+g)\leq G_D\leq C_0(d\lambda^2+g)
			\qquad(0<\lambda\leq r_1).
		\end{align*}
		Equation~\eqref{eq:weighted_energy_coordinates}, with $s=K\lambda$, implies
		\begin{align*}
			4\pi^2
			&=\int_M b\bigl(\dist_g(p,x)/s\bigr)|F_a|^2\,dv_g
			\leq Cs^4\|F_a\|_\infty^2.
		\end{align*}
		Since $H^{k_0-1}\hookrightarrow C^0$ for $k_0>3$, $\|F_a\|_\infty$ is
		continuous on the quotient used in Section~\ref{subsec:length_completion}.
		It is therefore bounded on the compact image of an admissible path. Such a
		path cannot approach $\lambda=0$ at an interior point. Compactness of $M$
		and continuity of $\Phi_D^{-1}$ on closed positive-scale cylinders then show
		that its first exit from $(0,r_1)\times M$ occurs at $\lambda=r_1$.
		The same argument applies with $r_1$ replaced by $r_0$.
		
		Put
		\begin{align*}
			d_0((\lambda,p),(s,p'))
			=\bigl((\lambda-s)^2+d_g(p,p')^2\bigr)^{1/2}.
		\end{align*}
		Product minimizing curves give the upper bound below. A path remaining in
		$(0,r_1)\times M$ has length at least $\sqrt{c_0}d_0$; a path leaving it has
		an initial segment of length at least $\sqrt{c_0}(r_1-\lambda)$. Hence
		\begin{align*}
			d_G((\lambda,p),(s,p'))&\leq\sqrt{C_0}\,d_0((\lambda,p),(s,p')),\\
			d_G((\lambda,p),(s,p'))&\geq\sqrt{c_0}\min\{r_1-\lambda,
			d_0((\lambda,p),(s,p'))\}.
		\end{align*}
		Here $0<\lambda\leq r_0$ and $0<s<r_1$, and distances are computed using
		all admissible ambient paths.
		
		The upper bound defines $b_p=\lim_{\lambda\downarrow0}(\lambda,p)$ and
		a continuous extension to $[0,r_0]\times M$. The lower bound separates its
		bottom points from one another and from every positive-scale collar point.
		Every path to a point outside $(0,r_1)\times M$ has the same positive
		initial escape bound, so $b_p$ is also distinct from every remaining point
		of $\mathcal M_0$. The extension is injective; compactness of its domain
		makes it an embedding. The concentrating sequence defining $b_p$ has center
		$p$, so these are the points of $\partial_{\mathrm{bub}}\overline{\mathcal M}$.
	\end{proof}
	
	\begin{proof}[Proof of Theorem~\ref{thm:boundary_regularity}]
		For each small $\lambda>0$, \eqref{eq:normal_flow_estimates} makes
		$q\mapsto p(\lambda,q)$ a local diffeomorphism. It is a covering of the
		compact connected manifold $M$. The short $g$-geodesics joining $q$ to
		$p(\lambda,q)$ give a homotopy to $\Id$, so this covering has degree one
		and is a diffeomorphism. Together with $t_\lambda=1/u>0$, this proves that
		the two triangular maps
		\begin{align*}
			(\lambda,q)\longmapsto(\lambda,p(\lambda,q)),\qquad
			(\lambda,q)\longmapsto(t(\lambda,q),q)
		\end{align*}
		are diffeomorphisms onto their images. Thus $E$ is a smooth diffeomorphism
		onto its image.
		
		Fix a small $\lambda_1>0$ and choose
		$0<\Touter<\min_q t(\lambda_1,q)$. By Lemma~\ref{lem:ambient_collar} and
		\eqref{eq:normal_flow_estimates}, $E$ extends to an embedding of
		$[0,\Touter]\times M$ with $E(0,q)=b_q$. Its image contains a smaller
		Donaldson collar because $t/\lambda\to1$ uniformly. The first-exit argument
		of Lemma~\ref{lem:ambient_collar} and the triangular maps show that the
		frontier of $E((0,\Touter)\times M)$ in $\mathcal M_0$ is
		$E(\{\Touter\}\times M)$.
		Decrease $\Touter$ so that $h\geq cg$ for some $c>0$, and put $T=\Touter/2$.
		
		By \eqref{eq:normal_metric_formula}, a path staying in this cylinder obeys
		\begin{align*}
			L_G(\gamma)
			&\geq\int\sqrt{2|\dot t|^2+c|\dot q|_g^2}\,dr
			\geq\sqrt{2(t-s)^2+c\,d_g(q,q')^2}.
		\end{align*}
		A path leaving it first crosses $t=\Touter$. Consequently, for $0<t,s<T$,
		\begin{align*}
			d_G(E(t,q),E(s,q'))\geq
			\min\left\{\sqrt2(\Touter-t),
			\sqrt{2(t-s)^2+c\,d_g(q,q')^2}\right\}.
		\end{align*}
		Letting $s\downarrow0$, and comparing with the vertical segment of length
		$\sqrt2t$, shows that $b_q$ is the unique closest point in
		$\partial_{\mathrm{bub}}\overline{\mathcal M}$. If
		$z\in\overline{\mathcal M}\setminus\mathcal M_0$ lies outside the embedded
		closed cylinder, any sequence $x_n\in\mathcal M_0$ converging to $z$ is
		eventually outside that cylinder. Indeed, a subsequence inside it would
		have a limit in the compact cylinder. The escape estimate therefore gives
		\begin{align*}
			d_G(E(t,q),z)\geq\sqrt2(\Touter-t)>\sqrt2t.
		\end{align*}
		The only ideal points in the closed cylinder are its bottom points. Thus
		\begin{align}\label{eq:distance_identification}
			\dist_G(E(t,q),\partial\overline{\mathcal M})=\sqrt2t,
			\qquad b_q\text{ is the unique closest boundary point}.
		\end{align}
		Moreover, if $x\in\mathcal M_0\setminus E((0,T)\times M)$, every path from
		$x$ to $E(s,q)$, with $s<T$, has a final segment from $t=T$ to $t=s$.
		Its length is at least $\sqrt2(T-s)$. Passing to $b_q$ shows that
		$d_G(x,\partial_{\mathrm{bub}}\overline{\mathcal M})\geq\sqrt2T$.
		Hence $E((0,T)\times M)=\mathcal C_T$ as defined in
		Theorem~\ref{thm:boundary_regularity}(a).
		Since $d_{\widehat g}=2\pi d_G$, \eqref{eq:distance_identification} identifies
		$E^{-1}$ with $\Psi$.
		
		We next prove the boundary regularity. Fix $0<\delta<1$. After inversion
		of $t(\lambda,q)$, \eqref{eq:normal_flow_estimates} gives
		\begin{align*}
			\lambda-t&=O_{\mathrm{con}}(t^{3-\delta}),&
			p-q&=O_{\mathrm{con}}(t^{4-\delta}),\\
			P&=O_{\mathrm{con}}(t^{3-\delta}),&
			J-I&=O_{\mathrm{con}}(t^{4-\delta}).
		\end{align*}
		These estimates hold with all prescribed finite conormal derivatives on
		the same collar. To apply them to \eqref{eq:normal_metric_formula}, note that
		the chain rule and \eqref{eq:normal_action_identity} give
		\begin{align*}
			D_t&=\frac{tu}{\lambda}D_\lambda+tuV^i\partial_{p^i},\\
			\partial_{q^a}\big|_t
			&=(J^i{}_a+V^i\lambda_{q^a})\partial_{p^i}
			+\frac{\lambda_{q^a}}{\lambda}D_\lambda,\\
			\frac{tu}{\lambda}&=1+O_{\mathrm{con}}(t^{2-\delta}),&
			\frac{\lambda_q}{\lambda}
			&=-\frac{u}{2\lambda}P^TJ=O_{\mathrm{con}}(t^{2-\delta}).
		\end{align*}
		The coefficients and their required conormal derivatives are bounded, so
		composition preserves the remainder orders.
		
		Write $R_C=C-g-\lambda^2H$. The exact identity
		\begin{align*}
			h-g(q)-t^2H(q)
			&=J^Tg(p)J-g(q)+(\lambda^2-t^2)H(q)\\
			&\quad+\lambda^2\bigl(J^TH(p)J-H(q)\bigr)
			+J^TR_CJ-\tfrac12J^T(P\otimes P)J
		\end{align*}
		and \eqref{eq:donaldson_metric_estimates} imply
		\begin{align*}
			h=g-\tfrac12t^2\Ric_g+O_{\mathrm{con}}(t^{4-\delta}).
		\end{align*}
		In fact, the five terms on the right have orders $4-\delta$, $4-\delta$,
		$6-\delta$, $4-\delta$, and $6-2\delta$, respectively.
		
		For $R=h-g+t^2\Ric_g/2$, the identity
		\begin{align*}
			\partial_t^j=t^{-j}\prod_{l=0}^{j-1}(D_t-l)
		\end{align*}
		yields $\partial_t^j\partial_q^\beta R=O(t^{4-\delta-j})$ for
		$j+|\beta|\leq4$. Given $0<\alpha<1$, take $\delta=1-\alpha$ and apply
		Lemma~\ref{lem:conormal_holder} with $k=3$. The remainder extends jointly
		as $C^{3,\alpha}$, with all derivatives of total order at most three zero
		at $t=0$. In particular,
		\begin{align}\label{eq:canonical_boundary_derivatives}
			h(0)&=g,& h_t(0)&=0,& h_{tt}(0)&=-\Ric_g,& h_{ttt}(0)&=0.
		\end{align}
		All mixed derivatives at $t=0$ are those of $g(q)-t^2\Ric_g(q)/2$.
		Since the normal and mixed coefficients in \eqref{eq:normal_metric_formula}
		are exactly $2$ and $0$, the extended metric is positive and $C^{3,\alpha}$.
		Multiplication by $4\pi^2$ proves
		Theorem~\ref{thm:boundary_regularity}(b).
		
		Finally, \eqref{eq:distance_identification} characterizes $t$ and $q$
		intrinsically. Any other admissible $b$ or $\chi$
		therefore gives the same $E^{-1}=\Psi$ on a common collar. Thus
		$H=\tfrac12h_{tt}(0)$ is independent of $b$ and $\chi$, as well as of the
		frame and constant gauge conjugation.
	\end{proof}
	
	\begin{corollary}\label{cor:donaldson_regularity}
		In Donaldson coordinates, $A$, $B$, and $C$ extend respectively as
		$C^{1,\alpha}$, $C^{2,\alpha}$, and $C^{3,\alpha}$ for every $0<\alpha<1$.
		The transition between $(\lambda,p)$ and $(t,q)$ and its inverse are
		jointly $C^{2,\alpha}$; their center components are $C^{3,\alpha}$.
	\end{corollary}
	
	\begin{proof}
		Apply Lemma~\ref{lem:conormal_holder} to
		\eqref{eq:donaldson_metric_estimates} with $\delta=1-\alpha$ and
		$k=1,2,3$, respectively. The same lemma applied to
		$\lambda-t=O_{\mathrm{con}}(t^{3-\delta})$ and
		$p-q=O_{\mathrm{con}}(t^{4-\delta})$ gives the forward transition.
		
		For the inverse center map, write
		$p(\lambda,q)=q+r(\lambda,q)$ and $q=Q(\lambda,p)$. Then
		\begin{align*}
			Q-p&=-r(\lambda,Q),&
			\partial_pQ&=(I+r_q)^{-1},&
			D_\lambda Q&=-(I+r_q)^{-1}D_\lambda r.
		\end{align*}
		Since $r=O_{\mathrm{con}}(\lambda^{4-\delta})$, differentiation of these
		identities gives $Q-p=O_{\mathrm{con}}(\lambda^{4-\delta})$ at every finite
		order. Composition with $t(\lambda,q)$ gives an inverse scale component
		differing from $\lambda$ by $O_{\mathrm{con}}(\lambda^{3-\delta})$.
		Lemma~\ref{lem:conormal_holder} proves the asserted regularities.
	\end{proof}
	
	\begin{remark}\label{rem:holder_endpoints}
		The estimates do not imply $C^{3,1}$ or $C^4$ regularity. For example,
		$t^4\log(1/t)=O_{\mathrm{con}}(t^{4-\delta})$ for every $\delta>0$, but its
		third derivative is not Lipschitz at zero and its fourth derivative is
		unbounded. This example concerns the strength of the estimates; it makes
		no assertion that such a term occurs in $h$.
	\end{remark}
	
	\subsection{Boundary geometry and its consequences}
	\label{subsec:boundary_consequences}
	
	We use \eqref{eq:canonical_metric_expansion} to express the boundary geometry
	in terms of $g$. Identify the collar with its product parametrization and put
	$\rho=\sqrt2\,t$,
	$\widetilde h(\rho,q)=h(\rho/\sqrt2,q)$, and $\nu=\partial_\rho$. Thus
	$\rho$ is distance to the ideal boundary for $G$, and
	\begin{align}\label{eq:unit_distance_metric_expansion}
		G=d\rho^2+\widetilde h(\rho,q),\qquad
		\widetilde h=g-\frac14\rho^2\Ric_g
		+\mathcal O_{\mathrm{con}}(\rho^{4-\delta})
		\qquad(0<\delta<1).
	\end{align}
	Only the ideal boundary $\{\rho=0\}$ is meant below, not the artificial
	positive-distance boundary of a truncated collar.
	
	Total geodesicity was conjectured in \cite[Conjecture~1.2]{G93} and proved in
	\cite[Theorems~1.3 and 7.3]{G98}; see also \cite[Theorem~5.3(c)]{GP97}.
	The following consequence recovers that result in the canonical attaching
	structure and determines the first normal variation of the second fundamental
	form.
	
	\begin{corollary}\label{cor:canonical_second_fundamental_form}
		Let $A_\rho$ be the second fundamental form of $\{\rho\}\times M$, with
		convention $A_\rho(X,Y)=G(\nabla_X\nu,Y)$, and put
		$H_\rho=\tr_{\widetilde h}A_\rho$ and
		$A_\rho^0=A_\rho-H_\rho\widetilde h/4$. Then
		\begin{align}
			A_\rho&=-\tfrac14\rho\Ric_g+\mathcal O_{\mathrm{con}}(\rho^{3-\delta}),\nonumber\\
			H_\rho&=-\tfrac14\rho\Scal_g+\mathcal O_{\mathrm{con}}(\rho^{3-\delta}),\nonumber\\
			A_\rho^0&=-\tfrac14\rho\Ric_g^0+\mathcal O_{\mathrm{con}}(\rho^{3-\delta}),
			\qquad \Ric_g^0=\Ric_g-\frac14\Scal_g g.
			\label{eq:canonical_second_fundamental_form}
		\end{align}
		In particular, $A_0=0$ and $\partial_\rho A_\rho|_0=-\Ric_g/4$.
		The ideal boundary is totally geodesic, and ambient geodesics initially
		tangent to it remain in it. Moreover, $A_\rho^0=o(\rho)$ as $\rho\downarrow0$
		if and only if the base metric is Einstein.
	\end{corollary}
	
	\begin{proof}
		The identity $A_\rho=\tfrac12\partial_\rho\widetilde h$ for a distance
		foliation is standard; see \cite[Proposition~3.2.11]{P16}. Substitution of
		\eqref{eq:unit_distance_metric_expansion}, followed by tracing with
		$\widetilde h^{-1}=g^{-1}+O(\rho^2)$, gives
		\eqref{eq:canonical_second_fundamental_form} and
		$\partial_\rho A_\rho|_0=-\Ric_g/4$.
		The statements $A_0=0$ and invariance under geodesics tangent to the
		boundary are already proved in \cite[Theorem~7.3 and the ensuing
		discussion]{G98}; the transition in Corollary~\ref{cor:donaldson_regularity}
		identifies them with the corresponding statements in the present coordinates.
		Finally, $\rho^{-1}A_\rho^0\to-\Ric_g^0/4$, so
		$A_\rho^0=o(\rho)$ is equivalent to $\Ric_g^0=0$. On connected $M$ this
		is the Einstein condition by the contracted Bianchi identity.
	\end{proof}
	
	For curvature, we use the convention
	$R^G(U,V,W,Z)=G(R^G(U,V)Z,W)$, where
	$R^G(U,V)=\nabla_U\nabla_V-\nabla_V\nabla_U-\nabla_{[U,V]}$.
	Thus $R^G(U,V,U,V)$ is sectional curvature for an orthonormal pair.
	
	Groisser identifies the tangential boundary curvature in
	\cite[Theorem~4, equation~(23)]{G97survey}.
	We record it in the normalization $G=(4\pi^2)^{-1}\widehat g$, together
	with the normal components and $\Ric_G$ determined by
	\eqref{eq:unit_distance_metric_expansion}.
	
	\begin{corollary}\label{cor:boundary_curvature}
		The tensor $R^G$ extends as a $C^{1,\alpha}$ tensor for every $0<\alpha<1$.
		At the ideal boundary,
		\begin{align}
			R^G(X,Y,Z,W)&=R^g(X,Y,Z,W),\nonumber\\
			R^G(\nu,X,\nu,Y)&=\frac14\Ric_g(X,Y),
			\qquad R^G(\nu,X,Y,Z)=0,
			\label{eq:boundary_curvature}\\
			\Ric_G(X,Y)&=\frac54\Ric_g(X,Y),
			\qquad \Ric_G(\nu,\nu)=\frac14\Scal_g,\nonumber\\
			\Ric_G(\nu,X)&=0,
			\qquad \Scal_G=\frac32\Scal_g.
			\label{eq:boundary_ricci_and_scalar}
		\end{align}
	\end{corollary}
	
	\begin{proof}
		Corollary~\ref{cor:canonical_second_fundamental_form} gives
		$A_0=0$ and $\partial_\rho A_\rho|_0=-\Ric_g/4$.
		The Codazzi and radial curvature equations
		\cite[Theorems~3.2.2 and 3.2.5]{P16} give
		\begin{align}
			R^G(\nu,\partial_i,\nu,\partial_j)
			&=-\partial_\rho A_{ij}+A_{ik}\widetilde h^{kl}A_{lj},\nonumber\\
			R^G(\nu,\partial_i,\partial_j,\partial_k)
			&=\nabla_kA_{ij}-\nabla_jA_{ik},
			\label{eq:normal_curvature_equations}
		\end{align}
		where $A=A_\rho$ and $\nabla$ on the right is the connection of
		$\widetilde h(\rho)$. Contracting gives
		\eqref{eq:boundary_ricci_and_scalar}. Finally, the Christoffel symbols
		of a positive $C^{3,\alpha}$ metric are $C^{2,\alpha}$, so its curvature
		is $C^{1,\alpha}$.
	\end{proof}
	
	For $\widehat g$, sectional and scalar curvatures are divided by $4\pi^2$;
	Ricci as a covariant two-tensor is unchanged. In particular,
	\begin{align}
		K_{\widehat g}(\operatorname{span}\{\nu,X\})
		=\frac{\Ric_g(X,X)}{16\pi^2},
		\qquad |X|_g=1,
		\label{eq:normal_sectional_curvature}
	\end{align}
	and $\Scal_{\widehat g}=3\Scal_g/(8\pi^2)$ at the boundary.
	The plane in \eqref{eq:normal_sectional_curvature} is unchanged by rescaling
	$\nu$ and $X$ to unit vectors for $\widehat g$.
	
	\begin{corollary}\label{cor:positive_sectional_curvature}
		If $0<\kappa\leq K_g\leq K$, every boundary two-plane of $G$ has curvature
		in $[3\kappa/4,K]$. For each $0<\varepsilon<3\kappa/4$, a sufficiently
		small collar satisfies $3\kappa/4-\varepsilon\leq K_G\leq K+\varepsilon$.
	\end{corollary}
	
	\begin{proof}
		Write an orthonormal pair as $U=a\nu+X$, $V=b\nu+Y$ and set $Z=aY-bX$.
		Then $|X\wedge Y|^2+|Z|^2=1$, and \eqref{eq:boundary_curvature} gives
		\begin{align*}
			R^G(U,V,U,V)
			&=R^g(X,Y,X,Y)+\frac14\Ric_g(Z,Z),\\
			\frac34\kappa
			&\leq\kappa|X\wedge Y|^2+\frac34\kappa|Z|^2
			\leq R^G(U,V,U,V)\leq K.
		\end{align*}
		We used $3\kappa g\leq\Ric_g\leq3Kg$. Continuity and compactness of the
		boundary Grassmann bundle give the collar bounds.
	\end{proof}
	
	\begin{remark}[The sign of normal curvature]\label{rem:normal_curvature_sign}
		Positivity in normal--tangential planes is not automatic. In
		\cite[p.~395, Conjecture~2(b)]{G90}, it was proposed together with continuous
		boundary curvature for arbitrary base metrics. Corollary~\ref{cor:boundary_curvature}
		proves continuity, whereas \eqref{eq:normal_sectional_curvature} rules out
		unconditional positivity. For an explicit example, let $g_0$ be the unit round
		metric on $S^4$, fix $p$, and take $u=(c/2)\zeta r^2$, where $c>1/2$ and
		$\zeta$ is a smooth cutoff equal to one near $p$ in a normal ball. For
		$\gamma=e^{2u}g_0$, the conformal Ricci formula \cite[Exercise~4.7.14(4)]{P16} gives at $p$
		\begin{align*}
			\Ric_\gamma(p)
			&=\Ric_{g_0}(p)-2\Hess_{g_0}u(p)
			-\tr_{g_0}(\Hess_{g_0}u(p))g_0(p)\\
			&=(3-6c)g_0(p).
		\end{align*}
		The corresponding normal sectional curvatures of the normalized moduli
		metric are $(3-6c)/4<0$ at $b_p$, and remain negative on the associated
		planes at nearby positive scales. This does not affect the regularity
		conjecture \cite[Conjecture~0.2]{G93} proved here.
	\end{remark}
	
	The Ricci and Weyl parts of the boundary curvature impose different restrictions
	on the collar metric. We first make the Einstein obstruction quantitative.
	Recall that $\Ric_g^0$ is trace-free in dimension four, whereas
	$\Ric_G^0=\Ric_G-\Scal_G G/5$ is trace-free in dimension five.
	
	\begin{proposition}[Einstein obstruction]\label{prop:einstein_obstruction}
		At every ideal point $b_q$,
		\begin{align}
			\Ric_G^0|_{TM}&=\tfrac54\Ric_g^0+\tfrac1{80}\Scal_g g,\nonumber\\
			\Ric_G^0(\nu,\nu)&=-\tfrac1{20}\Scal_g,
			\qquad\Ric_G^0(\nu,X)=0,\nonumber\\
			|\Ric_G^0|_G^2(b_q)
			&=\tfrac{25}{16}|\Ric_g^0|_g^2(q)+\tfrac1{320}\Scal_g(q)^2
			\geq\tfrac1{80}|\Ric_g|_g^2(q).
			\label{eq:boundary_einstein_obstruction}
		\end{align}
		Consequently, if $\Ric_g(q)\neq0$, the ambient trace-free Ricci tensor is
		nonzero in a collar neighborhood of $b_q$. If $\Ric_G=\Lambda G$ on an
		entire ideal collar, then $\Lambda=0$ and $\Ric_g=0$ on $M$.
		The same obstruction applies to the original $L^2$ metric $\widehat g$.
	\end{proposition}
	
	\begin{proof}
		By \eqref{eq:boundary_ricci_and_scalar}, the tangential and normal blocks are
		\begin{align*}
			\tfrac54\Ric_g-\tfrac3{10}\Scal_g g
			&=\tfrac54\Ric_g^0+\tfrac1{80}\Scal_g g,\\
			\tfrac14\Scal_g-\tfrac3{10}\Scal_g
			&=-\tfrac1{20}\Scal_g.
		\end{align*}
		These blocks are orthogonal, and $\Ric_g^0$ is orthogonal to $g$.
		Since $|g|_g^2=4$, their squared norms give
		\begin{align*}
			|\Ric_G^0|_G^2
			&=\tfrac{25}{16}|\Ric_g^0|_g^2
			+\left(\tfrac4{80^2}+\tfrac1{20^2}\right)\Scal_g^2\\
			&=\tfrac{25}{16}|\Ric_g^0|_g^2+\tfrac1{320}\Scal_g^2.
		\end{align*}
		Together with $|\Ric_g|_g^2=|\Ric_g^0|_g^2+\Scal_g^2/4$, this proves
		\eqref{eq:boundary_einstein_obstruction}. Nonvanishing near a point with
		$\Ric_g(q)\neq0$ follows by continuity.
		
		If $G$ is Einstein on the entire collar, its continuous boundary
		trace-free Ricci tensor vanishes. The identity forces $\Ric_g=0$.
		The normal component of \eqref{eq:boundary_ricci_and_scalar} then gives
		$\Lambda=0$. Finally, constant rescaling preserves the Einstein property
		and the covariant trace-free Ricci tensor, so the obstruction is unchanged
		for $\widehat g$.
	\end{proof}
	
	In particular, a base with $\Ric_g=cg$ and $c\neq0$ has
	$|\Ric_G^0|_G^2=c^2/20$ along the ideal boundary. Thus even an Einstein base
	does not in general give an Einstein moduli metric. Conversely, Ricci-flatness
	of the base is only a necessary condition here; the proposition makes no
	Einstein claim in that case.
	
	For the conformal-flatness question, use the Kulkarni--Nomizu convention
	$(g\owedge S)_{ijkl}=g_{ik}S_{jl}+g_{jl}S_{ik}-g_{il}S_{jk}-g_{jk}S_{il}$.
	
	\begin{proposition}\label{prop:conformal_rigidity}
		The $L^2$ metric is locally conformally flat on a collar of the entire ideal
		boundary if and only if $(M,g)$ is isometric, up to scaling, to the round
		four-sphere. Its boundary Weyl tensor satisfies
		\begin{align}
			W^G(\nu,X,\nu,Y)&=-\frac16\Ric_g^0(X,Y),\nonumber\\
			W^G|_{TM}&=W^g+\frac1{12}g\owedge\Ric_g^0,
			\qquad W^G(\nu,X,Y,Z)=0.
			\label{eq:boundary_weyl_tensor}
		\end{align}
		In particular, its pointwise tensor norm is
		\begin{align*}
			|W^G|_G^2(b_q)=|W^g|_g^2(q)+\tfrac16|\Ric_g^0|_g^2(q).
		\end{align*}
	\end{proposition}
	
	\begin{proof}
		Use the standard curvature decomposition \cite[Exercises~3.4.24--3.4.25]{P16}, with Schouten tensor
		$P=(\Ric-\Scal\,g/(2(n-1)))/(n-2)$ and $R=W+g\owedge P$.
		Equation~\eqref{eq:boundary_ricci_and_scalar} gives
		\begin{align*}
			P^G|_{TM}&=\frac5{12}\Ric_g-\frac1{16}\Scal_g g,
			&P^G(\nu,\nu)&=\frac1{48}\Scal_g,
			&P^G(\nu,X)&=0,\\
			P^g&=\frac12\Ric_g-\frac1{12}\Scal_g g.
		\end{align*}
		Subtraction from \eqref{eq:boundary_curvature} proves
		\eqref{eq:boundary_weyl_tensor}. Since the Weyl tensor is orthogonal to
		$g\owedge\Ric_g^0$ and $|g\owedge\Ric_g^0|_g^2=8|\Ric_g^0|_g^2$ in
		dimension four, summing the tangential block and the four occurrences of
		the normal block gives
		\begin{align*}
			|W^G|_G^2
			=|W^g|_g^2+\left(\frac8{12^2}+\frac4{6^2}\right)|\Ric_g^0|_g^2
			=|W^g|_g^2+\tfrac16|\Ric_g^0|_g^2.
		\end{align*}
		If the interior collar is conformally flat, continuity gives $W^G=0$
		on its entire ideal boundary. Hence $\Ric_g^0=0$ and $W^g=0$.
		The contracted Bianchi identity makes $\Scal_g$ constant, so $g$ has
		constant sectional curvature. A closed simply connected space form is a
		round sphere up to scaling. Conversely, the round-sphere moduli metric is
		conformally flat by \cite[Corollary~B]{GP87}; scaling the base scales its
		$L^2$ metric by the same constant and preserves this property.
	\end{proof}
	
	The vanishing odd normal derivatives also allow reflection. This places the
	ideal boundary inside a two-sided Riemannian collar and makes its minimal
	hypersurface stability a question on $(M,g)$.
	
	\begin{proposition}\label{prop:boundary_stability}
		The reflected metric $G^{\mathrm{dbl}}=2\,dt^2+h(|t|,q)$ is $C^{3,\alpha}$
		for every $0<\alpha<1$. Its central hypersurface is totally geodesic, with
		second-variation operator $\mathcal J_\partial=\Delta_g-\Scal_g/4$,
		where $\Delta_g=d^*d$. It is unstable if $\int_M\Scal_g\,dv_g>0$, and
		strictly stable if $\Scal_g\leq0$ and $\Scal_g\not\equiv0$.
		If $\Ric_g=cg$ with $c>0$, it has index one and nullity zero, and its
		second variation is positive for every nonzero mean-zero normal variation.
	\end{proposition}
	
	\begin{proof}
		The identities in \eqref{eq:canonical_boundary_derivatives} and
		Lemma~\ref{lem:conormal_holder} give the stated reflected regularity.
		Positivity is preserved by reflection. The classical second-variation formula for a two-sided minimal
		hypersurface \cite[Section~5.1, formula~(**)]{D24}, with $A_0=0$, gives
		\begin{align}
			Q(f,f)
			&=\int_M\bigl(|\nabla f|^2-(|A_0|^2+\Ric_G(\nu,\nu))f^2\bigr)\,dv_g\nonumber\\
			&=\int_M\left(|\nabla f|^2-\tfrac14\Scal_g f^2\right)\,dv_g
			=\int_Mf\mathcal J_\partial f\,dv_g.
			\label{eq:boundary_second_variation}
		\end{align}
		The ambient $C^{3,\alpha}$ regularity is sufficient for this calculation.
		Taking $f=1$ proves instability when the total scalar curvature is
		positive. If $\Scal_g\leq0$, both terms in the middle integral are
		nonnegative. Equality forces $f$ to be constant, and then $f=0$ if
		$\Scal_g\not\equiv0$. Since the operator has discrete spectrum on the
		closed base, its lowest eigenvalue is then positive.
		
		If $\Ric_g=cg$ with $c>0$, then $\mathcal J_\partial=\Delta_g-c$.
		The Lichnerowicz eigenvalue estimate \cite{L58} gives
		$\mu_1(\Delta_g)\geq4c/3>c$.
		Constants give the only negative eigenspace of
		$\mathcal J_\partial$, of dimension one, and zero is not an eigenvalue.
		The asserted positivity follows from \eqref{eq:boundary_second_variation}
		on the orthogonal complement of the constants.
	\end{proof}
	
	The scalar curvature in \eqref{eq:boundary_second_variation} also controls the
	first correction to the small-instanton volume measure. Write
	$\vartheta_\rho=dv_{\widetilde h(\rho)}/dv_g$. The determinant expansion of
	\eqref{eq:unit_distance_metric_expansion} gives
	\begin{align}
		\vartheta_\rho
		&=\det\left(I-\tfrac14\rho^2g^{-1}\Ric_g
		+O_{\mathrm{con}}(\rho^{4-\delta})\right)^{1/2}\nonumber\\
		&=1-\tfrac18\rho^2\Scal_g+O_{\mathrm{con}}(\rho^{4-\delta}),
		\qquad dv_G=\vartheta_\rho\,d\rho\,dv_g.
		\label{eq:canonical_volume_density}
	\end{align}
	For $\Omega_\varepsilon=[0,\varepsilon]\times M$ and a fixed smooth function
	$F$ on $M$, regarded as a function of the closest boundary point, integration
	therefore yields
	\begin{align*}
		\int_{\Omega_\varepsilon}F(q)\,dv_G
		=\varepsilon\int_MF\,dv_g
		-\frac{\varepsilon^3}{24}\int_MF\Scal_g\,dv_g
		+O_F(\varepsilon^{5-\delta}).
	\end{align*}
	Taking $F=1$ gives the collar-volume expansion. The integral for $\widehat g$
	on the same region is $(2\pi)^5$ times this expression; its distance thickness
	is $2\pi\varepsilon$. For the round base, the volume form is already computed in
	\cite[equation~(5.17)]{GP90}; equation~(5.18) there includes the fluctuation
	determinants in the semiclassical measure.
	
	For completeness, \eqref{eq:normal_curvature_equations} also determines the first
	normal curvature derivative. Extending tangent vectors by parallel transport,
	\begin{align*}
		(\nabla_\nu R^G)(X,Y,Z,W)&=0,
		\qquad (\nabla_\nu R^G)(\nu,X,\nu,Y)=0,\\
		(\nabla_\nu R^G)(\nu,X,Y,Z)
		&=\tfrac14\bigl((\nabla_Y\Ric_g)(X,Z)-(\nabla_Z\Ric_g)(X,Y)\bigr).
	\end{align*}
	Indeed, \eqref{eq:canonical_second_fundamental_form} and
	$\widetilde h_{\rho\rho\rho}(0)=0$ allow differentiation of the Gauss and normal
	curvature equations. In particular, $\nabla_\nu R^G=0$ at the boundary when
	$\nabla\Ric_g=0$.
	
	\subsection{The Neumann spectrum of thin collars}\label{subsec:thin_collar_spectrum}
	
	The term $-\rho^2\Ric_g/4$ in \eqref{eq:unit_distance_metric_expansion}
	determines the first correction to the low Neumann spectrum on
	$\Omega_\varepsilon=[0,\varepsilon]\times M$. We impose Neumann conditions at both
	$\rho=0$ and $\rho=\varepsilon$, and use the nonnegative Laplacian.
	
	Write $0=\mu_0\leq\mu_1\leq\cdots$ for the eigenvalues of $\Delta_g$, counted
	with multiplicity, and $\lambda_j^{\mathrm N}(\varepsilon)$ for the corresponding
	ordered Neumann eigenvalues on $\Omega_\varepsilon$ with metric $G$.
	Convergence of Neumann eigenvalues in thin neighborhoods is classical;
	see, for example, \cite{S96} for Euclidean hypersurfaces. Here the metric
	is \eqref{eq:unit_distance_metric_expansion}. We retain the reduction
	needed to compute its $\varepsilon^2$ coefficient, including the splitting
	of a multiple eigenvalue.
	
	\begin{theorem}\label{thm:thin_collar_spectrum}
		Let $\mu=\mu_j=\cdots=\mu_{j+m-1}$ be an eigenvalue of multiplicity $m$,
		with $j$ its first index, and put $\mathcal E_\mu=\ker(\Delta_g-\mu)$.
		On this eigenspace define the symmetric form
		\begin{align}\label{eq:thin_collar_spectral_correction}
			\mathcal B_\mu(f,k)
			=\frac1{12}\int_M\Ric_g(\nabla f,\nabla k)\,dv_g
			-\frac1{24}\int_M\Scal_g
			\bigl(\langle\nabla f,\nabla k\rangle_g-\mu fk\bigr)\,dv_g.
		\end{align}
		Let $c_1\leq\cdots\leq c_m$ be its eigenvalues relative to the
		$L^2(M,g)$ inner product. For every $0<\delta<1$,
		\begin{align}
			\lambda_{j+a-1}^{\mathrm N}(\varepsilon)
			=\mu+\varepsilon^2c_a+O_{\mu,\delta}(\varepsilon^{4-\delta}),
			\qquad 1\leq a\leq m.
			\label{eq:thin_collar_eigenvalue_expansion}
		\end{align}
		In particular, for a simple eigenvalue with $L^2$-normalized eigenfunction
		$\varphi$, the coefficient is $\mathcal B_\mu(\varphi,\varphi)$.
	\end{theorem}
	
	\begin{proof}
		Use the normalized mass and energy forms
		\begin{align*}
			m_\varepsilon(u,v)
			&=\varepsilon^{-1}\int_{\Omega_\varepsilon}uv\,dv_G,\\
			a_\varepsilon(u,v)
			&=\varepsilon^{-1}\int_{\Omega_\varepsilon}
			\left(\partial_\rho u\,\partial_\rho v
			+\widetilde h^{ik}\partial_i u\,\partial_k v\right)\,dv_G.
		\end{align*}
		Their common normalization does not change the eigenvalues. Let
		$L_\varepsilon$ be the self-adjoint Neumann operator associated with these
		forms, and write $\|\cdot\|_\varepsilon^2=m_\varepsilon(\cdot,\cdot)$.
		The compactness of the $H^1$ embedding gives discrete spectrum.
		
		First we isolate the eigenvalue cluster. Denote by $m_\varepsilon^0$ and
		$a_\varepsilon^0$ the forms for $d\rho^2+g$. Uniform comparison of
		\eqref{eq:unit_distance_metric_expansion} and
		\eqref{eq:canonical_volume_density} with the product metric gives
		\begin{align*}
			(1-C\varepsilon^2)m_\varepsilon^0(u,u)
			&\leq m_\varepsilon(u,u)
			\leq(1+C\varepsilon^2)m_\varepsilon^0(u,u),\\
			(1-C\varepsilon^2)a_\varepsilon^0(u,u)
			&\leq a_\varepsilon(u,u)
			\leq(1+C\varepsilon^2)a_\varepsilon^0(u,u).
		\end{align*}
		The product eigenvalues are $\mu_\ell+n^2\pi^2/\varepsilon^2$,
		$n=0,1,\ldots$. For each fixed index, the ordered product eigenvalue
		equals $\mu_\ell$ once $\varepsilon$ is small enough. The min--max
		principle therefore gives
		\begin{align*}
			\lambda_\ell^{\mathrm N}(\varepsilon)
			=\mu_\ell+O_\ell(\varepsilon^2).
		\end{align*}
		Choose a fixed interval about $\mu$ whose closure contains no other base eigenvalue.
		For small $\varepsilon$, it contains exactly $m$ eigenvalues of
		$L_\varepsilon$, and the remaining spectrum is a fixed positive distance
		from $\mu$. Let $P_\varepsilon$ be the orthogonal projection onto this
		cluster, with orthogonality taken in $m_\varepsilon$.
		
		For $f\in\mathcal E_\mu$, let $u_f(\rho,q)=f(q)$. This function satisfies
		both Neumann conditions, and
		\begin{align*}
			L_\varepsilon u_f=\Delta_{\widetilde h(\rho)}f,
			\qquad
			\|(L_\varepsilon-\mu)u_f\|_\varepsilon
			\leq C_\mu\varepsilon^2\|f\|_{L^2(g)}.
		\end{align*}
		Indeed, the metric and its first center derivatives differ from those
		of $g$ by $O(\rho^2)$, and all norms on the fixed finite-dimensional
		space $\mathcal E_\mu$ are equivalent. Put
		$v_f=(I-P_\varepsilon)u_f$. The spectral gap and commutation of
		$P_\varepsilon$ with $L_\varepsilon$ give
		\begin{align}
			\|v_f\|_\varepsilon
			+\|(L_\varepsilon-\mu)v_f\|_\varepsilon
			\leq C_\mu\varepsilon^2\|f\|_{L^2(g)}.
			\label{eq:thin_collar_spectral_projection}
		\end{align}
		This estimate controls all omitted modes, including those varying in
		the normal direction.
		
		The ranges of $P_\varepsilon$ and $I-P_\varepsilon$ are orthogonal for
		$m_\varepsilon$ and $a_\varepsilon$. In particular,
		\begin{align*}
			|a_\varepsilon(v_f,v_k)|
			&=|m_\varepsilon((L_\varepsilon-\mu)v_f,v_k)
			+\mu m_\varepsilon(v_f,v_k)|\\
			&\leq C_\mu\varepsilon^4\|f\|_{L^2(g)}\|k\|_{L^2(g)}.
		\end{align*}
		Together with \eqref{eq:thin_collar_spectral_projection}, this yields
		\begin{align}
			m_\varepsilon(P_\varepsilon u_f,P_\varepsilon u_k)
			&=m_\varepsilon(u_f,u_k)+\mathcal O(\varepsilon^4),\nonumber\\
			a_\varepsilon(P_\varepsilon u_f,P_\varepsilon u_k)
			&=a_\varepsilon(u_f,u_k)+\mathcal O(\varepsilon^4).
			\label{eq:thin_collar_compressed_forms}
		\end{align}
		Here and below errors for bilinear forms are measured on the
		$L^2(g)$ unit ball of $\mathcal E_\mu$. Since
		$m_\varepsilon(u_f,u_f)=\|f\|_{L^2(g)}^2+O(\varepsilon^2)\|f\|_{L^2(g)}^2$,
		the map $f\mapsto P_\varepsilon u_f$ is injective for small
		$\varepsilon$, hence is an isomorphism onto the $m$-dimensional cluster.
		
		To identify the coefficient, put $g_s=g-s\Ric_g/12$ and let
		\begin{align*}
			m_s^M(f,k)&=\int_Mfk\,dv_{g_s},
			&a_s^M(f,k)&=\int_M\langle df,dk\rangle_{g_s}\,dv_{g_s}.
		\end{align*}
		Equations~\eqref{eq:unit_distance_metric_expansion} and
		\eqref{eq:canonical_volume_density}, together with
		$\varepsilon^{-1}\int_0^\varepsilon\rho^2\,d\rho=\varepsilon^2/3$, give
		\begin{align*}
			m_\varepsilon(u_f,u_k)&=m^M_{\varepsilon^2}(f,k)
			+O(\varepsilon^{4-\delta}),\\
			a_\varepsilon(u_f,u_k)&=a^M_{\varepsilon^2}(f,k)
			+O(\varepsilon^{4-\delta}).
		\end{align*}
		The bilinear metric-variation identity underlying
		\cite[Proposition~1 and Lemma~4, equation~(3.4)]{GMa19}, applied to $g_s$,
		gives
		\begin{align*}
			\bigl((a^M)'_0-\mu(m^M)'_0\bigr)(f,k)=\mathcal B_\mu(f,k).
		\end{align*}
		Here the sign convention in that formula is converted to
		$\Delta_g=d^*d$. The matrices below account for splitting. Thus
		\eqref{eq:thin_collar_spectral_correction} is the
		standard variation on the base; the preceding estimates justify its use
		for the thin collar, with the stated remainder.
		
		Choose an $L^2(g)$-orthonormal basis of $\mathcal E_\mu$. By
		\eqref{eq:thin_collar_compressed_forms}, the mass and energy matrices on
		the projected basis have the form
		\begin{align*}
			\mathsf M_\varepsilon
			&=I+\varepsilon^2\mathsf M_2+\mathcal O(\varepsilon^{4-\delta}),\\
			\mathsf A_\varepsilon
			&=\mu I+\varepsilon^2\mathsf A_2+\mathcal O(\varepsilon^{4-\delta}).
		\end{align*}
		The cluster eigenvalues are exactly those of
		\begin{align*}
			\mathsf M_\varepsilon^{-1/2}\mathsf A_\varepsilon
			\mathsf M_\varepsilon^{-1/2}
			=\mu I+\varepsilon^2(\mathsf A_2-\mu\mathsf M_2)
			+O(\varepsilon^{4-\delta}).
		\end{align*}
		The matrix $\mathsf A_2-\mu\mathsf M_2$ represents
		\eqref{eq:thin_collar_spectral_correction}. The finite-dimensional
		min--max principle bounds the change of each ordered eigenvalue by
		the norm of the remainder and proves
		\eqref{eq:thin_collar_eigenvalue_expansion}.
	\end{proof}
	
	For an Einstein base $\Ric_g=cg$, the correction does not split an eigenspace
	at this order. Indeed, $\Scal_g=4c$ is constant and
	$\int_M\langle\nabla f,\nabla k\rangle_g\,dv_g=\mu\langle f,k\rangle_{L^2(g)}$
	on $\mathcal E_\mu$, so
	\begin{align*}
		\mathcal B_\mu(f,k)=\frac{c\mu}{12}\langle f,k\rangle_{L^2(g)},\qquad
		\lambda_j^{\mathrm N}(\varepsilon)
		=\mu_j\left(1+\frac c{12}\varepsilon^2\right)
		+O_{j,\delta}(\varepsilon^{4-\delta})
	\end{align*}
	for every fixed index $j$. For $\widehat g$ on the same region, the eigenvalues
	are divided by $4\pi^2$; a collar of $\widehat g$-width $r$ corresponds to
	$\varepsilon=r/(2\pi)$.

	\subsection{Examples and a conformal first variation}\label{subsec:examples}
	
	We first compare \eqref{eq:canonical_metric_expansion} with the published
	metrics over the round sphere and Fubini--Study $\mathbb{CP}^2$. We then
	adapt the round harmonic representatives to compute a conformal first
	variation that detects $\Ric_g^0$.
	
	For both homogeneous examples, the metric and its distance coordinate are
	already computed in \cite[equations~(0.2)--(0.7)]{G93} from
	\cite{GP87,G90}:
	\begin{align}\label{eq:example_distance_coordinate}
		G=2f(\sigma)\,d\sigma^2+b(\sigma)g,
		\qquad t(\sigma)=\int_0^\sigma\sqrt{f(v)}\,dv.
	\end{align}
	The center is the closest boundary label. The parameter $\sigma$ in these
	formulas is distinct from the smoothed Donaldson scale $\lambda$.
	Expanding the cited formulas in $t$, with $L_t=1+|\log t|$, gives
	\begin{align}
		b_{\mathbb S}(\sigma(t))
		&=1-\tfrac32t^2+\tfrac12t^4+O_{\mathrm{con}}(t^6L_t^2),
		\label{eq:sphere_canonical_expansion}\\
		b_{\mathrm{FS}}(\sigma(t))
		&=1-3t^2+\tfrac52t^4+O_{\mathrm{con}}(t^6L_t^2).
		\label{eq:projective_canonical_expansion}
	\end{align}
	Here $g_{\mathbb S}$ has sectional curvature $1$, while
	$g_{\mathrm{FS}}$ is induced by the Riemannian submersion from the unit
	$S^5$. Thus $\Ric_{g_{\mathbb S}}=3g_{\mathbb S}$ and
	$\Ric_{g_{\mathrm{FS}}}=6g_{\mathrm{FS}}$, and both quadratic coefficients
	equal $-\Ric_g/2$. These are consequences of the exact formulas, rather
	than independent calculations of the moduli metric.
	
	The cancellation of the quartic logarithms in $t$ and the stronger
	$C^5$, but not $C^6$, regularity are already established in
	\cite[Theorem~0.2 and its proof]{G93}. Likewise, the normal sectional
	curvatures $3/(16\pi^2)$ and $3/(8\pi^2)$ for $\widehat g$ are known from
	\cite[Proposition~5.3]{GP89} and \cite[proof of Theorem~B, p.~405]{G90},
	respectively.
	These examples verify the normalization in
	\eqref{eq:normal_sectional_curvature}; they do not determine the optimal
	regularity for a general base.
	
	\begin{remark}[Initial variation and Ricci flow]\label{rem:ricci_flow_variation}
		For a fixed $g$, put $\mathcal T_s(g)=h_g(2\sqrt s)$, where $s=t^2/4$.
		Equation~\eqref{eq:canonical_metric_expansion} gives, in each $C^k(M)$ norm,
		\begin{align*}
			\mathcal T_s(g)=g-2s\Ric_g+O(s^{2-\delta/2}),\qquad
			\left.\frac{d}{ds}\right|_{0^+}\mathcal T_s(g)=-2\Ric_g.
		\end{align*}
		This is the initial variation of Ricci flow. The families generally
		differ at the next order: \eqref{eq:sphere_canonical_expansion} gives
		\begin{align*}
			\mathcal T_s(g_{\mathbb S})
			=(1-6s+8s^2+O(s^3(1+|\log s|)^2))g_{\mathbb S},
		\end{align*}
		whereas the round Ricci-flow solution is $(1-6s)g_{\mathbb S}$.
		This statement differentiates $s$ for a fixed base metric.
	\end{remark}
	
	Both examples are Einstein. The following variation distinguishes
	$-\Ric_g/2$ from $-\Scal_g\,g/8$ without differentiating
	Theorem~\ref{thm:boundary_regularity} with respect to the base metric.
	
	\medskip
	\noindent\emph{A conformal variation of the round metric.}
	Let $u\in C^\infty(S^4)$ and $g_\varepsilon=e^{2\varepsilon u}g_{\mathbb S}$.
	Self-duality of two-forms is conformally invariant in dimension four, so the
	connections and their gauge-equivalence classes form the same moduli space.
	Denote its normalized $L^2$ metrics by $G_\varepsilon$ and put
	$G_{\mathbb S}=G_0$. A dot denotes differentiation at $\varepsilon=0$, performed
	at positive scale in the fixed round canonical coordinates. The Laplacian
	$\Delta_{\mathbb S}=d^*d$ is nonnegative, as in Section~\ref{sec:parameter_estimates}.
	
	A first-order coordinate change generated by $X=a\partial_t+w$, where $w$ is
	tangent to $S^4$, changes $\dot G$ to $\dot G+\mathcal L_XG_{\mathbb S}$.
	We impose the boundary conditions $a(0,q)=0$ and $w(0,q)=0$, and the normal-form
	conditions
	\begin{align}
		(\dot G+\mathcal L_XG_{\mathbb S})_{00}=0,
		\qquad
		(\dot G+\mathcal L_XG_{\mathbb S})_{0i}=0.
		\label{eq:linearized_normal_conditions}
	\end{align}
	Write $\dot h$ for the tangential part of this tensor.
	
	\begin{proposition}\label{prop:conformal_variation}
		The system \eqref{eq:linearized_normal_conditions} has a unique solution vanishing
		at the boundary. Its tangential variation satisfies
		\begin{align}\label{eq:conformal_variation_expansion}
			\dot h(t,q)
			=2u(q)g_{\mathbb S}
			+t^2\left(\Hess_{g_{\mathbb S}}u
			-\frac12(\Delta_{\mathbb S}u)g_{\mathbb S}\right)
			+\mathcal O_{\mathrm{con}}(t^4L_t).
		\end{align}
		The quadratic coefficient equals
		$-\frac12\partial_\varepsilon\Ric_{g_\varepsilon}|_{\varepsilon=0}$.
	\end{proposition}
	
	\begin{proof}
		We adapt the Coulomb-projection argument in
		\cite[proof of Proposition~5.4, p.~21]{H88} to $g_\varepsilon$.
		At positive scale, let $I_{\mu,\varepsilon}$ be the harmonic representative of
		a fixed moduli-coordinate vector for $g_\varepsilon$. The linearized
		self-duality complex is unchanged. The representatives differ by gauge
		directions, so $\dot I_\mu$ is $d_a$-exact and is $L^2(g_{\mathbb S})$
		orthogonal to every $I_{\nu,0}$. Since $a$ is irreducible at positive scale,
		$d^*_{a,g_\varepsilon}d_a$ is invertible and $I_{\mu,\varepsilon}$ depends
		smoothly on $\varepsilon$. A one-form $L^2$ density changes by the
		factor $e^{2\varepsilon u}$. Differentiation gives
		\begin{align}
			\dot G_{\mu\nu}
			=\frac1{2\pi^2}\int_{S^4}
			u\,\langle I_{\mu,0},I_{\nu,0}\rangle_{g_{\mathbb S}}\,dv_{g_{\mathbb S}}.
			\label{eq:conformal_metric_variation}
		\end{align}
		Thus only the round harmonic representatives are needed.
		
		Fix the center $p=e_5\in S^4\subset\mathbb R^5$, and let $y_a$ be the
		ambient coordinate functions. Put $W_a=\nabla y_a$. In the round scale
		parameter $\sigma$, the density and coordinate representatives are
		\begin{align}
			e_\sigma(y):=|F_\sigma(y)|^2
			&=\frac{3\sin^4\sigma}{(1-\cos\sigma\,y_5)^4},\nonumber\\
			I_\sigma&=\frac1{\sin\sigma}\iota_{W_5}F_\sigma,
			\qquad I_i=-\cos\sigma\,\iota_{W_i}F_\sigma
			\quad(1\leq i\leq4).
			\label{eq:round_harmonic_representatives}
		\end{align}
		By \cite[Lemma~3.2 and Proposition~4.3]{GP87}, the forms
		$\iota_{W_a}F_\sigma$ span the harmonic tangent space. Their coordinate
		normalizations follow from \eqref{eq:weighted_energy_variation} and
		\begin{align*}
			\partial_\sigma e_\sigma
			&=\frac1{\sin\sigma}\operatorname{div}(e_\sigma W_5),\\
			\partial_{p^i}e_\sigma
			&=-\cos\sigma\,\operatorname{div}(e_\sigma W_i).
		\end{align*}
		The five density variations are linearly independent for
		$0<\sigma<\pi/2$, which identifies the coordinate vectors in
		\eqref{eq:round_harmonic_representatives}.
		
		In geodesic normal coordinates $x=r\omega$, set
		$\xi=2\tan(r/2)\omega$ and $\mu=2\tan(\sigma/2)$. Then
		\begin{align*}
			e_\sigma\,dv_{g_{\mathbb S}}
			=\frac{48\mu^4}{(\mu^2+|\xi|^2)^4}\,d\xi.
		\end{align*}
		Since $x=\xi+O(|\xi|^3)$ and $\mu=\sigma+O(\sigma^3)$, rescaling
		$\xi=\mu z$ and using the BPST second moment \cite[Lemma~3.5]{GP89} gives, for fixed small $\rho$,
		\begin{align}
			\int_{S^4}e_\sigma\,dv_{g_{\mathbb S}}&=8\pi^2,\nonumber\\
			\int_{B_\rho(p)}x_ax_b e_\sigma\,dv_{g_{\mathbb S}}
			&=4\pi^2\sigma^2\delta_{ab}+O(\sigma^4L_\sigma),\nonumber\\
			\int_{B_\rho(p)}r^4e_\sigma\,dv_{g_{\mathbb S}}
			&=O(\sigma^4L_\sigma),\qquad
			\int_{S^4\setminus B_\rho(p)}e_\sigma\,dv_{g_{\mathbb S}}
			=O(\sigma^4).
			\label{eq:round_density_moments}
		\end{align}
		Odd normal-coordinate moments vanish on $B_\rho(p)$. The logarithm is the
		fourth-moment integral
		$\mu^4\int_0^{c/\mu}r^7(1+r^2)^{-4}\,dr=O(\mu^4L_\mu)$.
		Applying $\sigma\partial_\sigma$ to the explicit density preserves these
		estimates. Center derivatives are obtained by rotating the fixed normal chart
		and differentiating $u$, so they satisfy the same remainder bounds.
		
		Taylor expansion of $u$ through degree three, with \eqref{eq:round_density_moments}, gives
		\begin{align*}
			\int u e_\sigma\,dv_{g_{\mathbb S}}
			&=8\pi^2u(p)-2\pi^2\sigma^2\Delta_{\mathbb S}u(p)
			+O(\sigma^4L_\sigma),\\
			\int u y_i y_j e_\sigma\,dv_{g_{\mathbb S}}
			&=4\pi^2\sigma^2u(p)\delta_{ij}+O(\sigma^4L_\sigma),\\
			\int u y_5y_i e_\sigma\,dv_{g_{\mathbb S}}
			&=4\pi^2\sigma^2\partial_i u(p)+O(\sigma^4L_\sigma),\\
			\int u(1-y_5^2)e_\sigma\,dv_{g_{\mathbb S}}
			&=16\pi^2\sigma^2u(p)+O(\sigma^4L_\sigma).
		\end{align*}
		All four integrals are over $S^4$, and
		$\operatorname{tr}\Hess u=-\Delta_{\mathbb S}u$.
		
		Now use $\langle W_a,W_b\rangle=\delta_{ab}-y_ay_b$ and the self-dual stress identity \cite[Lemma~3.4, equation~(3.8)]{GP89} in \eqref{eq:conformal_metric_variation}. For example,
		\begin{align*}
			\dot G_{ij}
			&=\frac{\cos^2\sigma}{4\pi^2}
			\int u(\delta_{ij}-y_iy_j)e_\sigma\,dv_{g_{\mathbb S}},\\
			\dot G_{\sigma i}
			&=\frac{\cot\sigma}{4\pi^2}
			\int uy_5y_i e_\sigma\,dv_{g_{\mathbb S}}.
		\end{align*}
		Using $t(\sigma)$ from \eqref{eq:example_distance_coordinate}, we obtain
		\begin{align*}
			\dot G_{00}&=4u+O_{\mathrm{con}}(t^2L_t),\\
			\dot G_{0i}&=t\,\partial_i u+O_{\mathrm{con}}(t^3L_t),\\
			\dot G_{ij}&=2u(g_{\mathbb S})_{ij}
			+t^2\left(-\frac12\Delta_{\mathbb S}u-3u\right)(g_{\mathbb S})_{ij}
			+O_{\mathrm{con}}(t^4L_t).
		\end{align*}
		Write $G_{\mathbb S}=2\,dt^2+\bar b(t)g_{\mathbb S}$, where
		$\bar b(t)=1-3t^2/2+O_{\mathrm{con}}(t^4)$ by
		\eqref{eq:sphere_canonical_expansion}. The normal conditions
		\eqref{eq:linearized_normal_conditions} are
		\begin{align*}
			4a_t&=-\dot G_{00},\\
			\bar b(t)(g_{\mathbb S})_{ij}w_t^j
			&=-\dot G_{0i}-2\partial_i a.
		\end{align*}
		Integrating from zero gives the unique solution, with
		\begin{align*}
			a&=-tu+O_{\mathrm{con}}(t^3L_t),\qquad
			w=\frac12t^2\nabla u+O_{\mathrm{con}}(t^4L_t).
		\end{align*}
		Therefore the tangential variation is
		\begin{align*}
			\dot h
			&=\dot G_{TT}+a\bar b'(t)g_{\mathbb S}
			+\bar b(t)\mathcal L_wg_{\mathbb S}\\
			&=2ug_{\mathbb S}
			+t^2\left[
			\left(-\frac12\Delta_{\mathbb S}u-3u\right)g_{\mathbb S}
			+3ug_{\mathbb S}+\Hess u\right]
			+O_{\mathrm{con}}(t^4L_t).
		\end{align*}
		This proves \eqref{eq:conformal_variation_expansion}. Finally, \cite[Exercise~4.7.14(4)]{P16} gives the conformal Ricci variation
		\begin{align*}
			\left.\partial_\varepsilon\Ric_{g_\varepsilon}\right|_0
			=-2\Hess_{g_{\mathbb S}}u
			+(\Delta_{\mathbb S}u)g_{\mathbb S},
		\end{align*}
		which identifies the quadratic coefficient.
	\end{proof}
	
	For a concrete non-Einstein variation, take $u(y)=y_1^2-y_2^2$ and $p=e_5$.
	Then $u(p)=0$, $du(p)=0$, and
	\begin{align*}
		\Hess u(p)=\operatorname{diag}(2,-2,0,0),
		\qquad \Delta_{\mathbb S}u(p)=0.
	\end{align*}
	Thus the quadratic coefficient of $\dot h(t,p)$ is
	$\operatorname{diag}(2,-2,0,0)$. In contrast, the variation of
	$-\Scal_g\,g/8$ vanishes at this point. This tests the trace-free Ricci term. It is a first-order calculation at positive
	scale followed by a boundary limit, not an exact nonlinear example or a
	base-metric differentiation of Theorem~\ref{thm:boundary_regularity}.
	
	\section{Sharpness of the boundary regularity theorem}\label{sec:sharpness}
	
	In this section we prove Theorem~\ref{thm:sharpness}. We use the
	notation of Section~\ref{sec:introduction} and fix $a>-1/4$ with
	$a\ne0$. By \eqref{eq:sphere_canonical_expansion}, to prove
	\eqref{eq:sharp_canonical} we need only compute $h_a(t,N)-h_0(t,N)$
	up to an error of order $t^4$. This requires comparing $G_a$ and
	$G_0$ at the same normalized distance $t$ from the boundary.
	We begin by comparing them at the same instanton, with round
	scale $\sigma$ and center $p$.
	
	Since $w_a-1=a(1-y_5)^2$ vanishes to fourth order at $N$, the
	fourth moment of the instanton density enters the computation of
	the weighted $L^2$ pairing. We must also estimate the change of
	the Coulomb representatives. By orthogonality, this contribution
	vanishes in the first variation at $a=0$ considered in
	Proposition~\ref{prop:conformal_variation}. Here we need to control
	it as $\sigma\to0$ with $a$ fixed.
	
	The main point is to show that the logarithmic term arising from
	the fourth moment persists in the canonical coordinates $(t,q)$.
	Indeed, in the round case the term of order $\sigma^4\log(1/\sigma)$
	in $b_{\mathbb S}(\sigma)$ disappears on passing to $t$
	\cite[proof of Theorem~0.2]{G93}. For $G_a$ we must also account
	for the change of center. Although $p=N$ along the normal geodesic
	from $b_N$, the computation of $h_a(t,N)$ involves the variation
	of $p$ along neighboring normal geodesics. We shall use the
	corresponding Jacobi fields to show that the obstruction to
	$C^{3,1}$ regularity is intrinsic.

	\subsection{Conformal changes and weighted Coulomb projection}
	
	Under the change $g_{\mathbb S}\mapsto w_a g_{\mathbb S}$ the Hodge
	star on two-forms is unchanged, while on one-forms it is multiplied
	by $w_a$ (see \cite[proof of Lemma~3.5]{GP90}). Thus the self-duality
	equation and the gauge orbits are unchanged, and the $L^2$ pairing
	of one-forms acquires the weight $w_a$. For all $a$ we can therefore
	use the same parameters $(\sigma,p)$ as in Section~\ref{subsec:examples}.
	Here $p$ is the round center and $\sigma$ is the radius of the round
	ball about $p$ containing half the energy. Donaldson's scale $\lambda$
	in \eqref{eq:weighted_energy_coordinates} is defined using a smooth
	cutoff and $g_a$ \cite[pp.~532--533]{GP89}. We denote the corresponding
	center by $p_D$ and distinguish both scales from the distance parameter $t$
	(cf.~\cite[p.~141]{G93}).
	
	Let $A_{\sigma,p}$ represent the instanton with round parameters
	$(\sigma,p)$, $0<\sigma<\pi/2$. At $p=N$ we use $F_\sigma$,
	$I_0=I_\sigma$ and $I_i$ $(1\leq i\leq4)$ as in
	\eqref{eq:round_harmonic_representatives}. Put
	\begin{align*}
		z=y_5,\qquad s=\sin\sigma,\qquad c=\cos\sigma,\qquad
		d\nu_\sigma=\frac{e_\sigma}{8\pi^2}\,dv_{g_{\mathbb S}} .
	\end{align*}
	The measure $d\nu_\sigma$ has mass one. By
	\cite[Lemma~3.4, (3.8)]{GP89} and $\langle\nabla y_i,\nabla y_j\rangle
	=\delta_{ij}-y_i y_j$, the pointwise pairings satisfy
	\begin{align}\label{eq:sharp_kernels}
		\frac{2}{e_\sigma}
		\bigl(|I_0|^2,\langle I_0,I_i\rangle,\langle I_i,I_j\rangle\bigr)
		=\left(\frac{1-z^2}{s^2},\frac cs zy_i,c^2(\delta_{ij}-y_i y_j)\right).
	\end{align}
	
	To differentiate the metric in the center, we first identify the
	spaces in which we take the Coulomb projections. Choose locally a
	smooth family of rotations $R_p$ with $R_pN=p$ and use the frame
	$R_pe_i$ at $p$. Pullback by a rotation $R$ takes the round parameters
	$(\sigma,p)$ to $(\sigma,R^{-1}p)$
	(see \cite[p.~675 and Propositions~4.1 and~4.3]{GP87}). Taking the
	differential with $R=R_p$ held fixed, we see that pullback identifies
	the round representatives at $p$ with $I_\mu$ at $N$, up to gauge.
	The pairings are independent of the choice of lift.
	Thus for fixed $\sigma$ we work in one Hilbert space and the only
	dependence on $p$ is through $w_p(y)=w_a(R_py)$.
	
	Let $(\cdot,\cdot)_2$ be the round $L^2$ pairing of $\ad P$-valued
	one-forms. Denote by $\Pi_\sigma$ the orthogonal projection onto
	$V_\sigma=\overline{\im d_{A_{\sigma,N}}}^{\,L^2}$ and by $M_{w_p}$
	multiplication by $w_p$. Set
	\begin{align*}
		T_p=\Pi_\sigma M_{w_p}|_{V_\sigma},\qquad f_\mu=\Pi_\sigma(w_p I_\mu).
	\end{align*}
	The operator $T_p$ on $V_\sigma$ is self-adjoint and
	$(T_p\xi,\xi)_2\geq(\min w_a)\|\xi\|_2^2$. Its range is therefore
	closed and dense in $V_\sigma$, and
	$\|T_p^{-1}\|\leq(\min w_a)^{-1}$, uniformly in $\sigma$.
	All center derivatives of $T_p$ are bounded in operator norm on
	compact subsets of the chart. Differentiating $T_p^{-1}T_p=\Id$
	gives the same conclusion for $T_p^{-1}$, uniformly in $\sigma$.
	The two $L^2$ norms are equivalent, so $V_\sigma$ is also the closure
	of the gauge directions for the weighted norm.
	
	At each positive scale, the Coulomb representative for the new metric
	differs from $I_\mu$ by a gauge direction and is orthogonal to
	$V_\sigma$ in the weighted pairing \cite[(1.4)--(1.6)]{GP87}.
	It is therefore $I_\mu-T_p^{-1}f_\mu$, since
	$\Pi_\sigma(w_p(I_\mu-T_p^{-1}f_\mu))=0$.
	Taking its weighted pairing with $I_\nu$ gives
	\begin{align}\label{eq:sharp_quotient}
		(G_a)_{\mu\nu}
		&=\frac{1}{4\pi^2}(w_p I_\mu,I_\nu)_2-Q_{\mu\nu},
		& Q_{\mu\nu}&=\frac{1}{4\pi^2}(f_\mu,T_p^{-1}f_\nu)_2 .
	\end{align}
	This formula requires no uniform estimate for
	$(d_{A_{\sigma,N}}^*d_{A_{\sigma,N}})^{-1}$. Since $\Pi_\sigma I_\mu=0$,
	each $f_\mu$ is linear in $a$. Hence $\partial_a Q|_{a=0}=0$ at
	every positive scale, and \eqref{eq:conformal_metric_variation}
	gives no estimate for $Q$ as $\sigma\to0$ with $a$ fixed.
	
	Near $N$ take $R_p$ to be the rotation along the short great circle
	from $N$ to $p$, fixing the orthogonal complement of its plane.
	Write $p=\exp_N X$, $X=p^ie_i$, and $\partial_j=\partial/\partial p^j$.
	The frame $R_pe_i$ is parallel along the radial geodesics, so its
	components agree to first order at $N$ with those of the coordinate
	frame. Since $(R_py)_5=z\cos|X|-\langle X,y\rangle\sin|X|/|X|$,
	at $N$ we have
	\begin{align}\label{eq:sharp_weight}
		\partial_jw_p=2a(1-z)y_j,\qquad
		\partial_i\partial_jw_p=2a\bigl(y_i y_j+z(1-z)\delta_{ij}\bigr).
	\end{align}
	
	For the linearized equation \eqref{eq:sharp_center_equation} below,
	we shall also need the first center derivatives of $Q_{0i}$ and the
	second center derivatives of $Q_{00}$. We claim that at $p=N$,
	\begin{align}\label{eq:sharp_projection}
		Q_{00}=0,\qquad Q_{ij}=O_a(\sigma^4),\qquad
		\partial_jQ_{0i}=O_a(\sigma^3),\qquad
		\partial_i\partial_jQ_{00}=O_a(\sigma^2).
	\end{align}
	In fact, for $w(z)=1+a(1-z)^2$ and $W'=w$, we have at this point
	\begin{align*}
		wI_0&=s^{-1}\iota_{\nabla W(z)}F_\sigma,&
		(\partial_jw_p)I_0+\frac{w}{sc}I_j
		&=-s^{-1}\iota_{\nabla(wy_j)}F_\sigma.
	\end{align*}
	Both right-hand sides are co-closed for the round metric by
	\cite[Lemma~3.1(a)]{GP89}.
	It follows that $f_0=0$ and $\partial_jf_0=-f_j/(sc)$. Differentiating
	\eqref{eq:sharp_quotient} at fixed $\sigma$ therefore gives
	\begin{align*}
		\partial_jQ_{0i}=-\frac{Q_{ij}}{sc},\qquad
		\partial_i\partial_jQ_{00}=\frac{2Q_{ij}}{s^2c^2}.
	\end{align*}
	Indeed, every term containing a derivative of $T_p^{-1}$ also contains
	$f_0$. Finally, by \eqref{eq:sharp_kernels},
	\begin{align*}
		\|f_i\|_2^2\leq\|(w-1)I_i\|_2^2
		\leq C a^2\int_{S^4}(1-z)^4\,d\nu_\sigma=O_a(\sigma^4),
	\end{align*}
	since $(1-z)/(1-cz)\leq2$ on $[-1,1]$. The bound for $T_p^{-1}$
	now proves \eqref{eq:sharp_projection}.
	
	\subsection{The fourth moment and the logarithmic coefficients}
	
	Put $r=d_{g_{\mathbb S}}(N,y)$ and $L=\log(1/\sigma)$. We first
	determine the leading term of the fourth moment in
	\eqref{eq:round_density_moments}. For the round metric, the case
	$k=q=2$, $m=0$ of \cite[Lemma~3.3(a), (3.5)]{G93} gives a logarithmic
	upper bound in Donaldson's scale. To find the coefficient in $\sigma$
	we keep the exact density in the radial integral.
	For $0<\rho<\pi/2$ fixed, we have
	\begin{align}\label{eq:sharp_moment}
		\int_{B_\rho(N)}r^4 e_\sigma\,dv_{g_{\mathbb S}}
		&=96\pi^2\sigma^4 L+O(\sigma^4),&
		\int_{S^4}r^m\,d\nu_\sigma&=O_m(\sigma^4)\quad(m>4).
	\end{align}
	Indeed, let $R=2\tan(r/2)$, $R_\rho=2\tan(\rho/2)$ and
	$\mu=2\tan(\sigma/2)$ as in Section~\ref{subsec:examples}.
	Since $|S^3|=2\pi^2$, after angular integration the measure
	$d\nu_\sigma$ becomes $12\mu^4 R^3(\mu^2+R^2)^{-4}\,dR$.
	For $m>4$ the radial integrand of the $m$-th moment on $B_\rho(N)$
	is bounded by $12\mu^4 R^{m-5}$, which is integrable at zero.
	Outside the ball we use \eqref{eq:round_density_moments}.
	We may therefore use $r^4=R^4+O(R^6)$ on the ball to obtain
	\begin{align*}
		\int_{B_\rho(N)} r^4\,d\nu_\sigma
		&=12\mu^4\int_0^{R_\rho/\mu}\frac{x^7}{(1+x^2)^4}\,dx+O(\mu^4)
		=12\sigma^4 L+O(\sigma^4),
	\end{align*}
	since the integrand is $x^{-1}+O(x^{-3})$ at infinity and
	$\mu=\sigma+O(\sigma^3)$. This proves \eqref{eq:sharp_moment}.
	
	Write the metric in round coordinates as
	\begin{align*}
		G_a=A_a\,d\sigma^2+2(B_a)_i\,d\sigma\,dp^i+(C_a)_{ij}\,dp^i\,dp^j.
	\end{align*}
	The group $\mathrm{SO}(4)$ fixing $N$ acts by isometries of $g_a$
	and hence of $G_a$. Thus at $p=N$ we have $B_a=0$, $\partial_iA_a=0$
	and, for scalar functions of $\sigma$,
	\begin{align*}
		(C_a)_{ij}=C_a\delta_{ij},\qquad
		\partial_j(B_a)_i=\beta_a\delta_{ij},\qquad
		\partial_i\partial_jA_a=\alpha_a\delta_{ij}.
	\end{align*}
	For $a=0$, both $\beta_0$ and $\alpha_0$ vanish.
	We compute these derivatives together with $C_a$ since they determine
	the first variation of the center along the normal geodesic from $b_N$.
	
	\begin{lemma}\label{lem:sharp_blocks}
		At $p=N$, as $\sigma\downarrow0$,
		\begin{align}\label{eq:sharp_blocks}
			A_a-A_0&=O_a(\sigma^2),&
			C_a-C_0&=3a\sigma^4 L+O_a(\sigma^4),\nonumber\\
			\beta_a&=3a\sigma^3 L+O_a(\sigma^3),&
			\alpha_a&=18a\sigma^2 L+O_a(\sigma^2).
		\end{align}
	\end{lemma}
	
	\begin{proof}
		For a function of $z$ denote its integral against $d\nu_\sigma$ by
		$\langle\cdot\rangle_\sigma$. Put $D=1-z^2$ and $v=(1-z)^2$.
		At fixed $r$ the average of $y_i y_j$ is $D\delta_{ij}/4$.
		Using \eqref{eq:sharp_kernels}, \eqref{eq:sharp_quotient} and
		\eqref{eq:sharp_weight}, for any fixed $i$ without summation we obtain
		\begin{align*}
			A_a-A_0&=\frac{a}{s^2}\langle vD\rangle_\sigma,\\
			C_a-C_0&=a c^2\langle v(1-D/4)\rangle_\sigma-Q_{ii},\\
			\beta_a&=\frac{ac}{s}\langle z(1-z)D/2\rangle_\sigma-\partial_iQ_{0i},\\
			\alpha_a&=\frac{a}{s^2}\langle (2z(1-z)+D/2)D\rangle_\sigma
			-\partial_i^2Q_{00}.
		\end{align*}
		Since $1-z=r^2/2+O(r^4)$ and $D=r^2+O(r^4)$, the first integrand
		is $O(r^6)$. The other three are, respectively,
		\begin{align*}
			\tfrac14 r^4+O(r^6),\qquad
			\tfrac14 r^4+O(r^6),\qquad
			\tfrac32 r^4+O(r^6).
		\end{align*}
		The fourth moment in \eqref{eq:sharp_moment} gives the factors
		$12/4$, $12/4$ and $12\cdot3/2$. By \eqref{eq:sharp_projection}
		the projection terms are absorbed in the errors coming from $O(r^6)$.
	\end{proof}
	
	\subsection{Passage to canonical boundary coordinates}
	
	We now construct the normal geodesics using $\sigma$ as the independent
	variable in \eqref{eq:normal_flow}. To see which parts of the proof of
	Proposition~\ref{lem:normal_coordinates} apply, we first estimate the
	metric at an arbitrary center $p$. We claim that
	\begin{align}\label{eq:sharp_center_limits}
		A_a&=2w_a(p)+O_a(\sigma^2 L),\qquad
		C_a=w_a(p)g_{\mathbb S}+O_a(\sigma^2),\nonumber\\
		B_a&=\tfrac12\sigma\,dw_a(p)+O_a(\sigma^2\sqrt L),
	\end{align}
	with the same estimates after any fixed number of center derivatives.
	For $a\ne0$, $A_a(0,p)$ varies with $p$ and $B_a$ is of order
	$\sigma$ wherever $dw_a\ne0$. Thus
	\eqref{eq:normal_coordinate_hypotheses} fails. For the construction
	below it suffices that the coefficients and their center derivatives
	extend continuously to $\sigma=0$.
	
	For the first term in \eqref{eq:sharp_quotient}, apply the Taylor
	calculation following \eqref{eq:round_density_moments} to $w_p$ at $N$.
	For example, the mixed entry in the frame $R_pe_i$ is
	\begin{align*}
		\frac cs\int w_p z y_i\,d\nu_\sigma
		=\frac cs\left(\frac{\sigma^2}{2}\,dw_a(p)(R_pe_i)
		+O_a(\sigma^4 L)\right).
	\end{align*}
	Center derivatives fall only on $w_p$, so the same calculation
	applies to every such derivative. For the second term, write
	\begin{align*}
		f_\mu=\Pi_\sigma\bigl((w_p-w_p(N))I_\mu\bigr).
	\end{align*}
	The difference of weights and all its center derivatives are $O_a(r)$.
	Thus \eqref{eq:sharp_kernels} and \eqref{eq:round_density_moments}
	give, for every multi-index $\gamma$,
	\begin{align*}
		\|\partial_p^\gamma f_i\|_2^2
		&\leq C_{a,\gamma}\int r^2\,d\nu_\sigma=O_{a,\gamma}(\sigma^2),\\
		\|\partial_p^\gamma f_0\|_2^2
		&\leq C_{a,\gamma}s^{-2}\int r^4\,d\nu_\sigma
		=O_{a,\gamma}(\sigma^2 L).
	\end{align*}
	Together with the bounds for $T_p^{-1}$ and its center derivatives,
	these estimates give
	$Q_{00}=O_a(\sigma^2L)$, $Q_{0i}=O_a(\sigma^2\sqrt L)$ and
	$Q_{ij}=O_a(\sigma^2)$ with all center derivatives.
	This proves \eqref{eq:sharp_center_limits} in the moving frames and
	hence in a fixed finite collection of center charts.
	
	Use $A=A_a$, $B=B_a$, $C=C_a$ in \eqref{eq:reduced_hamiltonian}.
	For $\sigma$ small and $P$ in a fixed small cotangent ball, both
	$k=A-B^TC^{-1}B$ and $2-P^TC^{-1}P$ are bounded away from zero.
	On the energy surface
	$G_a^{-1}(\Pi_0\,d\sigma+P,\Pi_0\,d\sigma+P)/2=1$, choose the branch
	$u=d\sigma/dt>0$. In \cite[Section~45B]{A89} the reduced Hamiltonian
	is $\Pi_0$ with independent variable $-\sigma$. For increasing
	$\sigma$ we thus take $\mathscr H=-\Pi_0$ and solve
	\begin{align*}
		p'&=-\partial_P\Pi_0=V,&
		P'&=\partial_p\Pi_0=F,& t'&=1/u,\\
		p(0,q)&=q,& P(0,q)&=0,& t(0,q)&=0,
	\end{align*}
	where a prime denotes $\partial_\sigma$ at fixed $q$. The limiting
	metric in \eqref{eq:sharp_center_limits} is
	$w_a(p)(2\,d\sigma^2+g_{\mathbb S})$. Thus $P(0,q)=0$ gives
	$p'(0,q)=0$. In the $t$ parameter the initial velocity is the
	inward normal $w_a(q)^{-1/2}\partial_\sigma$ of length $\sqrt2$.
	
	The right-hand sides and all their $(p,P)$ derivatives are continuous
	up to $\sigma=0$. Extending them by their values at zero to negative
	$\sigma$, we can apply \cite[Chapter~I, Theorems~3.1, 7.2 and the discussion
	of (7.23)]{CL55}. By compactness of the zero section there is a unique
	solution on a common interval. All $q$ derivatives of the solution
	and of its first $\sigma$ derivative are continuous up to zero.
	The solution is smooth for $\sigma>0$.
	
	Write $J=\partial_qp|_\sigma$. Since $J(0,q)=\Id$ and
	$t'(0,q)=\sqrt{w_a(q)}$, the two changes of variables in the proof
	of Theorem~\ref{thm:boundary_regularity} give a collar. Indeed, for
	small $\sigma$ the map $q\mapsto p(\sigma,q)$ is a local diffeomorphism
	of $S^4$ homotopic to the identity, hence a diffeomorphism. We then
	invert $t(\sigma,q)$ at fixed $q$ and let $E(t,q)$ be the instanton
	class with round parameters $(\sigma(t,q),p(\sigma(t,q),q))$.
	
	We check the action identity \eqref{eq:normal_action_identity} with
	these initial data. As in \cite[Section~46D]{A89}, we vary the initial
	point, here with zero initial tangential momentum. The reduced equations give
	\begin{align*}
		P^Tp'-\mathscr H=2/u,\qquad
		\partial_q(P^Tp'-\mathscr H)=(P^TJ)' .
	\end{align*}
	Integrating from zero gives $2\partial_qt|_\sigma=P^TJ$ since
	$P(0,q)=0$. Thus $\partial_q\sigma|_t=-uP^TJ/2$. As in the proof of
	\eqref{eq:normal_metric_formula}, the variation at fixed $t$ is
	obtained from $(0,J)$ by subtracting its component along $\partial_tE$.
	In particular the curves $E(\cdot,q)$ are geodesics of speed $\sqrt2$ and
	\begin{align}\label{eq:sharp_pullback}
		E^*G_a=2\,dt^2+J^T\left(C-\tfrac12P\otimes P\right)J .
	\end{align}
	
	To identify the bottom of this collar, observe that
	$(\min w_a)G_0\leq G_a\leq(\max w_a)G_0$ by minimization over the
	gauge directions. The same comparison of squared speeds holds on
	every admissible lift in Section~\ref{subsec:length_completion}, so
	the identity extends to a bi-Lipschitz map of the completions.
	As $\sigma\to0$ and $p\to q$, the conformally invariant energy
	measure tends weakly to $8\pi^2\delta_q$ by \eqref{eq:round_density_moments}.
	Thus $R_{A_{\sigma,p}}(\varepsilon,q)\to8\pi^2$ for each fixed
	$\varepsilon>0$ in the notation of
	Section~\ref{subsec:basic_parameters_fields}. It follows that $K\lambda\to0$.
	Since $B_{2K\lambda}^{g_a}(p_D)$ contains at least half the energy
	by \eqref{eq:weighted_energy_coordinates}, we also have $p_D\to q$.
	Lemma~\ref{lem:ambient_collar} now gives $E(0,q)=b_q$.
	
	For small $T_0>0$, $E$ therefore embeds the compact cylinder
	$[0,T_0]\times S^4$ in the completion. Its interior is open in the
	moduli space. An admissible path is continuous in $d_{G_a}$, by
	restricting a lift to subintervals. At its first exit from the open
	cylinder it must therefore meet the top or the bottom. The latter is
	impossible by Lemma~\ref{lem:ambient_collar}.
	
	The tangential term in \eqref{eq:sharp_pullback} tends to $g_a(q)$,
	so we may assume it is bounded below by $c_0g_{\mathbb S}$ for some
	$c_0>0$. Comparing paths staying inside with those crossing $t=T_0$,
	as in the proof of \eqref{eq:distance_identification}, and letting
	the second endpoint tend to $b_{q'}$ along its normal curve, we obtain
	\begin{align*}
		d_{G_a}(E(t,q),b_{q'})
		\geq\min\left\{\sqrt2(T_0-t),
		\sqrt{2t^2+c_0d_{g_{\mathbb S}}(q,q')^2}\right\}.
	\end{align*}
	Any ideal point outside the closed cylinder is also at distance at
	least $\sqrt2(T_0-t)$, since a sequence converging to it eventually
	lies outside the cylinder. For $0<t<T_0/2$ the vertical segment of
	length $\sqrt2t$ thus realizes the distance to the boundary.
	It follows that $b_q$ is the unique closest point and $E=\Psi_a^{-1}$.
	
	We now compute $J$ along the normal geodesic from $b_N$. By symmetry
	and uniqueness, $p(\sigma,N)=N$ and $P(\sigma,N)=0$. Hence
	$\partial_q\sigma|_t=-uP^TJ/2=0$ there, so the derivatives of $p$
	at fixed $t$ and at fixed $\sigma$ agree. Using round normal coordinates for
	both $p$ and $q$, write
	\begin{align*}
		\partial_qp|_\sigma=J(\sigma)\Id,\qquad
		\partial_qP|_\sigma=Z(\sigma)\Id
		\qquad(q=N).
	\end{align*}
	These matrices are scalar by the same symmetry. On this geodesic
	$u=\sqrt{2/A_a(\sigma,N)}$. Differentiate $P=u(B+Cp')$ and
	$P'=F$ in \eqref{eq:reduced_hamiltonian} with respect to $q$ at
	fixed $\sigma$. Since $B=p'=0$ and $\partial_pA=0$ there, we obtain
	\begin{align*}
		Z&=u(\beta_aJ+C_aJ'),&
		Z'&=u(\alpha_aJ/2+\beta_aJ'),&
		J(0)&=1,\quad Z(0)=0 .
	\end{align*}
	Integrating the second equation before using the first gives
	\begin{align}\label{eq:sharp_center_equation}
		C_aJ'=-\beta_a J+
		\frac1{u(\sigma)}\int_0^\sigma u(\tau)
		\left(\frac{\alpha_a J}{2}+\beta_aJ'\right)(\tau)\,d\tau .
	\end{align}
	In this way we avoid taking a scale derivative of the projection.
	
	The continuity proved above gives $J'=O_a(1)$ and $J=1+O_a(\sigma)$.
	By \eqref{eq:sharp_center_limits}, $u=1+O_a(\sigma^2 L)$. Thus
	$u(\alpha_a J/2+\beta_a J')=9a\sigma^2 L+O_a(\sigma^2)$ by
	Lemma~\ref{lem:sharp_blocks}. It follows from \eqref{eq:sharp_center_equation} that
	\begin{align*}
		C_aJ'
		&=-3a\sigma^3 L+9a\int_0^\sigma\tau^2\log\frac1\tau\,d\tau
		+O_a(\sigma^3)\\
		&=\left(-3a+\frac{18a}{6}\right)\sigma^3 L+O_a(\sigma^3)
		=O_a(\sigma^3).
	\end{align*}
	As $C_a\to1$, we have $J=1+O_a(\sigma^4)$. Thus the logarithm in
	$C_a-C_0$ survives in \eqref{eq:sharp_pullback}.
	
	It remains to compare the two distance parameters at the same round
	scale. Put
	\begin{align*}
		t_a(\sigma)=t(\sigma,N)=\int_0^\sigma\sqrt{A_a(\tau,N)/2}\,d\tau .
	\end{align*}
	By \eqref{eq:sharp_blocks} and \eqref{eq:sharp_center_limits},
	\begin{align*}
		t_a-t_0=O_a(\sigma^3),\qquad t_a=\sigma+O_a(\sigma^3 L).
	\end{align*}
	While $t_a^2-\sigma^2$ may contain a term of order $\sigma^4 L$,
	the first estimate gives $t_a^2-t_0^2=O_a(\sigma^4)$. Thus we can use
	\eqref{eq:example_distance_coordinate} and \eqref{eq:sphere_canonical_expansion}
	to write $C_0(\sigma)=1-3t_0^2/2+O(t_0^4)=1-3t_a^2/2+O_a(\sigma^4)$.
	By the second estimate,
	$\sigma^4 L=t_a^4\log(1/t_a)+O_a(\sigma^6 L^2)$.
	It follows that
	\begin{align*}
		h_a(t_a(\sigma),N)
		&=C_a(\sigma)J(\sigma)^2(g_{\mathbb S})_N\\
		&=\bigl(C_0(\sigma)+3a\sigma^4 L+O_a(\sigma^4)\bigr)(g_{\mathbb S})_N,
	\end{align*}
	which proves \eqref{eq:sharp_canonical}.
	
	\subsection{The intrinsic obstruction and completion of the proof}
	
	\begin{proof}[Completion of the proof of Theorem~\ref{thm:sharpness}]
		Fix $0\ne v\in T_NS^4$ and put $H(t)=h_a(t,N)(v,v)/|v|_{g_{\mathbb S}}^2$.
		If $H$ were $C^{3,1}$ up to zero, its Taylor polynomial of degree three
		would have remainder $O(t^4)$. By \eqref{eq:sharp_canonical} this
		polynomial must be $1-3t^2/2$, whereas
		\begin{align*}
			\frac{H(t)-1+3t^2/2}{t^4}=3a\log\frac1t+O_a(1)
		\end{align*}
		is unbounded. This argument uses only the values of $H$.
		
		It remains to show that changing the smooth structure at $b_N$
		cannot restore $C^{3,1}$ regularity (cf.~\cite[p.~224]{G98}).
		Working along one geodesic allows us to avoid differentiating the
		boundary identification.
		
		Set $\rho=\sqrt2t$ and $\gamma(\rho)=\Psi_a^{-1}(\rho/\sqrt2,N)$.
		For $\rho>0$, varying $q$ with velocity $v$ at $N$ gives a Jacobi
		field $Y$ along $\gamma$ \cite[Section~3.2.4]{P16}.
		In a parallel orthonormal frame we have
		\begin{align*}
			Y''+\mathcal R Y=0,\qquad
			\mathcal R=R^{G_a}(\cdot,\dot\gamma)\dot\gamma,\qquad
			|Y(\rho)|^2=h_a(\rho/\sqrt2,N)(v,v),
		\end{align*}
		where derivatives are taken in unit-speed time $\rho$.
		
		If $\mathcal R$ were $C^{1,1}$ up to zero, we could solve this linear
		equation back to zero with the data of $Y$ at any small positive time
		\cite[Chapter~I, Theorem~5.1]{CL55}. By uniqueness this gives a $C^2$
		extension of $Y$. Then $Y''=-\mathcal R Y$ is $C^{1,1}$, so $Y$ and
		$|Y|^2$ are $C^{3,1}$. This contradicts the preceding calculation.
		
		Suppose now that an interior isometry $\Phi$ realizes the completion
		as in the statement, and let $x_0$ be the image of $b_N$ under its
		continuous extension. Even if $\Phi$ is only assumed to preserve
		distances, the proof of \cite[Theorem~5.6.15]{P16}
		applies in the interior. Indeed, the extended metric has $C^2$
		geodesic flow. In a sufficiently small interior normal neighborhood,
		distances to suitably chosen nearby points give $C^2$ coordinates
		and pull back to smooth distance functions. Thus the isometry is
		$C^2$ and preserves the metric. Preservation of the connection then
		expresses its second derivatives in terms of its first derivatives
		and the Christoffel symbols, giving $C^3$ regularity in the interior.
		
		The geodesic $\Phi\circ\gamma$ tends to $x_0$. In a small closed
		coordinate half-ball about $x_0$,
		positive definiteness bounds the components of its unit velocity
		and of the transported orthonormal frame. The geodesic and parallel
		transport equations then bound their derivatives. Thus the velocity
		and frame extend as Lipschitz functions of $\rho$. The right-hand
		sides of both equations are now Lipschitz, so these extensions are
		$C^{1,1}$. Since the curvature of a $C^{3,1}$ metric is $C^{1,1}$,
		its radial curvature matrix in this frame is $C^{1,1}$ up to zero.
		On the interior this matrix is precisely $\mathcal R$, a contradiction.
	\end{proof}
	
	In particular, a $C^4$ extension is impossible. In the canonical
	collar the Christoffel symbols are $C^{2,\alpha}$ by
	Theorem~\ref{thm:boundary_regularity}. Hence a parallel frame along
	$\gamma$ is $C^{1,1}$ up to zero. The obstruction for $\mathcal R$
	therefore also rules out the $C^{1,1}$ endpoint in
	Corollary~\ref{cor:boundary_curvature}.
	
	The metrics $g_a$ are real analytic and converge to $g_{\mathbb S}$
	in $C^\infty$ as $a\to0$. Hence they have positive sectional curvature
	for all sufficiently small $|a|$. Thus the $C^{3,\alpha}$ conclusion
	of Theorem~\ref{thm:boundary_regularity} for every $0<\alpha<1$ is
	sharp in the H\"older scale even for such bases. Individual metrics
	can have higher regularity, as the round example in
	\cite[Theorem~0.2]{G93} shows.

	\appendix
	\section{Parameter derivatives of the Gram matrix}
	\label{app:gram_parameter_derivatives}
	
	We retain the hypotheses, fixed cutoffs, and constructions of
	Section~\ref{sec:parameter_estimates}.
	For $(\lambda,p)\in(0,\lambda_*)\times M$, write
	$[A]=\Phi_D^{-1}(\lambda,p)$ and $L=1+\log(1/\lambda)$.
	Recall from Subsection~\ref{subsec:conormal_notation} that
	$\mathcal E=\underline{\mathbb R}\oplus\pi_M^*TM$ carries the product
	metric $d\lambda^2+g$ and its connection $\nabla^{\mathcal E}$.
	
	Given an oriented orthonormal frame $E_1,\ldots,E_4$ at $p$, let
	$I_0,\ldots,I_4$ be the projected fields defined in
	\eqref{eq:basic_definition}. Their normalized Gram matrix is
	\begin{equation*}
		\calS_{\mu\nu}(\lambda,p)
		=\frac{1}{4\pi^2}
		\langle I_\mu,I_\nu\rangle_{L^2(M,g)},
		\qquad \mu,\nu=0,\ldots,4,
	\end{equation*}
	as in \eqref{eq:definition_calS}. The pairings are gauge invariant.
	Under changes of the frame at $p$, this matrix represents a
	symmetric covariant $2$-tensor on $\mathcal E$, with components taken
	in the frame $(\partial_\lambda,E_1,\ldots,E_4)$.
	
	To specify its parameter derivatives, fix $\alpha\in\mathbb R$ and
	$v\in T_pM$, and consider the curve
	\begin{equation*}
		\lambda_\tau=\lambda e^{\alpha\tau},
		\qquad p_\tau=\exp_p(\tau v),
	\end{equation*}
	for $\tau$ near zero, as in \eqref{eq:parameter_curve}.
	Parallel transport the initial frame along $p_\tau$ to obtain
	$E_1(\tau),\ldots,E_4(\tau)$. Choose smooth representatives $A_\tau$
	of $[A_\tau]=\Phi_D^{-1}(\lambda_\tau,p_\tau)$, and let
	$I_{\mu,\tau}$ denote the original projected fields on $(M,g)$
	formed using $A_\tau$, this frame, and the scale $\lambda_\tau$.
	For $h\geq1$, define
	\begin{equation}\label{eq:appendix_gram_parameter_derivative}
		\calS_{\mu\nu}^{(h)}
		:=\left.\frac{d^h}{d\tau^h}
		\left(\frac{1}{4\pi^2}
		\langle I_{\mu,\tau},I_{\nu,\tau}\rangle_{L^2(M,g)}\right)
		\right|_{\tau=0}.
	\end{equation}
	Thus $\calS^{(h)}$ is the $h$th derivative of the components of
	$\calS$ in the $\nabla^{\mathcal E}$-parallel frame
	$(\partial_\lambda,E_1(\tau),\ldots,E_4(\tau))$.
	We use the induced tensor norm, equivalently
	\begin{equation*}
		|\calS^{(h)}|
		=\left(\sum_{\mu,\nu=0}^4
		|\calS_{\mu\nu}^{(h)}|^2\right)^{1/2}.
	\end{equation*}
	
	\begin{lemma}[Parameter derivatives of the Gram matrix]
		\label{lem:gram_parameter_derivatives}
		On the same collar $(0,\lambda_*)\times M$, for every integer
		$h\geq1$ there exist constants $C_h>0$ and $N_h\geq0$ such that
		\begin{equation}\label{eq:gram_parameter_derivative_bound}
			|\calS^{(h)}|\leq C_h\lambda L^{N_h}.
		\end{equation}
		The estimate holds for every $(\lambda,p)\in(0,\lambda_*)\times M$
		and every $\alpha\in\mathbb R$, $v\in T_pM$ satisfying
		$|\alpha|+|v|_g\leq1$. The constants and logarithmic exponent may
		depend on $h$, the fixed metric, and the fixed cutoffs, but are
		independent of $\lambda$, $p$, $\alpha$, $v$, and the initial
		oriented orthonormal frame. 
	\end{lemma}

	\begin{proof}
		Fix $h\geq1$ and $\mu,\nu\in\{0,\ldots,4\}$. We use the transport and
		bundle identifications from that Section~\ref{sec:parameter_estimates}, with
		$F_\tau=\Phi_\tau^*F_{A_\tau}$ and
		$g_\tau=e^{-2\alpha\tau}\Phi_\tau^*g$. All parameter derivatives
		below are evaluated at $\tau=0$, and $F^{(0)}=F_A$. Choose $N_h\geq1$ so that, for every $b,c\geq0$ with
		$b+c\leq h$, the sum of the logarithmic exponents in the bounds
		for $F^{(b)}$ and $F^{(c)}$ is at most $N_h$.
		Also require $N_h$ to be at least the exponent in
		\eqref{eq:projection_term_estimate} at order $h$.
		We keep this choice of $N_h$ fixed throughout the proof.
		The constant $C_h$ may change between estimates, with the
		dependence and uniformity stated in the lemma.

		Denote the energy term integral in \eqref{eq:definition_calS} by
		\begin{align*}
			\mathscr Q_{\mu\nu}(\tau)
			:=\int_M\langle d\phi_{\mu,\tau},d\phi_{\nu,\tau}\rangle_g
			|F_{A_\tau}|_g^2\,dv_g.
		\end{align*}
		Pull back this integral by $\Phi_\tau$ and split it over the fixed
		ball $B_{\rho_0}(p)$ and its fixed complement, writing
		$\mathscr Q_{\mu\nu}=\mathscr Q_{\mu\nu}^{\mathrm{in}}
		+\mathscr Q_{\mu\nu}^{\mathrm{out}}$.
		On the ball, $\Phi_\tau^*\phi_{\mu,\tau}=e^{\alpha\tau}\phi_\mu$,
		where $\phi_\mu=\phi_{\mu,0}$, and the curvature energy density is conformally
		invariant in dimension four. Thus
		\begin{equation}\label{eq:transport_calS}
			\mathscr Q_{\mu\nu}^{\mathrm{in}}(\tau)
			=\int_{B_{\rho_0}(p)}
			g_\tau^{mn}\partial_m\phi_\mu\partial_n\phi_\nu
			|F_\tau|_{g_\tau}^2\sqrt{\det g_\tau}\,dx.
		\end{equation}
		We decompose $\left( \mathscr Q_{\mu\nu}^{\mathrm{in}}\right)^{(h)}$ and then estimate term by term. The energy $\left( \mathscr Q_{\mu\nu}^{\mathrm{in}}\right)^{(h)}$ admits the decomposition
		\begin{align*}
			\left( \mathscr Q_{\mu\nu}^{\mathrm{in}}\right)^{(h)}
			=
			\mathcal I_h+\mathcal J_h+\mathcal R_h
			+\mathcal T_h,
		\end{align*}
		where
		\begin{align*}
			\mathcal{I}_h
			&= \int_{B_{\rho_0}(p)} \Bigl(
			(\partial_\tau^h g_\tau^{ij})
			\partial_i\phi_\mu\partial_j\phi_\nu
			|F_\tau|_{g_\tau}^2\sqrt{\det g_\tau} \\
			&\qquad + g_\tau^{ij}\partial_i\phi_\mu\partial_j\phi_\nu
			|F_\tau|_{g_\tau}^2
			(\partial_\tau^h\sqrt{\det g_\tau}) \\
			&\qquad + \sum_{a=1}^{h-1}\binom{h}{a}
			(\partial_\tau^a g_\tau^{ij})
			\partial_i\phi_\mu\partial_j\phi_\nu
			|F_\tau|_{g_\tau}^2
			(\partial_\tau^{h-a}\sqrt{\det g_\tau})
			\Bigr)_{\tau=0}\,dx; \\
			\mathcal J_h
			&=\frac12\sum_{q=1}^h\binom hq
			\int_{B_{\rho_0}(p)}
			\Bigl[\partial_\tau^{h-q}(g_\tau^{ij}\partial_i\phi_\mu\partial_j\phi_\nu \sqrt{\det g_\tau})
			\,\partial_\tau^q(g_\tau^{ac}g_\tau^{bd})
			\Bigr]_{\tau=0}\\
			&\hspace{45mm}\cdot
			\bigl\langle(F_A)_{ab},(F_A)_{cd}\bigr\rangle\,dx; \\
			\mathcal R_h
			&=\frac12
			\sum_{\substack{a+b+c=h\\a\geq1,\ b+c\geq1}}
			\frac{h!}{a!\,b!\,c!}
			\int_{B_{\rho_0}(p)}
			\Bigl(\partial_\tau^a
			(g_\tau^{mn}\partial_m\phi_\mu\partial_n\phi_\nu \sqrt{\det g_\tau} g_\tau^{ik}g_\tau^{jl})\Bigr)_{\tau=0}\\
			&\hspace{35mm}\cdot
			\bigl\langle(F^{(b)})_{ij},(F^{(c)})_{kl}\bigr\rangle
			\,dx; \\
			\mathcal T_h
			&=\sum_{b=0}^h\binom hb
			\int_{B_{\rho_0}(p)}\langle d\phi_\mu,d\phi_\nu\rangle_g
			\bigl\langle F^{(b)},F^{(h-b)}\bigr\rangle_g
			\,dv_g. 
		\end{align*}
		Outside the ball $B_{\rho_0}(p)$, we also need to estimate
		\begin{align*}
			\left( \mathscr Q_{\mu\nu}^{\mathrm{out}}\right)^{(h)}
			&=\left.\partial_\tau^h
			\int_{M\setminus B_{\rho_0}(p)}
			\Phi_\tau^*\Bigl(
			\langle d\phi_{\mu,\tau},d\phi_{\nu,\tau}\rangle_g
			|F_{A_\tau}|_g^2\,dv_g\Bigr)
			\right|_{\tau=0}.
		\end{align*}
		
		By the Gauss lemma \eqref{eq:Gauss_lemma},
		$|d\phi_\mu|_g\,|d\phi_\nu|_g\leq C\ell^2/\lambda^2$.
		Since $g_\tau|_{x=0}=\delta$ and
		$\partial_xg_\tau|_{x=0}=0$ for every $\tau$, all positive
		parameter derivatives of $g_\tau$'s metric coefficients, inverse
		metric, and volume density are $\mathcal O_h(r^2)$ at each fixed
		parameter order $h\geq1$. Consequently, for $\mathcal I_h$, we may compute (all parameter derivatives in the following display
		are evaluated at $\tau=0$, where $F_0=F_A$ and $g_0=g$):
		\begin{align}\label{eq:Ih_contribution}
			\begin{split}
				|\mathcal{I}_h|
				&\leq C_h\int_{B_{\rho_0}(p)}
				\frac{\ell^2}{\lambda^2}r^2|F_A|_g^2\,dv_g
				+C_h\int_{B_{\rho_0}(p)}
				\frac{\ell^2}{\lambda^2}r^2|F_A|_g^2\,dv_g \\
				&\qquad+C_h\sum_{a=1}^{h-1}\int_{B_{\rho_0}(p)}
				\frac{\ell^2}{\lambda^2}r^4|F_A|_g^2\,dv_g \\
				&\leq C_h\int_{B_{\rho_0}(p)}
				\frac{\ell^2}{\lambda^2}r^2|F_A|_g^2\,dv_g
				\leq C_h\lambda^2\int_0^{\rho_0}
				\frac{r^5}{(\lambda+r)^6}\,dr
				\leq C_h\lambda^2L.
			\end{split}
		\end{align}
		Here the first inequality also uses \eqref{eq:Gauss_lemma}. The penultimate
		inequality uses the curvature estimate \eqref{eq:sharp_curvature_decay}.
		
		For $\mathcal J_h$ and $q\geq1$, use
		$\partial_\tau^q(g_\tau^{ac}g_\tau^{bd})=\mathcal O_q(r^2)$, together with the fact that, $\partial_\tau^a((g_\tau^{ij}\partial_i\phi_\mu\partial_j\phi_\nu \sqrt{\det g_\tau})$ is bounded by
		$C_a\ell^2/\lambda^2$ for $a=0$ and by
		$C_a r^2\ell^2/\lambda^2$ for $a\geq1$.
		Since $r^4\leq\rho_0^2r^2$, then we obtain
		\begin{align}\label{eq:Jh_contribution}
			|\mathcal J_h|
			\leq C_h\int_{B_{\rho_0}(p)}
			\frac{\ell^2}{\lambda^2}r^2|F_A|_g^2\,dv_g
			\leq C_h\lambda^2L.
		\end{align}
		
		For $\mathcal R_h$, combine the curvature estimates, \eqref{eq:curvature_bound} and
		\eqref{eq:parameter_curvature_bounds}, with the coefficient estimates obtained above, we compute
		
		\begin{align}\label{eq:Rh_contribution}
			\begin{split}
				|\mathcal R_h|
				&\leq C_h
				\sum_{\substack{a+b+c=h\\a\geq1,\ b+c\geq1}}
				\int_{B_{\rho_0}(p)}
				\frac{\ell^2}{\lambda^2}r^2
				|F^{(b)}|\,|F^{(c)}|\,dv_g\\
				&\leq C_h\lambda^2L^{N_h}
				\int_{B_{\rho_0}(p)}r^2
				(\ell^{-5}+\ell^{-4})\,dv_g
				\leq C_h\lambda^2L^{N_h}.
			\end{split}
		\end{align}

		For $\mathcal T_h$ and $h\geq1$,
		\begin{align}\label{eq:Th_contribution}
			\begin{split}
				|\mathcal T_h|
				&\leq C_h\int_{B_{\rho_0}(p)}
				\frac{\ell^2}{\lambda^2}|F_A|\,|F^{(h)}|\,dv_g\\
				&\qquad+C_h\sum_{b=1}^{h-1}
				\int_{B_{\rho_0}(p)}
				\frac{\ell^2}{\lambda^2}
				|F^{(b)}|\,|F^{(h-b)}|\,dv_g\\
				&\leq C_h\lambda^2L^{N_h}
				\int_{B_{\rho_0}(p)}\ell^{-5}\,dv_g
				+C_h\lambda^2L^{N_h}
				\int_{B_{\rho_0}(p)}\ell^{-4}\,dv_g\\
				&\leq C_h\lambda L^{N_h}.
			\end{split}
		\end{align}
		Here $F^{(0)}=F_A$, and the sum over $1\leq b\leq h-1$
		is empty when $h=1$. The inequalities use
		\eqref{eq:Gauss_lemma}, \eqref{eq:curvature_bound}, and
		\eqref{eq:parameter_curvature_bounds}.
		
		Similarly, on the outer region $M\setminus B_{\rho_0}(p)$, we estimate
		\begin{align}\label{eq:out_contribution},
			\begin{split}
				\left( \mathscr Q_{\mu\nu}^{\mathrm{out}}\right)^{(h)}
				&\leq C_h\sum_{a+b+c=h}
				\int_{M\setminus B_{\rho_0}(p)}
				\lambda^{-2}|F^{(b)}|\,|F^{(c)}|\,dv_g\\
				&\leq C_h\int_{M\setminus B_{\rho_0}(p)}
				\lambda^{-2}(\lambda^2L^{N_h/2})
				(\lambda^2L^{N_h/2})\,dv_g
				\leq C_h\lambda^2L^{N_h}.
			\end{split}
		\end{align}
		
		Collecting \eqref{eq:Ih_contribution}, \eqref{eq:Jh_contribution}, \eqref{eq:Rh_contribution}, \eqref{eq:Th_contribution} and \eqref{eq:out_contribution} gives
		\begin{align}\label{eq:metric_energy_collection}
			\left|\mathscr Q_{\mu\nu}^{(h)}\right|
			\leq
			|\mathcal I_h|+|\mathcal J_h|+|\mathcal R_h|
			+|\mathcal T_h|+\left|\left( \mathscr Q_{\mu\nu}^{\mathrm{out}}\right)^{(h)}\right|
			\leq C_h\lambda L^{N_h},
		\end{align}
		Consequently,
		\begin{align*}
			|\calS_{\mu\nu}^{(h)}|
			&\leq \frac1{8\pi^2}\left|\mathscr Q_{\mu\nu}^{(h)}\right|
			+\frac1{4\pi^2}
			\left|
			\left.\partial_\tau^h
			\langle\xi_{\mu,\tau},\xi_{\nu,\tau}\rangle_{L^2(g)}
			\right|_{\tau=0}
			\right|\\
			&\leq C_h\lambda L^{N_h}
			+C_h\lambda^2L^{N_h}
			\leq C_h\lambda L^{N_h}.
		\end{align*}
		Here we use \eqref{eq:definition_calS} and the
		projection term estimate \eqref{eq:projection_term_estimate}. Since $\mu,\nu=0,\ldots,4$, this yields
		$|\calS^{(h)}|\leq C_h\lambda L^{N_h}$ for every $h\geq1$.
	\end{proof}
	
	\appendix
	\section{Evaluation of the model coefficient}\label{app:model_coefficient}
	
	For an algebraic curvature tensor $R$ on $\mathbb R^4$, we compute
	$\mathcal B[R]$ in \eqref{eq:tangential_response_coefficient} by evaluating
	$U_i[R]=L_*^{-1}S_{i,2}[R]$ and
	$\langle U_i[R],W_a\rangle$. The formulas for $B_*$ and $L_*^{-1}$ are
	classical \cite{BPST,C77,BCCL78}; see also the metric-variation
	formulation in \cite[Section~3.1, (3.11)--(3.12)]{BNT01}.
	We use the inverse recalled in \eqref{eq:classical_model_inverse} and keep
	$\Gamma=b(r/K)$ throughout
	to verify that $\mathcal B[R]$ is independent of $b$.
	Groisser's curvature-dependent parametrix
	\cite[Theorem~6.1 and Section~7]{G93} treats the same type of Hessian source
	for general self-dual connections. Here the BPST formulas allow the exact
	evaluation needed in \eqref{eq:tangential_response_coefficient}.
	
	Spatial indices range from $1$ to $4$, and $\alpha,\beta,\gamma,c$ range
	from $1$ to $3$. Repeated indices are summed unless stated otherwise.
	Set $T_\alpha=-\mathrm i\sigma_\alpha/2$, where $\sigma_\alpha$ are the
	Pauli matrices. Thus
	\begin{align*}
		[T_\alpha,T_\beta]&=\epsilon_{\alpha\beta\gamma}T_\gamma,
		&-\tr(T_\alpha T_\beta)&=\tfrac12\delta_{\alpha\beta}.
	\end{align*}
	We use the standard 't Hooft matrices
	\cite[Appendix, (A3)--(A4), (A12), (A15)]{H76}, with conventions
	\begin{align*}
		(\eta^\pm_\alpha)_{ij}&=\epsilon_{\alpha ij}
		&&(i,j\leq3),\\
		(\eta^\pm_\alpha)_{i4}&=\pm\delta_{\alpha i},
		& (\eta^\pm_\alpha)_{4i}&=\mp\delta_{\alpha i}
		&&(i\leq3).
	\end{align*}
	Their diagonal entries are zero. Put
	\begin{align*}
		M_{\alpha c}&=\eta^+_\alpha\eta^-_c,
		&\bar\omega_c&=\tfrac12(\eta^-_c)_{\mu\nu}
		dz^\mu\wedge dz^\nu.
	\end{align*}
	The identities used below are
	\begin{align*}
		\eta^+_\alpha\eta^+_\beta
		&=-\delta_{\alpha\beta}I-
		\epsilon_{\alpha\beta\gamma}\eta^+_\gamma,
		& [\eta^+_\alpha,\eta^-_c]&=0.
	\end{align*}
	The forms $T_\alpha\bar\omega_c$ are orthonormal. The matrices
	$M_{\alpha c}$ form an orthogonal basis of $\Sym^2_0(\mathbb R^4)$,
	each with squared norm $4$. Their completeness identity is
	\begin{align}
		\sum_{\alpha,c}(M_{\alpha c})_{ij}(M_{\alpha c})_{kl}
		&=2(\delta_{ik}\delta_{jl}+\delta_{il}\delta_{jk})
		-\delta_{ij}\delta_{kl}.
		\label{eq:matrix_completeness}
	\end{align}
	
	\subsection{The source and its inverse}
	
	Write $r=|z|$. In regular radial gauge, the centered unit BPST connection
	\cite[equations~(2.5) and (7.3)]{H76} is
	\begin{align*}
		(B_*)_\mu=\frac{2}{1+r^2}
		(\eta^+_\alpha)_{\mu\nu}z^\nu T_\alpha,
		\qquad
		(F_*)_{\mu\nu}=-\frac{4}{(1+r^2)^2}
		(\eta^+_\alpha)_{\mu\nu}T_\alpha,
	\end{align*}
	with $F_*=(F_*)_{\mu\nu}dz^\mu\wedge dz^\nu/2$ and
	$E_*=|F_*|^2=48(1+r^2)^{-4}$. For a symmetric matrix $Q$, the coefficients of
	$P_-[Q_{\mu\nu}dz^\mu\wedge\iota_{\partial_\nu}F_*]$ in the basis
	$T_\alpha\bar\omega_c$ are
	\begin{align}
		(q_Q)_{\alpha c}
		&=\frac{2}{(1+r^2)^2}(M_{\alpha c})_{kl}Q_{kl}.
		\label{eq:model_source_components}
	\end{align}
	Indeed, if $f=-4(1+r^2)^{-2}$, projection of
	$f(Q\eta^+_\alpha+\eta^+_\alpha Q)$ onto $\bar\omega_c$ gives
	$-f\tr(M_{\alpha c}Q)/2$.
	
	Let $\Gamma^{[2]}$ denote the linear Christoffel term used in
	\eqref{eq:rescaled_source_expansion}. The normal-coordinate Hessian expansion
	\cite[equations~(5.13) and (6.2)]{G93}, written
	in our curvature convention, gives
	\begin{align*}
		- (\Gamma^{[2]})^i_{kl}&=h^i_{kl,j}z^j,
		\qquad
		h^i_{kl,j}=-\tfrac13(R_{ikjl}+R_{iljk}),\\
		\sum_jh^i_{jl,j}&=\tfrac13\Ric_{il},
		\qquad
		\sum_kh^i_{kk,l}=-\tfrac23\Ric_{il}.
	\end{align*}
	Since $\tr M_{\alpha c}=0$, \eqref{eq:rescaled_source_expansion} gives
	\begin{align*}
		S_{i,2}[R]
		&=\frac{C_{i,\alpha c,j}z^j}{(1+r^2)^2}T_\alpha\bar\omega_c,
		& C_{i,\alpha c,j}&=2(M_{\alpha c})_{kl}h^i_{kl,j}.
	\end{align*}
	
	For each fixed $c$, define $\mathscr A$ on coefficient arrays by
	\begin{align*}
		(\mathscr A D)_{\alpha c,\nu}
		&=4\epsilon_{\alpha\beta\gamma}
		(\eta^+_\beta)_{\mu\nu}D_{\gamma c,\mu}.
	\end{align*}
	The radial and angular decomposition in \cite[equations~(2.17) and (2.23)]{H76},
	restricted to adjoint coefficients linear in $z$, gives eigenvalues $8$ and
	$-4$ for $\mathscr A$. Hence
	\begin{align}
		\mathscr A^2&=4\mathscr A+32I,
		& (6I-\mathscr A/2)^{-1}&=I/4+\mathscr A/32.
		\label{eq:angular_operator_identity}
	\end{align}
	The same decomposition gives, for any constant coefficient array $D$,
	\begin{align*}
		L_*\left(\frac{D_{\alpha c,j}z^j}{1+r^2}
		T_\alpha\bar\omega_c\right)
		&=\frac{\bigl[(6I-\mathscr A/2)D\bigr]_{\alpha c,j}z^j}
		{(1+r^2)^2}T_\alpha\bar\omega_c.
	\end{align*}
	Here $L_*=-\frac12\sum_\mu\nabla_{B_*,\mu}^2$.
	It follows from \eqref{eq:angular_operator_identity} that
	\begin{align}
		U_i[R]
		=\frac{D_{i,\alpha c,j}z^j}{1+r^2}T_\alpha\bar\omega_c,
		\qquad
		D_i=C_i/4+\mathscr A C_i/32.
		\label{eq:model_potential_solution}
	\end{align}
	$U_i[R]$ is smooth on $\mathbb R^4$ and is $O(r^{-1})$ at infinity.
	Uniqueness in \eqref{eq:classical_model_inverse} therefore identifies $U_i[R]$ with
	$L_*^{-1}S_{i,2}[R]$. No $L^2$ condition on $U_i[R]$ is required.
	
	The pairing $\langle U_i[R],W_a\rangle$ depends on $D_i$ only through
	\begin{align*}
		X_{il}&=\sum_{\alpha,c,j}D_{i,\alpha c,j}(M_{\alpha c})_{jl}.
	\end{align*}
	The contribution from $C_i/4$ is
	\begin{align*}
		\frac14\sum_{\alpha,c,j}C_{i,\alpha c,j}(M_{\alpha c})_{jl}
		&=2\sum_jh^i_{jl,j}-\frac12\sum_kh^i_{kk,l}
		=\Ric_{il},
	\end{align*}
	by \eqref{eq:matrix_completeness}. For the contribution from
	$\mathscr A C_i/32$, use
	\begin{align*}
		\sum_{\alpha,\beta,j}\epsilon_{\alpha\beta\gamma}
		(\eta^+_\beta)_{\mu j}(M_{\alpha c})_{jl}
		&=2(M_{\gamma c})_{\mu l}.
	\end{align*}
	Substituting $C_i$ and applying \eqref{eq:matrix_completeness} shows that
	$\mathscr A C_i/32$ also contributes $\Ric_{il}$ to $X_{il}$. Thus
	\begin{align}
		X_{il}&=2\Ric_{il}.
		\label{eq:model_ricci_contraction}
	\end{align}
	
	\subsection{The compact pairing and cancellation of the cutoff}
	
	Set $\Gamma_a=\partial_a\Gamma$. By
	\eqref{eq:model_source_components},
	\begin{align*}
		(W_a)_{\alpha c}
		&=\frac{2}{(1+r^2)^2}(M_{\alpha c})_{kl}
		\partial_k\partial_l\Gamma_a.
	\end{align*}
	Define
	\begin{align*}
		J_2&=\frac14\int_{\mathbb R^4}
		\frac{r\Gamma'(r)}{(1+r^2)^5}\,dz,
		&J_4&=\frac1{24}\int_{\mathbb R^4}
		\frac{r^3\Gamma'(r)}{(1+r^2)^5}\,dz.
	\end{align*}
	Since $b$ is nonincreasing and nonconstant, $J_2<0$.
	The spherical moment identity \cite[Lemma~4.3]{G93}, integrated against
	the radial weight, gives
	\begin{align*}
		\int_{\mathbb R^4}\frac{\Gamma_a z_l}{(1+r^2)^5}\,dz
		&=J_2\delta_{al},\\
		\int_{\mathbb R^4}\frac{\Gamma'(r)z_a z_j z_k z_l}
		{r(1+r^2)^5}\,dz
		&=J_4(\delta_{aj}\delta_{kl}+\delta_{ak}\delta_{jl}
		+\delta_{al}\delta_{jk}),\\
		\int_{\mathbb R^4}\frac{\Gamma_a z_l}{(1+r^2)^4}\,dz
		&=(J_2+6J_4)\delta_{al}.
	\end{align*}
	Since $\Gamma'=0$ near $r=0$, the integrands are smooth there.
	
	Put $E_{i,jkl}=D_{i,\alpha c,j}(M_{\alpha c})_{kl}$. Then $E_{i,jkl}$ is
	symmetric and trace free in $k,l$, and $\sum_jE_{i,jjl}=X_{il}$.
	Equation~\eqref{eq:model_potential_solution} gives
	\begin{align*}
		\langle U_i[R],W_a\rangle
		&=2\int_{\mathbb R^4}E_{i,jkl}z_j
		\partial_k\partial_l\Gamma_a(1+r^2)^{-3}\,dz.
	\end{align*}
	Two integrations by parts are legitimate because $\Gamma_a$ is compactly
	supported. Using
	\begin{align*}
		\partial_k\partial_l\bigl(z_j(1+r^2)^{-3}\bigr)
		&=-\frac{6(\delta_{kj}z_l+\delta_{lj}z_k+\delta_{kl}z_j)}{(1+r^2)^4}
		+\frac{48z_jz_kz_l}{(1+r^2)^5},
	\end{align*}
	we obtain
	\begin{align*}
		\langle U_i[R],W_a\rangle
		&=-24X_{ia}(J_2+6J_4)+192X_{ia}J_4\\
		&=-24X_{ia}J_2+48X_{ia}J_4.
	\end{align*}
	
	For the geometric term in \eqref{eq:geometric_response_coefficient}, put
	$Y_i(z)=R(e_i,z)z$. The curvature symmetries give
	\begin{align*}
		Y_i^k=R_{ijkl}z^jz^l,\qquad z\cdot Y_i=0,\qquad
		\partial_kY_i^k=\sum_{k,l}R_{ikkl}z^l
		=-\Ric_{il}z^l.
	\end{align*}
	Since $E_*$ is radial, integration by parts gives
	\begin{align*}
		\mathcal T_{ai}[R]
		&=\frac{2K^2}{3}\int_{\mathbb R^4}Y_i^k\partial_k\Gamma_a E_*\,dz
		=32K^2\Ric_{ia}(J_2+6J_4).
	\end{align*}
	For $\mathbb M_*$ in \eqref{eq:tangential_response_coefficient},
	integration by parts gives
	\begin{align*}
		(\mathbb M_*)_{ai}
		&=K^2\int_{\mathbb R^4}\partial_i\Gamma_a E_*\,dz
		=384K^2J_2\delta_{ai}.
	\end{align*}
	Combining these formulas with \eqref{eq:model_ricci_contraction} cancels $J_4$ in
	$\mathcal T_{ai}[R]-2K^2\langle U_i[R],W_a\rangle$:
	\begin{align*}
		\mathcal T_{ai}[R]-2K^2\langle U_i[R],W_a\rangle
		&=128K^2J_2\Ric_{ia}.
	\end{align*}
	Thus \eqref{eq:tangential_response_coefficient},
	\eqref{eq:full_gram_formula}, and \eqref{eq:tangential_gram_expansion} yield
	\begin{align*}
		\mathcal B[R]=\frac13\Ric[R]^\sharp,
		\qquad
		H[R]=\frac16\Ric[R]-\tfrac23\Ric[R]
		=-\frac12\Ric[R].
	\end{align*}
	The factors $K^2J_2$ cancel, so the result is independent of the admissible
	cutoff $b$. For constant sectional curvature $\kappa$, it gives
	$\mathcal B=\kappa I$ and $H=-3\kappa g/2$, in agreement with
	\eqref{eq:sphere_canonical_expansion} when $\kappa=1$.

	\subsection*{Declaration of competing interest}
	The authors declare that they have no known competing financial interests in this paper.
	
	\subsection*{Data availability}
	No data were used for the research described in the article.
	
	\subsection*{On the use of AI}
	The core research ideas, main mathematical results, and overall proof framework presented in this paper are fully attributable to the authors. ChatGPT 6 was used as an auxiliary tool to assist with portions of technical computations and proof derivations, aid in exploring potential research directions, refine grammar and spelling, and offer suggestions on the phrasing of section headings and lemma statements. All content generated by the AI tool has been carefully reviewed, revised, and validated by the authors, who take complete responsibility for the final content of the manuscript.

\end{document}